%% file: main.tex
\documentclass[11pt]{article}
\usepackage{mulikas-article}
\ifdefined\pdfmapfile
\pdfmapfile{=lm.map}
\fi
\hypersetup{pdftitle={Anti-Ramsey Numbers of Linear Forests with Mixed-Parity Paths},pdfauthor={Duo-Lei Wang},pdfsubject={AI-assisted working draft; personal proof review pending, 29 December 2026},bookmarksnumbered=true,linktoc=all}
\newcommand{\ar}{\operatorname{AR}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\cb}[1]{\binom{#1}{2}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\point}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\sq}{\sqcup}
\title{Anti-Ramsey Numbers of Linear Forests with Mixed-Parity Paths}
\author{Duo-Lei Wang\thanks{\href{mailto:duoleiwang@link.cuhk.edu.cn}{duoleiwang@link.cuhk.edu.cn}}}
\date{\small\textbf{AI-assisted working draft --- author's personal proof review pending}\\[2pt]29 December 2026}
\begin{document}
\maketitle
\begin{center}
\begin{minipage}{.94\linewidth}
\small
\textbf{AI-assisted working draft.} Some parts have been checked and understood by the author, but detailed human review of the full manuscript and formalization remains incomplete. This version is made available on the basis of the author's confidence in the separate Lean~4 verification. A reviewed manuscript will be released after the author's personal review.\\ \url{https://github.com/linmuidanya/mixed-forest-lean}
\end{minipage}
\end{center}
\begin{abstract}
A linear forest has mixed parity if it contains both even-order and odd-order path components. We determine the maximum number of colors in a coloring of a complete graph that avoids a rainbow copy of a prescribed mixed linear forest without isolated vertices. The answer is the larger of a clique bound and a matching bound, with one exceptional host order. If the forest spans the host and contains an edge component, the clique construction admits one more color precisely when the forest has no three-vertex component. The proof distinguishes an edge that must be a component from an edge that starts a longer path. Folding an odd path and an edge into an even path relates the two problems without changing the matching number. The proof first treats the interval in which the two bounds compete, then extends the result to larger hosts by vertex deletion. Together with the prior classifications for even-order and odd-order forests and for single paths, this determines the anti-Ramsey numbers of linear forests without isolated vertices.
\end{abstract}
\begingroup
\small\linespread{0.96}\selectfont
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{0.30em \@plus\p@}}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage
\input{theorem}
\input{tools}
\input{nopair}
\input{spanning}
\input{fold}
\input{oneodd}
\input{triple}
\input{cycle}
\input{core}
\appendix
\input{cover}
\input{prices}
\input{dependencies}

\input{finite}
\input{packing}
\input{extraction}
\input{small-exact}
\input{small-later}
\input{small-rotations}
\input{small-low}
\input{small-middle}
\clearpage
\section*{Formal verification and status of the exposition}
A separate formal proof of Theorem~\ref{thm:main} is available at \url{https://github.com/linmuidanya/mixed-forest-lean}. In particular, the declaration \texttt{MixedForest.antiRamsey\_mixed} treats every mixed list with entries at least two and every admissible complete host, using the maximum-avoiding convention. The Lean proof and this draft are distinct presentations; the kernel check of the former does not certify each paragraph of the latter. The references to the author's unpublished manuscripts identify the historical sources of reductions, rather than claims that those manuscripts or this exposition have been independently verified.

\section*{Related results}
The present paper proves the mixed-parity case. The pure even-order case was treated in the author's even-order paper~\cite{EvenPublic}, and the pure odd-order case in the companion odd-order paper~\cite{OddPublic}. Together with the classification for a single path~\cite{Yuan}, these results give the complete classification of linear forests without isolated vertices.

The earlier papers of Xu and Pan~\cite[Theorem~2.2]{XuPan} and Pan and Xu~\cite[Theorem~2.1]{PanXu} consider \(P_3\sq P_4\sq tP_2\) for \(t\ge2\), on spanning and general complete hosts, respectively. Their claimed clique lower bound uses a distinctly colored clique on \(2t+5\) vertices and one common color on the remaining edges. This coloring contains a rainbow copy: place \(P_3\sq P_4\sq(t-1)P_2\) inside the clique and the last \(P_2\) on two exterior vertices. For \(t=2\), their stated value is \(37\), while Theorem~\ref{thm:main} gives \(29\) on \(K_{11}\) and \(31\) on \(K_{12}\). Thus the printed lower-bound construction does not establish their formula. For \(kP_3\sq tP_2\), Gilboa and Roditty~\cite[Corollary~4.6]{GRshort} gave the large-host value, and He and Jin~\cite{HJshort} determined the cases with one or two triples in the ranges stated in their work. Jie, He and Jin~\cite[Theorem~1.9]{JHJshort} determined the two-term formula for \(k\ge2\), \(t\ge(k^2-k+4)/2\) and \(n\ge3k+2t+1\), in agreement with Theorem~\ref{thm:main}. The earlier spanning classification of \(kP_3\sq tP_2\) for \(k\ge1,t\ge2\) is due to Ghalavand and Li~\cite{GLspan}; Ghalavand and Wang~\cite{GWmatch} determined the all-even special family \(kP_4\sq tP_2\). The latter results concern the short-path and even-order cases used for comparison in Section~\ref{sec:organization}.

\section*{Declaration of AI assistance}
ChatGPT and Codex (OpenAI) were used substantially in exploring and developing proof strategies, obtaining and checking intermediate arguments, carrying out computations, developing and checking the Lean~4 formalization, locating references, and drafting and revising the mathematical exposition. The author initiated the research and directed the investigation. The author has checked and understood some parts; detailed human review of the full draft and formalization remains pending. The formal theorem and its machine-checked proof are provided separately, and no claim is made here that every passage of this manuscript has been independently checked by the author.

\input{references}

\end{document}

%% file: theorem.tex
\section{The two extremal colorings}\label{sec:main}
\subsection{Statement of the result}
Write \( P_j \) for the path on \( j \) vertices. A linear forest is a disjoint union of paths. We call it \emph{mixed} if it contains paths of both parities, where parity refers to the number of vertices. Throughout, each component has at least two vertices. A copy of \( F \) is \emph{rainbow} if all its edges have distinct colors. We use the maximum-avoiding convention
\[
 \ar( n, F ) = \max\{\text{number of colors in an edge-coloring of }K_n
 \text{ with no rainbow }F\}.
\]
The least number of colors forcing a rainbow copy is therefore \( \ar( n, F ) + 1 \).

For each fixed mixed linear forest, Xie and Yuan \cite[Theorem~1.7]{XY} determined the answer for sufficiently large hosts. Their formula is affine in the host order. Near the order of the forest a different construction can be larger. Our question is where the two bounds meet and what happens when every vertex must be used.

Two parameters determine the competing constructions. The order of the forest limits how large a rainbow clique can be. Its matching number limits how many vertices can have all their incident edges colored privately. Put
\[
 B_j( n ) = \binom n2 - \binom{n - j}2 = jn - \binom{j + 1}2.
\]
This counts the edges meeting a specified set of \( j \) vertices.

\begin{theorem}\label{thm:main}
Let \( F \) be a mixed linear forest without isolated vertices. Let \( q \) and \( r \) be its numbers of odd and even components, respectively. Write
\[
 h = \nu( F ), \quad N = |V( F )| = 2h + q, \quad b = h - 2, \quad
 \delta = \ind_{\{P_2\text{ is a component of }F\}}, \quad \eta = \ind_{\{r = 1\}} .
\]
For every \( n \ge N + \delta \),
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \ar( n, F ) = \max\left\{\binom{N - 2 - \delta}2 + 1,\ B_b( n ) + 1 + \eta\right\}.}
\end{equation}
If \( F \) contains an edge component, its value on the remaining host is
\begin{equation}\label{eq:span}
 \boxed{\displaystyle
 \ar( N, F ) = \binom{N - 3}2 + 1 + \ind_{\{F\text{ has no }P_3\text{ component}\}}.}
\end{equation}
\end{theorem}

Thus the two tests for a correction have different meanings. A unique even path changes the linear term in \eqref{eq:main}. At the spanning host in \eqref{eq:span} the decisive question is whether three exterior vertices may form a whole component. For instance \( P_5 \sq P_2 \) has value \( 8 \) on seven vertices and value \( 9 \) on eight vertices.

\subsection{Lower bounds and deletion of one edge}\label{sec:lower}
Put \( k = N - 2 - \delta \). Give every edge of a \( k \)-clique its own color and use one common new color elsewhere. Any copy of \( F \) uses at least \( 2 + \delta \) exterior vertices. A single edge cannot cover three. If only two must be covered, one edge can suffice only when it forms a component \( P_2 \), which is excluded in this case.

Next give every edge meeting a fixed set of \( b \) vertices its own color. Call these vertices \emph{hubs}. Use \( 1 + \eta \) other colors on the remaining edges. If \( r \ge 2 \), a matching of size \( h = b + 2 \) needs two edges away from the hubs. If \( r = 1 \), the forest has \( 2h - 1 = 2b + 3 \) edges, of which at most \( 2b \) can meet the hubs. In each case a color repeats. These are the clique and hub constructions in the framework of Fang, Gy\H{o}ri, Lu and Xiao \cite[Proposition~1]{FGLX} and Xie and Yuan \cite[Figure~1 and Theorem~1.7]{XY}. Here the clique has order \( N - 3 \) whenever an edge component is present. The spanning construction is given in Section~\ref{sec:span}.

There is a useful equivalent extremal statement. Let \( F^- = \{F - e \mid e \in E( F )\} \), retaining isolated vertices after deletion, and let \( \ex( n, F^- ) \) be the largest size of a graph on \( n \) vertices containing no member of this family.
\begin{corollary}\label{cor:delete}
For \( n \ge N + \delta \) we have
\[
 \ex( n, F^- ) = \ar( n, F ) - 1.
\]
\end{corollary}
\begin{proof}
Give all edges of an extremal \( F^- \)-free graph distinct colors and use one extra color on the nonedges. At most one edge of a rainbow copy could come from the complement, giving the upper bound by Theorem~\ref{thm:main}.

The clique on \( k \) vertices with all other vertices isolated gives the first lower bound. Deleting an edge of \( F \) can isolate at most \( 1 + \delta \) vertices. The graph of all edges meeting \( b \) hubs gives the second lower bound for \( r \ge 2 \), since one deletion leaves matching number at least \( b + 1 \). For \( r = 1 \) include also one edge outside the hubs. A member of \( F^- \) of matching number \( h \) cannot occur. The matching number drops only by splitting the unique even path into two odd paths. All resulting components then have odd order. A component of order \( 2a + 1 \) using \( s \) hubs has \( 2a \le 2s + 1 \), hence needs \( s \ge a \) hubs. Summing gives at least \( h - 1 = b + 1 \), a contradiction.
\end{proof}

\point{The first two host orders.}
Suppose \( \delta = 1 \) and \( q \ge 2 \), and put \( C = \cb{N - 3} \). At the first nonspanning host,
\[
 C - B_b( N + 1 ) = \frac{b^2}2 + \left( q - \frac72\right )b + \frac{q( q + 1 )}2 \ge 2.
\]
Indeed at \( q = 2 \) the expression is \( 2 + ( b - 1 )( b - 2 )/2 \), and it increases with \( q \). Thus \( \ar( N + 1, F ) = C + 1 \), even when \( \eta = 1 \). Also \( \ex( N, F^- ) = C \). To see the upper bound, add an isolated vertex to an \( F^- \)-free graph on \( N \) vertices. If a forbidden copy uses the new vertex, its isolated image can be moved to an unused old vertex. Hence \( \ex( N, F^- ) \le \ex( N + 1, F^- ) = C \), and the clique gives equality. The usual lower bound \( \ex( N, F^- ) + 1 \) therefore misses the spanning value by one precisely when there is no \( P_3 \). For example,
\[
 \ar( 12, 2P_5 \sq P_2 ) = 38, \qquad \ar( 13, 2P_5 \sq P_2 ) = 37.
\]

\subsection{The transition and the order of the proof}\label{sec:organization}
For \( b > 0 \) let \( n_* \) be the real order at which the two terms of \eqref{eq:main} agree. Set \( m = k - 2b = q + 2 - \delta \). Direct subtraction gives
\begin{align}
 n_* - k&= \frac b2 + m - \frac12 + \frac{m( m - 1 ) - 2\eta}{2b},\label{eq:cross}\\
 B_b( n ) + \eta - \cb k&= b( n - n_* ).\label{eq:price}
\end{align}
To prove the upper bound, we may merge colors until the palette has exactly \( \cb k + 2 + b( n - n_* )_+ \) colors, where \( y_+ = \max( y, 0 ) \). A rainbow copy for a coarser coloring remains rainbow for the original one. At an integral tie the common term applies on that very host. From \( \lceil n_*\rceil \) to the next integer the increase is exactly \( b \). The sole case \( b = 0 \) is \( P_3 \sq P_2 \), for which the answer is two \cite[Proposition~3.3]{BGR}.

First we give the representative graph tools and deal with the absence of an edge component. Section~\ref{sec:span} proves the separate spanning assertion. For a nonspanning forest with an edge component, the main step is to replace that edge and one odd path by a shorter single even path, then study what prevents undoing the replacement. Section~\ref{sec:fold} sets up the induction. Sections~\ref{sec:one}--\ref{sec:core} carry it out. The technical appendices separate the cycle and packing estimates from the exceptional host calculations.

\point{Two earlier forest formulas.}
We record the precise forms of the two preceding classifications used in the reductions. For \( i, t \ge 1 \) and \( n \ge 3i + 2t \), the short-path theorem \cite[Theorem~1.1]{Short} gives
\[
 \ar( n, iP_3 \sq tP_2 )
 = \max\{\cb{3i + 2t - 3} + 1,\,B_{i + t - 2}( n ) + 1 + \ind_{\{t = 1\}}\}.
\]
This includes the spanning host. If \( J \) consists of at least two even paths of total order \( 2a \), the all-even theorem \cite[Theorem~2.2]{Unified} gives
\[
 \ar( n, J ) = \max\{\cb{2a - 2 - \delta_J} + 1,\, B_{a - 2}( n ) + 1\},
 \qquad \delta_J = \ind_{\{P_2\text{ is a component of }J\}},
\]
for \( n \ge 2a + \delta_J \). We only use this formula off the spanning host when \( \delta_J = 1 \). A single even path of order \( 2a \ge 6 \) has one more color in the linear term by Yuan's theorem \cite[Theorem~1]{Yuan}. For \( P_4 \) the values are three on four vertices and two on every larger host \cite[Proposition~3.2]{BGR}.

\point{Initial cases without an edge component.}
If every odd component is a triple, we keep one triple together with the even paths. Otherwise we keep all odd paths of order at least five together with the even paths. Appendices~\ref{app:small}--\ref{sec:middle} treat the smaller initial cases, and Lemma~\ref{lem:restore} restores the other triples. The source files include the integer and polynomial calculations used in the proof.

%% file: tools.tex
\section{Representatives, reservations and path completion}\label{sec:tools}
\subsection{Two choices of a representative}
A \emph{full representative} has the host vertex set and one edge of each color. Every subgraph is rainbow. We may keep a prescribed rainbow subgraph when choosing the other representatives. Banning a color costs at most one edge of a representative. It need not cost just one edge of the original complete graph. In particular we never apply a theorem for complete colored graphs to a graph obtained by deleting all edges of a forbidden color.

For the cycle arguments we use a full representative with a useful partition. If \( \Gamma( \Pi ) \) is the set of colors between parts of a partition \( \Pi \), the maximum size of a rainbow forest equals
\begin{equation}\label{eq:partition}
 \min_{\Pi}\bigl( n-|\Pi|+|\Gamma( \Pi )|\bigr ).
\end{equation}
Indeed, apply the matroid intersection theorem \cite{Edmonds} to the graphic matroid and the partition matroid of the colors. An edge set of graphic rank \( n-|\Pi| \) induces a component partition \( \Pi \). Its complement contains every edge between parts. Conversely one may take all internal edges of a prescribed partition.

Fix a minimizing partition and extend a maximum rainbow forest to a full representative. Equality in both rank bounds means that the forest spans a tree in each part and represents every crossing color on a crossing edge. The crossing representatives form a forest on the parts. Thus every host edge between different parts has a color absent from the internal representative. In particular a cycle on \( N - 1 \) vertices in one part gives a rainbow \( P_N \). If there is another vertex in the part, use the internal tree to find an edge leaving the cycle. Otherwise take any host edge from the cycle to another part. Open the cycle at its endpoint. A path on \( N \) vertices can always be cut into \( F \).

\subsection{Keeping a genuine edge component}\label{sec:reserve}
When an edge itself is a component, we make a different choice. For a host edge \( uv \) of color \( \gamma \), delete \( u, v \) and ban \( \gamma \). Let \( D( uv ) \) count the colors thereby lost, including \( \gamma \). Minimize \( D( uv ) = D \) and choose a representative \( G \) of all surviving colors on the other vertices. If the host has \( K \) colors then \( e( G ) = K - D \). Extend \( G \) by \( uv \) and by one edge incident with \( u \) or \( v \) for each remaining lost color. In this full representative \( R \),
\[
 D = d_R( u ) + d_R( v ) - 1.
\]
\begin{lemma}\label{lem:price}
For every \( a \in V( G ) \) we have \( D \le 2d_G( a ) + 3 \). The same conclusion holds if the reserve is minimized outside a fixed vertex set and \( a \) also lies outside that set. If we then minimize the number of components of \( G \), cycles in distinct components have total order at most \( N - 1 \) in an avoiding coloring.
\end{lemma}
\begin{proof}
Write \( \epsilon_z = \ind_{\{za \in R\}} \) for \( z = u, v \). Reserving \( va \) costs at most \( d_R( v ) + d_R( a ) + 1 - 2\epsilon_v \). When \( va \) is represented, the common edge is counted twice and the ban is already paid. Otherwise one extra color may be lost. Thus \( d_R( u ) \le d_G( a ) + 2 + \epsilon_u - \epsilon_v \).
Add the inequality with \( u, v \) interchanged. For the last assertion join the cycles by a host edge. Its color cannot be represented on either cycle, since moving that representative would reduce the number of components. Opening both cycles gives a rainbow path. Even if the joining color is \( \gamma \), a path of order \( N \) suffices on its own.
\end{proof}

\subsection{Hamilton paths and saturated cones}\label{sec:cones}
We recall the forms of the degree tests used below. A graph of order \( v \) with at most \( v - 3 \) missing pairs is Hamiltonian by Ore's theorem \cite{Ore}. For a nonedge, the missing pair itself is counted twice when computing the two missing degrees. This gives degree sum at least \( v \). A graph missing at most \( v - 2 \) pairs has a Hamilton path by adjoining a universal vertex, called the \emph{apex}. We call the augmented graph its cone. Adding a nonedge of degree sum at least \( v \) preserves Hamiltonicity in both directions, by the usual two-edge reversal along a spanning path \cite{BC}. On the base of the cone the corresponding threshold for a Hamilton path is \( v - 1 \).

If the graph has no Hamilton path, apply Chv\'atal's theorem \cite{Chvatal} to the cone. For the original nondecreasing degree sequence there is an index \( 1 \le i \le \lfloor v/2\rfloor \) with
\begin{equation}\label{eq:cone}
 d_i \le i - 1, \qquad d_{v + 1 - i} \le v - i - 1.
\end{equation}
We also use Dirac's cycle bound for a 2-connected graph of minimum degree \( d \), namely \( \min( v, 2d ) \), and its path consequence \( \min( v, 2d + 1 ) \) for a connected graph \cite{Dirac}. In the notation of Erd\H{o}s and Gallai \cite{EG}, a \( P_L \)-free graph has at most \( ( L - 2 )v/2 \) edges. A graph of circumference at most \( c \ge 2 \) has at most \( c( v - 1 )/2 \) edges.

Here is the version of the cone argument that retains the original missing pairs. For a nonnegative integer \( a \), the \( a \)-disintegration deletes vertices of current degree at most \( a \) until no such vertex remains.
\begin{lemma}\label{lem:cone}
Let \( L \) be a connected \( P_{k + 1} \)-free graph of order \( v > k \), and put \( s = \lfloor( k - 1 )/2\rfloor \). Either \( e( L ) \le B_s( v ) \), or there are an integer \( 1 \le j \le s \) and a set \( H \) of \( k - j \) vertices with
\[
 e( L ) \le e( L[ H ] ) + j( v-|H| ).
\]
In the latter alternative, the vertices outside \( H \) admit a deletion order with current degree at most \( j \). If a subgraph \( U \) of \( L \) has minimum degree at least \( s + 1 \), we obtain the latter alternative with \( V( U ) \subseteq H \).
\end{lemma}
\begin{proof}
The cone is 2-connected and contains no cycle of order at least \( K = k + 2 \). Add edges until the latter property is maximal. Every nonedge now has a path of order at least \( K \) between its ends. We use Kopylov's path lemma \cite{Kop,Luo}. A path \( P \) between \( x \) and \( y \) in a 2-connected graph gives a cycle of order at least \( \min\{|P|, d_P( x ) + d_P( y )\} \), where both degrees count neighbors on \( P \).

Put \( t = \lfloor( K - 1 )/2\rfloor = s + 1 \). If the \( t \)-disintegration empties the cone, the estimate \( B_t( v + 1 ) - v = B_s( v ) \) follows. Otherwise the surviving graph contains the apex and is complete. Indeed choose a longest path over all nonadjacent ends in the surviving graph, allowing internal vertices anywhere in the saturated cone. Every surviving neighbor of either end lies on this path, since otherwise that neighbor extends the path or closes a forbidden cycle. The degree sum on the path is at least \( 2( t + 1 ) \ge K \), a contradiction. Its surviving clique has order \( t + 2 \le c \le K - 2 \). A clique of order \( K - 1 \) would have an external ear by 2-connectivity.

Restart disintegration at \( K - c \). The clique survives. Any additional survivor misses an old clique vertex, since otherwise it would have survived the first disintegration. Choose a longest path over nonadjacent ends, one in the old clique and the other among the additional survivors. All clique neighbors of the first end and all surviving neighbors of the second lie on the path by the same argument. Its end-degree sum is at least \( ( c - 1 ) + ( K - c + 1 ) = K \), again impossible. Removing the apex gives \( H \) and \( j = K - c - 1 \). Charge only original edges at deletion. The cone over \( U \) survives the first disintegration whenever \( \delta( U ) \ge s + 1 \).
\end{proof}

\subsection{Alternating paths and the row test}\label{sec:rows}
Fix a set of hubs. We call the vertices outside it \emph{rows}. An odd path of order \( 2a + 1 \) in alternating order starts and ends in rows and uses \( a \) hubs. An even path of order \( 2d \) uses \( d \) hubs. A prefix of \( 2l \) consecutive rows on an even path saves \( l \) hubs when the rest alternates starting at a hub. We must supply the actual prefix edges, including an edge into the first hub if there is a continuation.

After fixing the hub order and any prescribed vertices, each remaining row position, or \emph{slot}, requires a neighbor of one hub or a common neighbor of two. Its list consists of all unused rows satisfying this requirement. A hub occurs at most twice. Let \( m \) be the number of unused rows and \( D \) the total number of missing incidences between hubs and these rows.
\begin{lemma}\label{lem:hall}
If a family \( \mathcal S \) of \( i \) slots violates Hall's condition, then
\begin{equation}\label{eq:rowcharge}
 D \ge \bigl( i - \nu( J[ \mathcal S ] )\bigr )( m - i + 1 )
 \ge \lceil i/2\rceil( m - i + 1 ),
\end{equation}
where two slots are adjacent in \( J \) when they require a common hub.
\end{lemma}
\begin{proof}
At least \( m - i + 1 \) rows miss a required neighbor of every slot in the family. For one such row choose one missing hub for each slot. The slots assigned to the same hub form a singleton or a pair. The pairs form a matching in \( J[ \mathcal S ] \). Conversely the pairs of any maximum matching can each be blocked by one common missing hub. This proves the count. Distinct excluded rows charge distinct pairs.
\end{proof}
Once all these families satisfy Hall's condition, a system of distinct representatives \cite{Hall} supplies every required row simultaneously. Trial assignments used to verify small families can be released before this last step.

%% file: nopair.tex
\section{Forests without an edge component}\label{sec:nopair}
\subsection{What can be grouped}
Here all even paths have order at least four. Write \( F = F_0 \sq zP_3 \), where \( F_0 \) has \( Q = q - z \) odd paths, each of order at least five. Put \( N_0 = N - 3z \) and \( b_0 = b - z \). If \( Q > 0 \), then
\[
 N_0 = 2b_0 + Q + 4, \qquad b_0 \ge 2Q + 2( 1 - \eta ).
\]
An even path of order \( 2d \) contributes exactly \( d \) to the matching number. We can therefore concatenate the even paths into two nonempty even groups when there is more than one, and undo the concatenation by cutting the paths. This keeps \( \eta \). Combining two odd paths would raise the matching number by one and would change the linear term. In fact any forest containing \( F_0 \) with matching number at most \( \nu( F_0 ) \) must have at least \( Q \) odd components, by the identity between order and matching number.

We use the following assertion on complete colored graphs in the folding step. The reduction to a forest without triples also needs the case of a single triple with even paths.

\begin{proposition}\label{prop:nopair}
If \( F \) is mixed and contains no edge component, then for every \( n \ge N \) the upper bound in \eqref{eq:main} holds with \( \delta = 0 \).
\end{proposition}

Two ranges can be treated without the finite packing inputs. Lemma~\ref{lem:outer} gives a direct path comparison on the first hosts and a deletion argument for \( n \ge 60N \). For \( b \ge 20( q + 2 ) \) a single cover argument proves the proposition for every host, including \( n = N \). Appendix~\ref{app:cover} gives this argument. We explain next how to separate the estimates that depend on \( Q \) from the arguments that do not.

\subsection{The two prefixes and the free positions}\label{sec:freepositions}
First take \( z = 0 \). We use the representative of \eqref{eq:partition}. Its internal cycles have order at most \( N_0 - 2 \). Let \( C \) be a longest one, of order \( c \). Section~\ref{sec:twosucc} gives the successor argument for the graph within its part. For a vertex \( x \) off \( C \), mark its neighbors on \( C \) and call them anchors. A gap of length two has a middle that can be exchanged for \( x \). The two orientations count the same missing anchor incidences from different sides. In particular, a missing pair charged in both orientations has total weight one when we take the mean.

Given a set \( H \) of \( b_0 \) hubs, put \( Y = V( K_n ) \setminus H,\ M_0 = n - b_0 \). Let \( E = e_R( Y ) \) and let \( D_0 \) count missing crossings. For \( X = ( n_* - n )_+ \), with \( n_* \) calculated for \( F_0 \), the forcing count gives
\begin{equation}\label{eq:cutbasic}
 D_0 + b_0X + 2 + \eta \le E.
\end{equation}
Indeed the representative has at most \( B_{b_0}( n ) - D_0 \) edges meeting \( H \). When \( H \) is chosen by minimizing \( E \) among \( b_0 \)-subsets of a prescribed cover \( T \), a vertex in \( T \setminus H \) has at most \( f \) neighbors in \( Y \), where \( f \) is the minimum crossing degree of a hub. To see this, interchange the vertex with a hub attaining \( f \). This comparison is available only for vertices eligible in the minimization.

In the alternating construction there are two choices.
\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}lYc@{}}
\toprule
Even paths & Edges fixed before alternation & Hubs saved\\
\midrule
One & Start the even path with a rainbow \( P_4 \). At order four this is the whole path. & 2\\
Two groups & Start each even path with a separate edge. The two edges must have different colors. & \( 1 + 1 \)\\
\bottomrule
\end{tabularx}
\end{center}
Both choices use four rows. Each continuing prefix needs an edge from its last row to its first hub. If there are two such entrances their hubs must be different. In the second construction neither edge is a component of the target. Both are continued. Some cycle constructions use a longer prefix and delete a hub accordingly. The counts below concern exactly the displayed prefixes.

Delete the four occupied rows and ban the prefix colors on the crossing representative. Use the actual remaining degrees. There are
\begin{equation}\label{eq:budgetrow}
 M = M_0 - 4, \qquad \lambda = N_0 - b_0 - 4 = b_0 + Q
\end{equation}
free rows and demands, respectively, so \( M - \lambda = n - N_0 \). In particular no row is available merely because a deficit was estimated at the real transition. The entrance edges already chosen use the occupied rows and are distinct from every available free edge.

\subsection{Small demands and the middle of a five-vertex path}\label{sec:centres}
We record how to use an incidence estimate on a given cut. In these statements the deficit \( D \) is computed after all specified color bans. Two tests are particularly useful.

\begin{lemma}\label{lem:star}
Suppose \( M \ge \lambda + 3 \), \( \lambda \ge 4 \), \( D < 2( M - 3 ) \), and some free row sees all hubs. Suppose every hub has a second free neighbor. If the center of a star of pairs with only one common neighbor can be put in a position incident with at most one unfilled two-hub slot, the remaining positions can be assigned simultaneously.
\end{lemma}
\begin{proof}
Two disjoint such pairs or a triangle would cost two missing incidences at every other row. Thus all these pairs, if any, have a common center. There is a common free row for every list and at most one list of size one. For \( 3 \le i \le \lambda \), \( \lceil i/2\rceil( M - i + 1 ) \ge 2( M - 3 ) \) by the endpoint test at \( 3, 4, \lambda \). Lemma~\ref{lem:hall} settles the rest. A free terminal hub of an odd path or the first hub after a prescribed entrance has at most one unfilled two-hub slot.
\end{proof}

The actual incidence graph carries more information than its degrees. Here is an exact way of distinguishing the two uses of degree estimates.
\begin{lemma}\label{lem:weights}
For each hub \( h \) let \( d_h \) be its number of missing incidences to \( M \) free rows. Give a slot weight \( d_h \) if it needs \( h \) alone and \( d_h + d_j \) if it needs \( h, j \). Write the weights in nonincreasing order \( w_1, \ldots, w_\lambda \). If \( w_i \le M - i \) for all \( i \), all demands can be met. If the graph on the hubs formed by the pair demands is bipartite, these inequalities are necessary for a guarantee valid for \emph{every} incidence graph with those deficits.
\end{lemma}
\begin{proof}
A failing \( i \)-set excludes at least \( M - i + 1 \) rows from each of its lists. Conversely if \( w_i \ge L = M - i + 1 > 0 \), arrange \( L \) specified rows in order. Make each left hub miss the first \( \min( d_h, L ) \) and each right hub the last \( \min( d_h, L ) \) rows of this block. Spend remaining misses elsewhere. Each of the \( i \) heavy slots loses the whole block. Their union has at most \( i - 1 \) rows. If \( \lambda > M \) the assertion is immediate.
\end{proof}

In particular a bound for just one end of a link cannot guarantee the middle row of \( P_5 \). That component needs a row common to two terminal hubs. The two end rows need one neighbor each. For longer odd paths the two terminal hubs instead meet the first and last interior hubs. When the odd order is seven, these two incidences have the same interior hub and must still be counted separately.

\begin{lemma}[Combining the lists]\label{lem:allslots}
Fix the hub order and the entrances. Let \( \mathcal C \) be the family of links involving terminal hubs that require a common neighbor. Suppose these links admit a simultaneous assignment. Suppose each other list has at least \( a \) rows. If for every \( i > a \) and every \( i \)-set \( \mathcal S \) of slots
\[
 D < ( i - \nu( J[ \mathcal S ] ) )( M - i + 1 ),
\]
then the entire system is feasible.
\end{lemma}
\begin{proof}
Release the provisional assignment, keeping the identities of the pairs. A family of size at most \( a \) either contains a list of size at least \( a \), or is covered by the provisional assignment. For the other sizes use Lemma~\ref{lem:hall}. Thus a single application of Hall gives all the rows. If a middle row is permanently prescribed instead, remove it from every other list and remove its own slot before applying this test.
\end{proof}

For example, when every demand outside \( \mathcal C \) is a singleton of size at least \( r' \) or a link between two interior hubs with at least \( 2Q \) choices, the small-family test uses \( a = \min( r', 2Q ) \). One cannot reserve all the trial rows and still use the old list sizes.

An exchange of two odd terminal labels preserves the singleton lists as a collection. To test the two changed boundary links with lists \( A, B \), let \( \mathcal L \) consist of the unchanged slots, and write \( N( \mathcal T ) \) for the union of the lists in \( \mathcal T \subseteq \mathcal L \). Suppose \( \mathcal L \) is matchable. Put \( \sigma( \mathcal T ) = |N( \mathcal T )|-|\mathcal T| \). Hall applied with zero, one or two of the new links shows that the exchange succeeds precisely when
\[
\begin{aligned}
 |A \setminus N( \mathcal T )|,\ |B \setminus N( \mathcal T )|& \ge 1
 &&\text{if }\sigma( \mathcal T ) = 0, \\
 |( A \cup B ) \setminus N( \mathcal T )|& \ge 2 - \sigma( \mathcal T )
 &&\text{if }\sigma( \mathcal T ) \le 1.
\end{aligned}
\]
The old boundary links are absent from \( \mathcal L \). This matters even when just one of the two was previously assigned. The sets of slack zero are closed under unions, by submodularity, so a one-link test requires just their largest union.

\subsection{How the finite interval is used}
For \( Q \ge 7 \) the finite argument has two ranges
\begin{equation}\label{eq:twobands}
 2Q \le b_0 \le 3( Q + 2 ), \qquad b_0 \ge 3( Q + 2 ).
\end{equation}
For two even groups the lower endpoint is \( 2Q + 2 \). The interval to be proved in both ranges is
\[
 N_0 \le n \le \lceil n_*\rceil, \qquad
 n_* = \frac{\cb{N_0 - 2} + \cb{b_0 + 1} - \eta}{b_0}.
\]
Proposition~\ref{prop:finite} proves this assertion throughout the two ranges. The proof in Appendix~\ref{sec:finiteinputs} rules out a cycle of order \( N_0 - 2 \). For shorter cycles, Appendix~\ref{app:extract} constructs the cut to which the packing argument in Appendix~\ref{app:pack} applies. The two bounds are imposed on the same representative. Only the small exterior-count alternative allows a new choice of hubs without a restriction on the eligible vertices.

\subsection{Passing the transition with no triples}\label{sec:later}
We give the larger-host step for \( Q \ge 7 \). On the least failing later host the preceding palette bound is linear, including equality at a tie. A vertex deletion must lose at least \( d = b_0 + 1 \) colors exclusive to that vertex. Thus \( \delta( R ) \ge d \) for every full representative \( R \). Here \( N_0 = 2d + Q + 2 \).

Suppose first \( R \) is disconnected or has a cut vertex. In the first case use the components as sides, and in the second use the components after removing the cut vertex. Every side has order at least \( d \) and minimum internal degree at least \( d - 1 \). Put aside the \( \lceil( Q + 3 )/5\rceil \) shortest odd paths. Their total order \( S \) satisfies \( Q + 3 \le S \le d \), since their number is at most \( 2Q/5 \), the total odd order is at most \( 2b_0 + Q \), and \( b_0 \ge 2Q \). A side of order at least \( 2d - 1 \) gives a path of order at least \( N_0 - S \), and a second side supplies the set-aside paths. The connected path bound gives both paths directly.

If all sides have order at most \( 2d - 2 \), join two components of a disconnected graph by a host edge, banning its color first. Their minimum degrees are still at least \( d - 1 \), so Dirac supplies cycles that open at the joining endpoints. At a cut vertex use the two representative spokes to it, with no ban, and open the two cycles at their neighbors. If there are exactly two sides this spans the host. Otherwise the joined path has at least \( 2d \) vertices and a third side supplies the set-aside paths.

Now suppose that \( R \) is 2-connected. Let \( C \) have maximum order \( c \). By Dirac and the opening argument, \( 2d \le c \le N_0 - 2 \). Its exterior is independent. Indeed, if there is an exterior edge, take a longest exterior path of order \( t \ge 2 \) with its first end attached to the cycle. If \( t \ge d \), then \( c + t \ge N_0 \). Otherwise the far end has at least \( D = d - t + 1 \ge 2 \) cycle neighbors. Reversal is now eligible, so the first end has as many. Let their contact sets be \( A, B \), and put \( z' = |A \cap B| \). Each cyclic gap of their union is at least two, and at least \( \max( 2, z' ) \) gaps have ends available to different witnesses. These gaps have length at least \( t + 1 \), by the detour through the path. Thus
\[
 c \ge 2|A \cup B|+( t - 1 )\max( 2, z' ).
\]
For \( t = 2 \) this gives \( c \ge 3( d - 1 ) \). For \( t \ge 3 \) it gives \( c \ge 4D + 2( t - 3 ) \). In both cases \( c + t \ge 3d - 1 \ge N_0 \), a contradiction.

Take any outsider \( x \) and put \( I = N_C( x )^+ \). The successor switch in Section~\ref{sec:full} bounds the degree of any other outsider touching \( I \) by \( c - 2d + 1 \le Q + 1 < d \). Thus \( Y = I \cup ( V( R ) \setminus V( C ) ) \) is independent. Its complement \( T \) has size at most \( d + Q \). On the present hosts,
\[
 |Y|-|T| \ge n - 2d - 2Q \ge Q + 2
\]
by \eqref{eq:cross} and \( b_0 \ge 2Q \).

Use the bipartite graph on \( Y, T \) consisting of representatives of colors exclusive to their endpoint in \( Y \). Each row has degree at least \( d \). A maximum matching leaves two rows \( y_0, y_1 \) unmatched. Use the genuine host edge \( y_0y_1 \) as the start of the concatenation of the even paths, which now has some order \( 2a \). Delete \( y_0 \) and ban this edge's color. The matching remains maximum. Only \( y_1 \) can lose a neighbor, since the color of \( y_0y_1 \) cannot be exclusive to a third row.

Orient nonmatching edges from \( Y \) to \( T \) and matching edges back to \( Y \). A longest simple directed path starting at the unmatched \( y_1 \) ends in \( Y \). Indeed a final \( T \)-vertex either augments the matching or has an unused mate to which the path extends. Its mate cannot occur earlier, since each matched row was entered through its mate. Every neighbor of the final row lies on the path. Hence the path has at least \( 2d - 1 \) vertices. Use its first \( 2a - 1 \) vertices after \( y_0 \). Every remaining row has at least \( d - ( a - 1 ) \) neighbors, and the surplus of rows over hubs is at least \( Q \). This degree equals the sum of the remaining odd half-lengths. Recompute a maximum matching and repeat from an unmatched row. A prefix of order \( 2a_i + 1 \) uses \( a_i \) hubs, loses at most \( a_i \) neighbors at any remaining row, and decreases the surplus by one. This proves the packing. The lone host edge has its color banned throughout.

\subsection{Restoring triples and completing the reduction}
If \( Q = 0 \), keep one triple and all the even components. Otherwise keep \( F_0 \). The initial assertion is available for \( Q \ge 7 \) by Proposition~\ref{prop:finite} and Section~\ref{sec:later}. The smaller initial assertions are proved as specified in Section~\ref{sec:inputlist}. Restore the remaining triples one at a time by Lemma~\ref{lem:restore}. At each application the predecessor \( J = G - P_3 \) has parameters \( N - 3, b - 1, \eta \) and is available at both \( n - 1 \) and \( n - 3 \). In particular the latter may be a spanning host and still has no edge component. This gives Proposition~\ref{prop:nopair}.

%% file: spanning.tex
\section{A spanning forest with an edge component}\label{sec:span}
\subsection{The three exterior vertices}
Assume \( n = N \) and \( \delta = 1 \). Give a clique of order \( N - 3 \) private colors. A common new color outside gives the first lower bound. If \( F \) has no \( P_3 \), give the three remaining vertices labels from two new colors, using both. Color every edge from one of the three vertices to the clique, and the opposite edge in their triangle, with its label. To cover all three vertices with at most two differently colored edges, one must use a whole exterior \( P_3 \). This gives the extra color in \eqref{eq:span} using the exterior coloring for perfect matchings of Fujita, Kaneko, Schiermeyer and Suzuki \cite[Figure~2(a)]{FKSS}.

We use the converse observation. Suppose a representative on a set of \( N - 3 \) vertices remains Hamiltonian after any two color bans. An exterior edge and a disjoint spoke of different colors suffice. Ban their colors, open the cycle at the spoke, and keep the edge as the prescribed \( P_2 \). If this is impossible, all spokes have the color of the opposite edge. At least two exterior colors occur when the palette exceeds \eqref{eq:span}. If \( P_3 \) is prescribed, take it in the exterior triangle. Otherwise the clique must be fully rainbow and the three exterior colors must be distinct and absent from it. Use one spoke as a \( P_2 \), and the other two outsiders at opposite ends of a path through the remaining clique.

For \( N < 9 \) the possibilities and maximum avoiding values are
\[
\begin{array}{c|cccc}
 F & P_3 \sq P_2 & P_3 \sq 2P_2 & P_5 \sq P_2 & 2P_3 \sq P_2\\ \hline
 \ar( N, F )&2&7&8&11 .
\end{array}
\]
See \cite[Propositions~3.3 and 6.1]{BGR}, \cite[Lemma~7 and Theorem~8]{JJ} and \cite{JJspan} or \cite[Theorem~1.1]{Short}, respectively.

\subsection{Degree indices after reserving an edge}
Let \( N \ge 9 \), \( m = N - 2 \), \( c = 2 + \ind_{\{P_3 \notin F\}} \), where membership here means membership as a component. Take \( K = \cb{m - 1} + c \) colors and a minimum-loss reserve \( uv \) as in Lemma~\ref{lem:price}. A Hamilton path in \( G \) suffices. If \( G \) has an isolated vertex, \( D \le 3 \) and the graph on the other \( m - 1 \) vertices misses at most one edge. Two further bans leave at most three missing pairs. Since \( m - 1 \ge 6 \), the preceding observation applies.

Otherwise \eqref{eq:cone} gives \( 2 \le i \le \lfloor m/2\rfloor \). The \( i \) vertices of smallest degree meet at most \( i( i - 1 ) \) edges, and \( D \le 2i + 1 \). Hence
\begin{equation}\label{eq:span-index}
 \frac{i^2 - 7i + 2c}2 + ( i - 1 )( m - 2i ) \le 0 .
\end{equation}
When \( m \ge 2i + 2 \), this leaves only \( ( m, i, c ) = ( 7, 2, 2 ), ( 8, 3, 2 ) \). Indeed \( i \ge 4 \) gives a positive left side already at \( m = 2i + 2 \), and \( m \ge 7 \) for \( i = 2, 3 \). Both cases give equality. The low vertices are independent, all of degree \( i - 1 \), and the complement is \( K_5 \). The second degree bound in \eqref{eq:cone} allows only \( i - 1 \) clique vertices to meet the low set, so the low vertices have identical neighborhoods. Take two low vertices and one common neighbor as the prescribed \( P_3 \). The remainder has a Hamilton path, since any third low vertex still has its second neighbor.

\subsection{The even middle index}
Suppose \( m = 2i \). By \eqref{eq:span-index}, \( 4 \le i \le 6 \). Group the components other than the reserve into two odd paths. This is possible because the number of odd components is even and positive. If \( D \ge 2i \), then \( \delta( G ) \ge i - 1 \). Two disjoint \( i \)-cliques fall short of the required edge count by at least \( i^2 - 4i + c \), so \( G \) is connected. There is a path on at least \( 2i - 1 \) vertices. If one vertex is omitted by a longest path, it sees no endpoint and no consecutive pair. It must therefore see exactly the even positions. Shorten the first requested odd path by one at its last end and restore it with this vertex.

If \( D \le 2i - 1 \), take \( i + 1 \) vertices \( L \) of degree at most \( i - 1 \) using \eqref{eq:cone}. Write \( H = V( G ) \setminus L \). Put
\[
 E = \cb{i - 1} + ( i + 1 )( i - 1 ) - e( G ) \le ( -i^2 + 7i - 8 )/2.
\]
This counts missing pairs of \( H \), the sum of the low degree deficits, and \( e( G[ L ] ) \). At most \( E + e( G[ L ] ) \) crossings are missing. For \( E \le 1 \) or independent \( L \), at most two are missing. Place the vertices of \( H \) and \( L \) in independent uniform random orders in the two alternating paths, both beginning and ending in \( L \). The expected number of missing edges used is at most \( 4/( i + 1 ) < 1 \).

It remains to take \( i = 4 \) and at least one low edge. The two orders are 3 and 5. A unique low edge accounts for at least two of at most three crossing misses. Extend it through a hub. The remaining three low vertices and two hubs have at most one missing crossing and give the longer path. Two incident low edges give the shorter path, and the other two low vertices see all three hubs. For two disjoint low edges each endpoint sees two hubs. Extend one edge to a hub. Extend the other through a remaining neighbor, the last low vertex and the last hub.

\subsection{The odd middle index}
Now \( m = 2i + 1 \), \( i = 3, 4 \). Put \( M = \cb{i + 1} + i( i - 1 ) \). We have
\begin{equation}\label{eq:oddmiddle}
 D \ge \cb i + c, \qquad M - e( G ) \le 2i + 1 - \cb i - c.
\end{equation}
Thus \( \delta( G ) \ge i - 1 \), using equality \( e( G ) = M \) when \( i = 3, D = 5 \).
Close nonedges of degree sum at least \( 2i \) for a Hamilton path. If there are \( s \) universal vertices then \( s \le i - 1 \), since otherwise they link all the other vertices in a path. Every other vertex has degree at most \( i \), and the vertices of degree \( i \) among them form a clique of size at most \( i + 1 - s \). The degree sum is at most \( 2i^2 + is \).

For \( s \le i - 2 \), at \( i = 4 \) inequality \eqref{eq:oddmiddle} gives degree sum at least 42 against at most 40. At \( i = 3, c = 3 \) it gives at least 22 against at most 21. For \( i = 3, c = 2 \) only \( s = 1, e( G ) = 10 \) remains. No edge was added. Removing the universal vertex leaves degrees \( 2, 2, 1, 1, 1, 1 \), with the two vertices of degree two adjacent. The graph is \( P_4 \sq P_2 \), and the universal vertex extends the edge to a \( P_3 \).

Otherwise the \( i - 1 \) universal vertices \( H \) leave \( i + 2 \) vertices \( L \) with at most one internal edge. Two edges would reduce \( L \) to \( i \) disjoint path pieces, allowing singletons, that \( H \) could join. We now use only the original representative. If \( G[ L ] \) is empty, every low vertex sees all of \( H \), and \( D \ge \cb i + c + 1 \ge 2i \). Assume \( d_R( u ) \ge d_R( v ) \). The reserve comparison in Lemma~\ref{lem:price} gives \( d_R( u ) \le i + 1 + \epsilon_u - \epsilon_v \) at every low vertex. Degree \( i + 2 \) would require every low neighbor as well as \( v \). At degree \( i + 1 \) every low neighbor of \( v \) also sees \( u \). Since \( d_R( u ) + d_R( v ) \ge 2i + 1 \), these are the only possibilities. Two lows therefore miss both reserve vertices and their pair costs at most \( 2i - 1 \), a contradiction.

Finally let \( pq \) be the only original edge in \( L \). The other \( i \) low vertices are complete to \( H \). For \( D \ge 2i \) at least one meets a reserve vertex, since otherwise two of them again give a cheaper pair. Use \( pq \) as the new reserve, start with \( u, v \) in the appropriate order and the indicated low vertex, and alternate through \( H \) and the remaining low vertices. All edges lie in \( R \). For \( D < 2i \) only \( i = 3, c = 2, D = 5 \) remains. Equality gives the full join and the hub edge. Use \( p, q \), one hub and a third low vertex as \( P_4 \), leaving a \( P_3 \) through the other hub. In both seven-vertex residual cases the \( P_3 \) is prescribed and the four other vertices may be split as required. This proves \eqref{eq:span}.

%% file: fold.tex
\section{Folding a path and an edge}\label{sec:fold}
\subsection{Induction and the two flags}
We turn to the remaining case, \( P_2 \) present and \( n > N \). Keep one actual \( P_2 \) apart and concatenate all other even components, if present, into one path \( P_{2d} \). Cutting this path back into its pieces will finish the original problem. The operation preserves \( b, N \) and \( \eta \). We allow \( d = 1 \), which means that the grouped target still has two edge components.

Here and until the end of Section~\ref{sec:core} put
\begin{align}
 k&= N - 3 = 2b + q + 1, \qquad C = \cb k, \qquad w = n - N + 1 \ge 2, \nonumber\\
 A&= q( q + 1 )/2 - \eta, \qquad x = b/2 + q - 3/2 + A/b, \nonumber\\
 K&= C + 2 + \xi = B_b( n ) + 2 + \eta + b( x - w )_+, \qquad \xi = b( w - x )_+ .
 \label{eq:fold-palette}
\end{align}
The variable \( w \) counts unused vertices after a single fold. The real transition is \( w = x \). We may suppose \( b > 0 \). Forests consisting entirely of \( P_3 \)'s and \( P_2 \)'s have the asserted value by \cite[Theorem~1.1]{Short}. Outside that case \( b \ge q \).

We argue by induction on \( q \), and for fixed \( q \) use the first host at which the bound fails. The table lists the argument used at each stage. The induction on the host order is for a fixed forest, while each reduction of the odd count may change the path lengths.
\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}lYl@{}}
\toprule
Odd count & Case to be supplied & Argument\\
\midrule \( 1 \) & All odd and even lengths & Section~\ref{sec:one}\\
\( 2 \) & With or without a triple & Section~\ref{sec:cycle}\\
\( q \ge 3 \) & A component \( P_3 \) is present & Section~\ref{sec:triple}\\
\( 3, 4 \) & Every odd order is at least five & Section~\ref{sec:cycle}\\
\( 5 \) & Every odd order is at least five & Section~\ref{sec:core}\\
\( q \ge 6 \) & Every odd order is at least five & Section~\ref{sec:core}\\
\bottomrule
\end{tabularx}
\end{center}
In this table a \emph{triple} means a component \( P_3 \). We complete each smaller odd count on \emph{all} nonspanning hosts before passing to the next count.

\subsection{Finding a folded copy}
A \emph{fold} replaces \( P_{2a + 1} \sq P_2 \) by \( P_{2a + 2} \). It removes one vertex and one odd component and preserves the matching number and the number of even components. Choose a longest odd path first. If there is just one actual edge component and \( q \ge 2 \), Section~\ref{sec:nopair} forces the folded copy. Indeed its clique order is \( ( N - 1 ) - 2 = k \) and its linear term is unchanged. If \( q = 1 \), Yuan's path theorem \cite[Theorem~1]{Yuan} gives the single folded path for \( a \ge 2 \). With a further even component, use the all-even theorem \cite[Theorem~2.2]{Unified} for the two even paths. When \( d = 1 \) its matching formula has an even smaller clique term. The small cases already disposed of do not require this step.

If two edge components remain and \( q \ge 2 \), first try a single fold at either of two designated odd paths, taking the two longest. If neither folded copy exists, fold both pairs, one with each designated path. The result has no edge component, has order \( N - 2 \) and the same \( b, \eta \). It is forced by Section~\ref{sec:nopair} or, if \( q = 2 \), by the two-even-path case of \cite[Theorem~2.2]{Unified}. In this second situation, undoing just one designated fold is already a contradiction. The choice of the two designated paths stays fixed.

Let \( \theta = 0 \) for one fold and \( \theta = 1 \) for two. Extend the rainbow copy to a full representative \( R \), denote its support by \( S \), and set \( W = V( R ) \setminus S \). Thus
\begin{equation}\label{eq:fold-size}
 |S| = k + 2 - \theta, \qquad |W| = w + \theta.
\end{equation}
An edge of \( R[ W ] \) would supply the reserved edge while we cut the last vertex off a folded path. Hence \( W \) is independent. This conclusion holds for every replacement of the displayed blocks by paths in \( R \) of the same orders. We shall use it also after an exchange.

\subsection{Contacts with a block}\label{sec:contact}
Number a block \( v_1, \ldots, v_L \). For a row \( y \in W \) mark the indices it sees in \( R \) and append the two sentinel indices \( 0, L + 1 \). A gap is the difference of two successive indices on this list. A unit gap inserts \( y \) in the path, with the endpoint interpretation at a sentinel. A gap of two allows the intervening vertex to be replaced by \( y \). No other unused row can then see the freed vertex, by the independence just proved. A gap of three replaces two consecutive vertices by \( y \) and releases their edge.

On a folded block neither a unit gap nor a gap of three is possible. In the first case the extended path splits into \( P_{2a + 1} \sq P_2 \), and in the second the shortened path and the released edge do the same. The gap lengths sum to \( 2a + 3 \). They are at least two and at least one is odd, hence at least five. The number of contacts is at most \( a - 1 \).

On an ordinary block two different free rows cannot use distinct unit gaps, since the resulting \( P_{L + 2} \) splits into \( P_L \sq P_2 \). Nor can one use a gap of three while the other inserts at a unit gap that survives the replacement. In either case cut a folded block back to its original odd order. These tests give the following bounds.

\begin{lemma}\label{lem:contacts}
Let \( l = |W| \ge 3 \).
\begin{enumerate}[(i)]
\item On an ordinary block \( P_{2t + 1} \), if two rows have at least \( t \) contacts each, both see exactly \( v_2, v_4, \ldots, v_{2t} \), and every other row sees a subset of these positions. Call this the canonical case. Otherwise all but one row have at most \( t - 1 \) contacts and the total is at most \( ( t - 1 )l + 3 \).
\item On \( P_{2d} \) the total is at most \( dl \). We may set one row aside so that every remaining row has at most \( d \) contacts and at most one unit gap.
\item The total across all blocks is at most \( bl \). If there is no canonical block then all but at most \( q \) rows have degree at most \( \rho = b - q + 1 - \theta \).
\end{enumerate}
\end{lemma}
\begin{proof}
A row of at least \( t \) contacts on an odd block with no unit gap sees exactly the even positions. It can replace any odd position, so no other row sees an odd position. Otherwise two such rows would have to share a sole unit gap. With \( t \) contacts and one unit gap, the gap sum \( 2t + 2 \) forces one three-gap. This leaves the other row's insertion intact. More contacts require more unit gaps.

Suppose the exceptional odd row has \( t - 1 + e \) contacts. If \( e > 3 \) it has at least four unit gaps. Every other row then has neither a unit gap nor a three-gap. With \( t - 1 - h_i \) contacts, it has at least \( t - 1 - 2h_i \) two-gaps, by summing gaps of length two or at least four. Their middles are missed by the exceptional row. Hence \( e \le 3 + 2h_i \). Summing this over at least two other rows gives the total in (i). If there is no row with \( t \) contacts, remove the unique row with two or more unit gaps if one exists. This last choice will be useful later.

On an even block a row with \( d + e \) contacts, \( e \ge 1 \), has at least \( 2e + 1 \) unit gaps. All others have at most \( d - 1 \) contacts. For \( e \ge 2 \) a row with \( d - h_i \) contacts has no unit or three-gap, and has at least \( d + 2 - 2h_i \) two-gaps. Hence \( e \le 2h_i - 2 \). This proves (ii), taking as exception the row with multiple insertions even when its degree is only \( d \). Finally each folded block costs one less than the original odd matching budget. Adding the ordinary contributions, and remembering the one or two actual pairs that were folded, gives (iii).
\end{proof}

For \( w > \lceil x\rceil \), a row of degree at most \( b \) can be deleted. The loss of colors is no greater than its degree in the representative, while the forcing count drops by \( b \). Thus apart from the boundary \( w = 2 \), it suffices to use \( w \le \lceil x\rceil \). In particular a ceiling above a noninteger transition still carries the linear surplus \( \xi \).

\subsection{Removing a canonical odd block}\label{sec:peel}
Suppose \( q \ge 2 \), \( w \ge 3 \), and an ordinary \( P_{2t + 1} \) has the two canonical rows. The \( t \) even positions will serve as hubs. Delete these hubs and a set of \( t + 2 \) rows consisting of the \( t + 1 \) odd positions of the block and one canonical row. Any two of the latter set can be exposed at the same time by using the two canonical donors as needed. The original block edges and the donors' even-position edges all lie in \( R \).

No two of the deleted rows are adjacent in \( R \), since both can be exposed. Exposing each in turn also excludes any edge from it to a remaining unused row. The bound on edges to other blocks is an aggregate bound. Merge all remaining colors represented at the deleted hubs into a single class. The total loss is at most
\begin{equation}\label{eq:peel}
 B_t( n ) + ( b - t )( t + 2 ) = B_b( n ) - B_{b - t}( n - 2t - 2 ).
\end{equation}
Here is the aggregate justification of the row term. On a folded block the individual bound applies. On any remaining ordinary block the insertion and replacement tests apply to each pair of the \( t + 2 \) rows, since those two can be exposed at once. The proof of Lemma~\ref{lem:contacts} uses just these pair tests. Its total bound applies to this collection because \( t + 2 \ge 3 \). Thus only the sum of the \( t + 2 \) degrees is needed in \eqref{eq:peel}.

The predecessor has parameters \( q - 1, b - t, w - 1 \) and the same \( \eta \). Its host is nonspanning. Substitution gives
\[
 ( x - w ) - ( x' - w' ) = \frac t2 + \frac{qb - tA}{b( b - t )}
 \  \ge \ \frac t2 + \frac{( 2 - t )q}{2b} > 0 .
\]
The inequality uses \( b \ge q + t - 1 \), valid because a longest odd path was folded and the short-only case has already been removed. In particular \( b - t > 0 \). The difference is at least \( 1/2 \) for \( t = 1 \) and at least one for \( t \ge 2 \). When the predecessor clique term is active, multiplying by \( b - t \le b \) shows that \eqref{eq:peel} still leaves its full forcing palette.

The smaller forest uses at most one of the merged colors. Of the \( t + 2 \) available slots around the deleted hubs we need \( t + 1 \). Use the original path unless an edge color conflicts, in which case replace its odd-position endpoint by the extra canonical row. All these edges belong to the original full representative. This restores the entire prescribed path. Throughout a double fold we remove only ordinary blocks, so its two designated paths are never lost.

\subsection{The first nonspanning host}\label{sec:firsthost}
For \( w = 2 \) the grouped theorem suffices when \( N \) is even and \( N \ge 18 \), or when \( N \) is odd and \( N \ge 15 \). Keep a genuine pair and put all remaining vertices into one path. For odd \( N \), Section~\ref{sec:one} below for a sole pair gives the clique term through \( \lfloor( 5N - 11 )/4\rfloor \). For even \( N \), \cite[Theorem~2.2(3)]{Unified} gives it through \( \lfloor( 5N - 14 )/4\rfloor \). Neither application uses the canonical deletion. In particular this covers the order \( 17 \) at the lower endpoint for three odd paths of order at least five. Equivalently for \( N = 2h \) the excess of \( \cb{N - 3} \) over the grouped linear count before the final common color is \( ( h - 2 )( h - 9 )/2 \). For \( N = 2h + 1 \) it is \( ( h - 2 )( h - 7 )/2 \).

For the small first hosts we will use a two-row version of the contact bound. On an ordinary odd block of order \( 2t + 1 \) with \( t \le 3 \) the sum is at most \( 2t + 1 \). On an ordinary even block of order \( 2d \) with \( d \le 4 \) it is at most \( 2d \). To see the even bound, in a violation the larger count \( j \) is at least \( d + 2 \) and the smaller \( r \) is positive. The larger row then has at least five insertions. The other has gaps two or at least four. Each two-gap forces one different missed middle in the larger row. With at most one long gap there are at least \( r \) such misses. With at least two long gaps the sentinel sum is at most nine, so only \( d = 4, r = 1 \), gaps 4 and 5 and \( j = 8 \) remain. If the smaller row \( y \) sees \( v_4 \) and the larger \( x \) is universal, keep \( v_1v_2 \) and use
\[
 y, v_4, v_3, x, v_5, v_6, v_7, v_8 .
\]
Reverse for \( v_5 \). For the odd bound, a violation similarly gives \( j \ge t + 2 \), and the only two-long-gap case is \( t = 3, r = 1, j = 7 \) with gaps 4 and 4. The same path ending at \( v_7 \) works. Both contradictions supply the omitted pair. Two folded blocks already give three unused rows.

%% file: oneodd.tex
\section{One odd path and a reserved edge}\label{sec:one}
\subsection{A common residual bound}
For one odd component the target after grouping is \( P_{2a + 1} \sq P_2 \), possibly with an additional \( P_{2d} \). Write \( s = b + 1 \). Thus \( s = a \) in the first case and \( s = a + d \) in the second. The cases \( s = 1 \) and \( s = 2, \eta = 0 \) are short forests. Put
\[
 M = n - 2 = 2s + w, \qquad y = w + 1, \qquad
 \xi = \big( ( s - 1 )( y - s/2 ) - ( 1 - \eta )\big )_+ .
\]
The palette to exclude is \( \cb{2s} + 2 + \xi \).

In the sole-pair case the folded path is \( P_{2s + 2} \) and every outsider has degree at most \( s - 1 \). In the other case it suffices to prove the sole-pair case first. For \( w = 2,\ s \ge 6 \), grouping all but the reserve into \( P_{2s + 1} \) gives the clique term since \( y \le s/2 \). For \( w = 2,\ s \le 5 \) use the two-row even calculation in Section~\ref{sec:firsthost}, since \( d \le 4 \). For \( w \ge 3 \) use Lemma~\ref{lem:contacts}. In every remaining case the two cheapest outside vertices and the ban of their edge color cost at most \( 2s - 1 \). Choose \( G \) by Lemma~\ref{lem:price}, minimizing its component count after minimizing the loss. We have
\begin{equation}\label{eq:qone}
 D \le 2s - 1, \qquad e( G ) \ge B_{s - 1}( M ) + 1 + \eta, \qquad P_{2s + 1}\not \subseteq G .
\end{equation}
The last exclusion follows by cutting such a path into the nonreserved components.

\subsection{The connected bound and its equality case}
Let \( \ell \) be a maximum cycle order, \( v \) the order of its component, and \( z = M - v \). Cycles in different components have total order at most \( 2s + 2 \). Thus if \( z > 0 \), the remaining graph has at most \( ( 2s + 2 - \ell )( z - 1 )/2 \) edges. Suppose first \( s \ge 3 \). By the cycle bound and \eqref{eq:qone}, \( \ell \ge s + 2 \) for \( s \ge 4 \), and \( \ell \ge s + 3 \) for \( s \ge 5 \). For \( s = 3 \), the possible equality \( \ell = 4 \) requires \( e( G ) = 2( M - 1 ) \) and connectedness.

If \( v \ne 2s \), the main component has at most \( ( s - 1 )v \) edges. For \( v < 2s \) this follows from the clique bound. For \( v > 2s \) use Lemma~\ref{lem:cone} and convexity in \( j \) of
\[
 f_j( v ) = \cb{2s - j} + j( v - 2s + j ), \qquad 1 \le j \le s - 1.
\]
For \( z > 0 \) we obtain \( ( \ell - 4 )( z - 1 ) \le s( s - 3 ) \), hence \( z \le s - 1 \). The empty-core alternative gives at most \( B_{s - 1}( M ) \), a contradiction. In the other alternative write \( r = 2s - j \). If \( v < 2s \), take \( H \) to be the whole component and \( j = 2s - v \). With \( \alpha = ( r - \ell )_+ \), the core \( H \) misses at least \( \alpha( r - 1 )/2 \) pairs by the cycle bound.

For \( j \ge 2 \) this pays the excess of the exterior bound over \( jz \), strictly if \( z > 0 \). Consequently \( e( G ) \le f_j( M ) \). At \( j = 2 \) the gap between \( K - ( 2s - 1 ) \) and \( f_2( M ) \) is
\[
 2s - 2 - 2y + \xi \ge s - 3 .
\]
At \( j = s - 1 \) we have \( f_{s - 1}( M ) = B_{s - 1}( M ) + 1 \). Convexity leaves only equality at \( j = s - 1, \eta = 0, z = 0 \). This includes \( s = 3, j = 2 \).

In this equality case \( H \) is a clique of order \( s + 1 \). Reinsert the last \( s \) deleted vertices in reverse deletion order, obtaining a graph on \( 2s + 1 \) vertices with minimum degree at least \( s - 1 \) and exactly \( \cb{s + 1} + s( s - 1 ) \) edges. Every reinserted vertex contributes \( s - 1 \) edges by equality. If there is no Hamilton path, \eqref{eq:cone} forces the index \( s \). Counting at the first \( s \) vertices forces an independent set of size \( s \) of degree \( s - 1 \) and a complementary clique. The second index allows only \( s - 1 \) of the clique vertices to have a neighbor in this independent set. All \( s \) vertices therefore see the same \( s - 1 \) hubs. The edge between the other two clique vertices starts \( P_{2d} \), using \( d - 1 \) hubs in its continuation. The odd path uses \( a \) hubs. The alternating positions use exactly \( s \) rows, as required.

For \( j = 1 \), the deficit \( \alpha( r - 1 )/2 \) pays the \( \alpha \)-part of the exterior count. If \( v > r \), then \( D \le 5 \) by the first deletion. If \( v = r \), the exterior average degree is below \( 3 + \alpha \), so \( D \le 7 + 2\alpha \). When \( s \ge 5 \) the unused deficit at least \( \alpha( r - z )/2 \) pays \( 2\alpha \). For \( s = 3, 4 \) use \( D \le 2s - 1 \). Since \( v - r + z = y \), the resulting bound is
\[
 K \le \cb{2s - 1} + \tfrac32y + \min( 7, 2s - 1 ) - 1 .
\]
Indeed a nonempty exterior saves \( 3/2 \) from the factor \( z - 1 \), and for \( z = 0 \) all \( y \ge 3 \) vertices cost one each. Substitution of \( \xi \) contradicts the palette. The difference is smallest at \( y = 3 \) or at the real transition, and is positive even with \( 1 - \eta = 1 \).

\subsection{A component of order \texorpdfstring{\( 2s \)}{2s}}\label{sec:onefull}
Now \( v = 2s \). Write \( \alpha = 2s - \ell \) and let \( \mu \) count missing pairs of this component. The other \( w \) vertices contribute at most \( ( 1 + \alpha/2 )( w - 1 ) \) edges and include a vertex of degree at most \( 1 + \alpha \). Hence
\begin{equation}\label{eq:onefull}
 \mu \le ( 1 + \alpha/2 )( y - 2 ) + \min( 2s - 1, 5 + 2\alpha ) - 2 - \xi .
\end{equation}
For \( \alpha = 1 \), Ore's theorem requires at least \( 2s - 2 \) misses. For \( \alpha \ge 2 \), the cycle bound requires at least \( \alpha( 2s - 1 )/2 \). Neither fits. To see this for \( s \ge 6 \), maximize at \( y = s/2 + ( 1 - \eta )/( s - 1 ) \) to get
\[
 \mu \le s/2 + 1 + \alpha( s/4 + 1 ) + ( 1 + \alpha/2 )/( s - 1 ).
\]
For \( s = 3, 4, 5 \) take \( y = 3 \) in \eqref{eq:onefull}, retaining the minimum and using \( \alpha \le s - 2 \). In particular at \( s = 4, \alpha = 2 \) the cap is five.

Thus \( \alpha = 0 \) and \( \mu \le 2s - 5 \), except possibly \( s = 3, \eta = 0, w = 2, \mu = 2 \). Among at least four outside vertices there is an edge and a disjoint spoke of different colors. Otherwise any two spokes can be compared with a pair avoiding both origins, so all exterior edges and spokes have one color, contradicting \( K \ge \cb{2s} + 2 \). Two bans leave at most \( 2s - 3 \) missing pairs. Open a Hamilton cycle at the spoke and retain the exterior edge.

In the exception equality forces a represented edge on the two remaining exterior vertices. Its color and the original reserve color are different and absent from the core. If there is a spoke from one pair avoiding the color of the other, keep that other pair. Otherwise use a crossing between the two pairs as reserve. The two unused vertices have spokes in different colors absent from the core, so one avoids the crossing color. Only one core edge needs to be banned.

Finally \( s = 2, \eta = 1 \) gives \( e( G ) \ge M + 1 \). By Lemma~\ref{lem:cone}, each component of order at least five has at most its order in edges. A component of order four with at least five edges contains a four-cycle, forcing every other component to be a tree. The edge count forces a \( K_4 \) and a tree on the remaining \( w \ge 2 \) vertices. Any tree edge and the original reserve allow the same one-ban argument. This finishes the one-odd case.

%% file: triple.tex
\section{Restoring a three-vertex component}\label{sec:triple}
\subsection{The two predecessor hosts}
Suppose \( q \ge 3 \) and \( P_3 \) is prescribed. We assume the result for all smaller odd counts. The short-only forests have already been treated. We may also suppose there is no removable canonical block. Put
\[
 H = \lceil k/2\rceil = b + \lfloor q/2\rfloor + 1, \quad
 T = \begin{cases}H + 1&3 \le q \le 6, \\ H + 2&q \ge 7,\end{cases}
 \qquad G_0 = w - 1 + b( x - w )_+ .
\]
We temporarily set aside a few unused vertices to bring the two deletion budgets to the same degree level. For \( q \ge 7 \) put \( l = 0 \). For \( 3 \le q \le 6 \) put
\begin{equation}\label{eq:clip}
 l = \max\left\{0,\ w - ( 3H - k - 1 ), \
 \left\lceil\frac{2( T - b ) - G_0}{q - 2}\right\rceil\right\}.
\end{equation}
Here \( x = 2q - 1 + ( ( b - q )( b - q - 1 ) - 2\eta )/( 2b ) \), so \( G_0 \ge 2q - 2 \) for integral \( w \). The elementary bounds behind \eqref{eq:clip} are recorded in Appendix~\ref{sec:prices}. We have \( 0 \le l \le 2 \), and \( w \ge q + l \) when \( l > 0 \). Set aside \( l \) rows of degree at most \( \rho_0 = b - q + 1 \) by Lemma~\ref{lem:contacts}. Keep the induced complete coloring on \( n' = n - l \) vertices. Its loss is at most \( \rho_0 l \).

Write \( F' = F - P_3 \), deleting one component. Both \( n' - 1 \) and \( n' - 3 \) exceed \( N - 3 \). The predecessor has clique order \( k - 3 \), hub count \( b - 1 \), and the same \( \eta \). Subtracting its forcing count at \( n' - 3 \) from the remaining palette leaves at least
\begin{equation}\label{eq:threecost}
 \min\{3k - 6 + \xi - \rho_0l,\ k + 2b + G_0 + ( q - 2 )l\}
 \  \ge \ 2T + k\  \ge \ 3T + 2 .
\end{equation}
At \( n' - 1 \) the first entry is unchanged and the second becomes \( n - 1 + b( x - w )_+ + ( q - 2 )l = n' - 1 + b( x - w )_+ + ( q - 1 )l \). The available difference is at least \( n' - 1 \).

No vertex in the restricted host can see \( N \) distinct colors. Otherwise delete it and merge the surviving incident colors, losing at most \( n' - 1 \) colors altogether. A rainbow \( F' \) blocks at most one incident color, and its vertices occupy at most \( N - 3 \) of the \( N \) chosen neighbors. Two unused neighbors give the missing triple. Similarly, a rainbow triangle can be deleted and its surviving colors merged whenever the total loss is within \eqref{eq:threecost}. The copy of \( F' \) then blocks at most one of the triangle colors.

\subsection{Choosing a degree level}
Choose a full representative \( R' \) on the restricted host minimizing the sum of squared degrees. For \( D \le T \) write \( L_D = \{v:d_{R'}( v ) \le D\} \), and let \( m_D \) count vertices of degree exactly \( D \). The host on \( L_T \) has no rainbow triangle. In counting a deletion, the representative edges meeting the three vertices pay for the lost colors and the triangle colors represented there. If \( a \) triangle colors are represented elsewhere the extra merger costs at most \( ( a - 1 )_+ \). This proves the assertion using \( 3T + 2 \). If \( vx, vy \in R' \) with \( x, y \in L_T \), then
\begin{equation}\label{eq:spokes}
 \chi( xy ) \in \{\chi( vx ), \chi( vy )\}.
\end{equation}
Indeed the two spokes are counted twice and the cost is at most \( 2T + ( N - 1 ) - 2 = 2T + k \).

The host on \( L_D \) has no rainbow cycle, by taking a chord of a shortest one. It therefore has at most \( |L_D|-1 \) internal colors when nonempty. By \eqref{eq:spokes} every other vertex has at most one representative spoke of a color absent from that internal palette. Thus at most \( n' - 1 \) representative edges meet \( L_D \). A vertex of degree at least \( D + 1 \) cannot have two neighbors of degree at most \( D - 1 \). Replacing the spoke of color \( \chi( xy ) \) by \( xy \) would decrease the squared-degree sum by at least two. Consequently every vertex outside \( L_D \) has at most \( m_D + 1 \) low neighbors and at least \( D - m_D \) high neighbors.

For \( T = H + 2 \) test \( D = H, H + 1, H + 2 \) for \( m_D \le D - H \). Failure would give six low vertices of degrees at least \( H \) inducing a forest, incident with at least \( 6H - 5 > n' - 1 \) edges. For \( T = H + 1 \) failure gives one vertex of degree \( H \) and two of degree \( H + 1 \), meeting at least \( 3H \ge n' - 1 \) edges. Equality makes them a path exhausting the edges meeting \( L_T \). No outside vertex sees all three, since the color of the edge closing the path would be forced into two disjoint color pairs by \eqref{eq:spokes}. In this case use \( D = T \). We obtain a high set \( U \) of minimum internal degree at least \( H \), with at most three low neighbors at each high vertex.

Restore the discarded vertices, adding representatives only for colors lost when setting them aside. Use their old positions in \( R \). Call the restored representative \( R^* \) and write \( L = V( R^* ) \setminus U \), \( u = |U| \). Each high vertex sees at most five low vertices. Every low degree is at most \( \max( T + l, \rho_0 ) \le k - 2 \). Finally
\begin{align}
 e( R^*[ U ] ) - \cb{k - 2}
 & \ge k - w - 2 + \xi - ( b - q )l > 0,\label{eq:highsize}\\
 e( R^*[ L ] )& \le ( |L|-l - 1 )_+ + \rho_0 l.\label{eq:restored}
\end{align}
In particular \( u \ge k - 1 \). The restored graph uses distinct original colors.

\subsection{At least \texorpdfstring{\( k + 1 \)}{k+1} high vertices}\label{sec:largehigh}
We use the following rotation observation. In a connected graph of minimum degree \( H \) apart from at most two vertices of degree \( H - 1 \), a longest path has at least \( \min\{v, 2H + 1\} \) vertices, where \( v \) is the graph order. At order at most \( 2H \) the graph is Hamiltonian. Indeed rotate an exceptional end about one of its neighbors on the path, keeping the other end fixed. The distinct possible ends allow both ends to be made ordinary. If the path has at most \( 2H \) vertices the end-degree sum closes it, and connectedness forces the cycle to span. With a single exceptional vertex the same proof needs only degree two there.

Assume \( u \ge k + 1 \). If \( R^*[ U ] \) is connected and bridgeless and \( |L| \ge 2 \), reserve a low pair. After banning its color the rotation observation supplies \( k + 1 = N - 2 \) vertices.

For a bridge take its two sides. For a disconnected graph take its components. Each side has at least \( H + 1 \) vertices and at most one degree exception. A side of order at least \( k + 1 \) supplies the path and another side supplies an edge. Otherwise the bridge sides have Hamilton cycles opened at the bridge. Disconnected components of order at most \( k \) have no bridge, since two sides would require at least \( 2H + 2 \) vertices. Join two such components by a host edge, banning its color before opening their cycles. With a third component take a representative edge there avoiding the joining color. With just two sides the joined path suffices unless \( u < N \). Then \( k = 2H,\ u = 2H + 2 \) and both sides are cliques of order \( H + 1 \). Take a crossing and a low pair of distinct colors, if possible. In each clique a Hamilton path from a prescribed end survives the two bans. If no such choice exists, the crossings and all low pairs have a common color. Some low-to-high spoke has a different color, since \( H( H + 1 ) + 1 < C + 2 \). Use it and a crossing to get a path on all of \( U \) and one low vertex. A clique of order \( H + 1 \ge 6 \) with two edges missing is Hamilton-connected, by degree-sum closure with an auxiliary vertex adjacent to the prescribed ends.

Suppose now the high graph is connected and bridgeless with \( |L| \le 1 \), so \( u \ge N \). At a cut vertex \( v \), three or more private components allow two paths starting at \( v \), each of order at least \( H + 1 \) by the degree of its terminal vertex, and a reserve edge in a third component. With two sides count \( v \) in both. It has two neighbors on each side. A side of order at least \( k + 1 \) gives the residual path by the one-exception rotation, with a reserve in the other private component. Otherwise open the two Hamilton cycles at \( v \) and join the paths there.

In the 2-connected case take a longest cycle. Its order is at least \( 2H \). At order at least \( k + 1 \), open it after reserving an exterior pair if there are two vertices to spare, or take an \( N \)-vertex path using connectedness if necessary. Only a cycle of order \( k = 2H \) remains. No path on three exterior vertices can start at a vertex attached to the cycle, since it would give \( P_N \). A nontrivial exterior component must then be an edge or a star with only the center attached. The latter violates the minimum degree. For the edge, both ends have at least \( H - 1 \) contacts. Distinct contacts of the two ends must be at cyclic distance at least three, since otherwise the edge lengthens the cycle. Summing over all three-position windows gives \( k \ge 3( H - 1 ) > 2H \).

Thus the exterior is independent in the high graph. Take a high outsider and reserve a disjoint pair, banning its color. Open the cycle by deleting the banned edge if it occurs. The chosen outsider has at least \( H - 1 \) contacts. Here \( q \) is odd, so group the components other than the reserve into three odd paths, of orders \( a_1, a_2, a_3 \). In the opened path shorten one block by one, keeping the order of the blocks. Positions \( 1, k, a_1 - 1, a_1 + a_2 - 1 \) are all usable for attachment. Avoiding them leaves three even intervals of total length \( 2H - 4 \). The contacts are nonconsecutive, hence at most \( H - 2 \) could remain. This proves the claim.

\subsection{The last two high orders}
At \( u = k \) there are at least four low vertices. An exterior pair and a disjoint spoke of different colors exist with at least one color absent from \( R^*[ U ] \). Indeed the incidence graph joining every low pair to the spokes disjoint from it is connected, since any two spoke origins can be avoided by a low pair. There are at least two colors absent from the high representative. If no edge of this incidence graph supplies the desired choices, one such absent color propagates to the whole graph. After one ban close the high graph by the degree test, open the cycle at the spoke, and keep the low pair.

Let \( u = k - 1 \). The high graph is Hamilton-connected after one ban. Adjoin a vertex adjacent to the two prescribed ends. At order \( k \), first close ordinary high pairs using \( 2H \ge k \). Then \( ( k - 4 ) + ( H - 1 ) \ge k \) closes ordinary-to-exception pairs. The two exceptions, if present, can now be joined as well. Removing the auxiliary vertex gives the prescribed path.

Write \( p = e_{R^*}( L, U ) \) and \( e_L = e( R^*[ L ] ) \). From \eqref{eq:restored},
\[
 p + e_L \ge k + 1 + \xi, \qquad p \ge k - w - 1 + \xi - ( b - q )l > 2 .
\]
Two disjoint spokes and a disjoint low edge avoiding their colors suffice. So do a low rainbow triple containing a representative edge and a disjoint spoke avoiding its colors. In the latter case the high path and spoke supply \( k \) vertices for \( F - P_3 \), which still includes the actual edge. Both completions cost at most one ban in \( U \).

If a low vertex \( x \) has three spokes and there are two other spokes from outside \( x \), choose a low pair avoiding \( x \) and their origins. There are at least five low vertices. One of the other spokes survives, and \( x \) has a compatible distinct root. If there is at most one other spoke then \( R^*[ L - x ] \) has at most one edge. Indeed two edges, even disjoint ones, yield a rainbow triple using a representative edge by joining them and keeping an arm differing from the join. One of the three spokes at \( x \) survives. Thus \( p + e_L \le d_{R^*}( x ) + 2 \le k \), a contradiction.

Every low vertex now has at most two spokes. Suppose a two-edge spoke matching has low origins \( x, y \). Every representative low edge meets \( x \) or \( y \). Each of \( L - x, L - y \) induces a matching, since two adjacent edges give the triple and the omitted origin provides its spoke. Thus \( e_L \le 3 \) and \( p \ge k - 2 \ge 8 \). There are two edge-disjoint two-edge spoke matchings. After removing the first matching at least six edges remain, whereas a star has at most five. If \( |L| \ge 6 \), reserve a pair avoiding the four origins. One matching survives. At \( |L| = 5 \) two low origins each have two spokes. Reserve away from them and choose distinct high roots after the ban.

Finally if no two-edge matching exists, the spokes form a star. Its center must be high, so \( p \le 5 \). For \( p \ge 4 \) any two adjacent low edges leave a spoke origin unused, so \( e_L \le |L|/2 \). For \( p = 3 \), deleting any origin leaves a matching, and that origin has degree at most two in the low graph by considering a second origin. In either case \( p + e_L \le 5+|L|/2 < k + 1 \), since \( |L| = w + 3 \) and \( w \le \lceil x\rceil \). This proves the triple step.

%% file: cycle.tex
\section{The residual cycles for two to four odd paths}\label{sec:cycle}
\subsection{What the reserve leaves}
In this section \( q = 2 \) with arbitrary odd lengths, or \( q \in \{3, 4\} \) and all odd orders are at least five. The short-only case has been removed. Thus \( b \ge 2 \) for \( q = 2 \), and \( b \ge 2q - 1 \) otherwise. Apply the fold and the canonical deletion first. We are on \( 2 \le w \le \lceil x\rceil \), with the possible first host \( w = 2 \) as in Section~\ref{sec:firsthost}. Set
\[
 M = n - 2 = k + w, \qquad C_0 = \begin{cases}
 1 + \eta & ( q = 2 ), \\
 2q - 1 + \eta &( q = 3, 4 ).
 \end{cases}
\]
Choose \( uv, G, D \) as in Lemma~\ref{lem:price}. The graph \( G \) contains no \( P_{k + 1} \), since that path together with \( uv \) would suffice. The two cheapest unused rows in the folded representative give \( D \le 2b + 1 \), except that for \( q = 2, w = 2 \) we allow \( 2b + 2 \). For this exception \( N \le 17 \) gives \( b \le 5 \). The ordinary odd block has half-length at most three because the longer was folded, and any ordinary even path has order at most eight. Section~\ref{sec:firsthost} gives the extra unit. For \( q = 3, 4,\ w \ge q + 2 \), two ordinary unused rows of degrees at most \( b - q + 1 \) are available. For \( w \le q + 1 \) we have \( b( x - w ) \ge 2( q - 1 ) \). Consequently
\begin{align}
 e( G )& \ge B_b( M ) + C_0,\label{eq:floorA}\\
 e( G )& \ge C + 1 - 2b + \xi - \ind_{\{q = 2, w = 2\}}.\label{eq:floorB}
\end{align}
In \eqref{eq:floorA} at \( q = 2, w = 2 \), the early clique surplus pays the extra unit.

\subsection{The interval of possible cycle orders}\label{sec:blockcap}
Write \( c \) for the circumference of \( G \). There is a cycle by \eqref{eq:floorA}. We claim
\begin{equation}\label{eq:crange}
 2b + 1 \le c \le k .
\end{equation}
The upper bound is immediate. For \( b \ge 3 \), the cycle bound with \( M \ge 2b + q + 3 \) gives \( c > 3b/2 + 1 \). For \( b = 2 \) it already gives \( c \ge 5 \). If \( c \le 2b \), take a maximal 2-connected block containing a longest cycle, of order \( v \), and write \( d = k - c \). Every branch attached to the block at a cut vertex costs at most \( ( d + 2 )/2 \) edges per new vertex. Indeed a path from the cut vertex into the branch has at most \( d \) new vertices, since from the cut vertex one can reach and traverse the cycle. In particular no cycle in that branch has more than \( d + 1 \) vertices. Apply the cycle bound including the cut vertex. Components disjoint from the main component have circumference at most \( d + 2 \) by Lemma~\ref{lem:price}.

Kopylov's theorem \cite{Kop,Luo} bounds the block by the larger of two quantities. The first is at most \( \cb c + 2( v - c ) \). The second equals
\[
 \begin{cases}
 B_s( v )&c = 2s, \\
 B_s( v ) + 1&c = 2s + 1.
 \end{cases}
\]
It is at most \( B_b( v ) \) in either case. In the odd case \( s + 1 \le b \) and \( B_{s + 1}( v ) - B_s( v ) = v - s - 1 \ge 1 \). Since \( ( d + 2 )/2 \le b \), this would contradict \eqref{eq:floorA}. For the first quantity the resulting upper bound is \( \cb c + ( d + 2 )( w + d )/2 \), strictly below \eqref{eq:floorB} by Appendix~\ref{sec:pricecycle}. This proves \eqref{eq:crange}.

If \( c = k \), the entire component has order \( k \) and the other components are trees. Thus \( D \le 5 \) and the cycle misses at most \( w + 2 - \xi \) pairs. This is at most \( k - 4 \) for \( b \ge 3 \). Choose a disjoint exterior pair and spoke of distinct colors, one absent from the cycle representative, as in the proof at \( u = k \) in Section~\ref{sec:triple}. The original two reserve vertices are among the outsiders. One ban leaves a Hamilton cycle. When \( b = 2 \) the target is \( P_5 \sq P_3 \sq P_2 \). If four core pairs are missing, a representative edge exists outside the seven-cycle, since otherwise \( D \le 3 \). This edge and the old reserve have different colors. A host crossing between them forms a rainbow triple with one of the two. After at most one core ban, the seven vertices have a Hamilton path and give \( P_5 \sq P_2 \).

\subsection{The missing pairs of a longest cycle}\label{sec:twosucc}
In the remaining interval write
\[
 c = 2b + s, \quad 1 \le s \le q, \qquad d = k - c = q + 1 - s, \quad W = M - c = w + d .
\]
Choose a longest cycle \( C' \) and an exterior vertex \( x_0 \) with the maximum possible number \( p \) of contacts over all such choices. Let \( A_0 \) be its contacts, \( I = A_0^+ \) and \( J = A_0^- \) their successors and predecessors, and \( \mu = \cb c - e( G[ V( C' ) ] ) \). The arcs between consecutive contacts are called gaps, with length measured in edges. Put
\[
 \kappa = c - 2p, \qquad r_0 = |I \setminus J|, \qquad
 \phi( z ) = \max\{z, ( z + 1 )^2/8\}.
\]
Here \( r_0 \) counts gaps longer than two. We use the following two bounds.
\begin{lemma}\label{lem:chord}
If \( p \ge 2 \), then
\begin{align}
 \mu& \ge \cb p + p\kappa - \phi( \kappa ),\label{eq:chord1}\\
 \mu& \ge p( c/2 - 1 ) - 1\qquad\text{when }p \le ( c + 1 )/4.\label{eq:chord2}
\end{align}
\end{lemma}
\begin{proof}
For two different contacts \( a, b' \), cut \( aa^+ \) and \( b'( b' )^+ \), and join \( a, x_0, b' \). This gives a path on \( c + 1 \) vertices with ends \( a^+, ( b' )^+ \). An end-degree sum at least \( c + 1 \) on this path would close it to a cycle, a contradiction. Thus any two successors have degree sum at most \( c \) into the cycle, and \( I \) is independent. The same holds for \( J \).

Each vertex of \( I \cap J \) can be displaced by \( x_0 \) between its two neighbors. The displaced vertex now has at most \( p \) neighbors on the new longest cycle by maximality of \( p \). This bounds its old cycle degree too, since \( x_0 \) does not see a successor. If \( r_0 \ge 2 \), summing the degree-sum bound on \( I \setminus J \) gives total at most \( r_0c/2 \) there. Count all missing pairs incident with \( I \), and separately the pairs inside \( J \setminus I \). They are disjoint, giving
\[
 \mu \ge \cb p + p\kappa - \left( \frac{r_0\kappa}2 - \cb{r_0}\right ).
\]
The bracket is at most \( ( \kappa + 1 )^2/8 \). For \( r_0 = 1 \) use degree at most \( c - p \) for the exceptional successor, so the loss is at most \( \kappa \). For \( r_0 = 0 \) it is zero. This proves \eqref{eq:chord1}. If \( p \le ( c + 1 )/4 \) then \( p \le ( \kappa + 1 )/2 \), so the bracket is at most its value at \( r_0 = p \). This gives \( p( c/2 - 1 ) \) before the single exception. For \( r_0 = 1 \) the difference from that target is \( ( p - 2 )\kappa/2 - \cb p \), at least \( -1 \) since \( \kappa \ge 2p - 1 \).
\end{proof}

\subsection{Exterior components}\label{sec:ext}
Call an exterior component active if it has an edge to the cycle. Write \( E \) for all edges not internal to the cycle, including contacts. A path in an active component starting at a contacted vertex has at most \( d \) vertices. Otherwise joining it to the cycle gives \( P_{k + 1} \). A cycle in that component can be reached and traversed from a contacted vertex. Hence a component of order \( v \) has at most \( d( v - 1 )/2 \) internal edges. An inactive component has at most \( ( d + 2 )( v - 1 )/2 \) by Lemma~\ref{lem:price}.

If two vertices are joined by a path of \( l \) edges off the cycle, different contacts of its ends have cyclic distance at least \( l + 2 \). An excursion through that path would otherwise lengthen the cycle. Summing over windows of three consecutive cycle positions gives combined degree at most \( 2c/3 \) for adjacent ends. For \( l \ge 2 \), use four positions to get \( c/2 \). In either window, contacts of both ends can occur only at one common position, and one row by itself occupies at most two positions.

For \( p \ge 2 \) put \( \alpha = 0, 1/2, d/2 \) according as \( d = 1, d = 2, d \ge 3 \). We shall use
\begin{equation}\label{eq:ext}
 E \le ( p + \alpha )W, \qquad E \le bW\quad\text{if }p \le b .
\end{equation}
For \( d = 1 \) all active components are singletons. For \( d = 2 \) they are singletons, edges or stars with just the center attached. A two-active edge pays one internal edge between the two rows. For \( d \ge 3 \) the cycle bound above gives the first estimate.

For the second estimate, take in a nontrivial active component a row of maximum contact degree \( p_0 \). If \( p_0 \le b - d/2 \) the assertion follows immediately. Otherwise the other rows have degree at most \( 2c/3 - p_0 \), and a row joined by a two-edge path has degree at most \( c/2 - p_0 \). Equivalently the sum on each pair is at most \( 2c/3 \). The component bounds with the short rooted-path restrictions give the required \( bv \) estimate, as detailed in Appendix~\ref{sec:pricecycle}. For \( q = b = 2 \) the direct argument below replaces this estimate where necessary.

The comparison for \( p \le b - 1 \) is given in Appendix~\ref{sec:pricecycle}. It excludes this range, including \( p = 0, 1 \) and the two small equality configurations. We treat \( p \ge b \) next.

\subsection{Two attachments or genuine gap edges}\label{sec:full}
First let \( p = b \). Equations \eqref{eq:chord1} and \eqref{eq:ext} give
\[
 e( G ) - B_b( M ) \le \cb s + \phi( s ).
\]
If \( s < q \), this is too small except for \( q = 2, \eta = 0, s = 1 \) at equality. Here \( b \ge 3,\ d = 2 \) and there is one three-gap. A nontrivial active component contributes strictly less than \( b \) per vertex, and an inactive one has slope at most \( 2 < b \). Every exterior row is therefore isolated off the cycle and has \( b \) contacts.

We use a second consequence of the two cuts in Lemma~\ref{lem:chord}. If a different exterior row sees a successor, it sees neither a second successor from \( I \) nor any vertex of \( A_0^{++} \). For the latter assertion omit the other successor from the end of the cut path and close through the row. This gives a cycle of order \( c + 1 \). At the same anchor consecutiveness already suffices. As \( I, A_0^{++} \) are disjoint, such a row has at most \( 1 + \kappa \) contacts. Reverse the orientation for a predecessor. In the equality case \( \kappa = 1 \), so all contacts lie on \( A_0 \). The only possible edge of the cycle graph off \( A_0 \) is the middle edge of the three-gap, because \( I, J \) are independent. Equality forces all hub incidences. Use this edge as the beginning of the additional even path, or as that whole path if its order is two. The full cut supplies the alternating continuations and the odd paths.

We may now take \( s = q,\ d = 1 \). Leave \( q = b = 2 \) to Appendix~\ref{sec:tiny}. The integer excess allowed by \( \cb q + \phi( q ) - C_0 \) is at most \( 2, 1, 3 \) for \( q = 2, 3, 4 \), respectively. In particular, if \( q = 2,\ \eta=0 \), it is two, not one. An inactive component of order \( v \ge 1 \) loses at least
\[
 bv - 3( v-1 )/2 \ge b
\]
relative to the budget \( bv \). Since \( b \) exceeds the respective loss allowance, there is no inactive component. All active components are singletons because \( d=1 \). All exterior contacts avoid \( I \cup J \), since consecutive contacts of different rows give a path on \( c + 2 = k + 1 \) vertices. The contacts of a single row are already nonconsecutive by maximality of the cycle.

Let \( 2a + 1 \) be the shortest odd order. Two different exterior rows at cyclic distance \( 2a \) give the desired forest on the cycle and the two rows. Start with two odd blocks, shortening each by one. Their first cycle positions have precisely this separation. Attach the two rows there, then cut the remaining blocks.

\point{The two-odd case.} Suppose \( q=2 \) and \( r_0<2 \). Because \( \kappa=c-2b=2 \), there must be exactly one gap of length four and all other gaps have length two. The anchors \( A_0 \) occupy one parity class of the even cycle. Their successors and predecessors together form the other parity class: there are \( b+1 \) of them. Thus
\[
 T=V(C')\setminus(I\cup J),\qquad |T|=b+1
\]
is preserved by rotation through two positions. In particular the set obtained by shifting \( A_0 \) forward by \( 2a \) positions stays in \( T \) and has size \( b \). The distance test forbids any other exterior row from contacting that shifted set. Since all its contacts lie in \( T \), it has at most one contact. Hence \( E\le b+(W-1) \). On the other hand, the corrected loss bound gives \( E\ge bW-2 \). We obtain
\[
 (b-1)(W-1)\le 2,
\]
contrary to \( b\ge 3 \) and \( W=w+1\ge 3 \). We conclude \( r_0=2 \). This is the corrected two-component argument: it does not assume two rows of full degree. The same exclusion is formalized as \texttt{EdgeCycle.longerBreak} in \texttt{MixedForest/RimAlternation.lean}; the resulting gap cut is proved by \texttt{EdgeCycle.twoGapCut} in \texttt{MixedForest/GapEdges.lean}.

\point{Three or four odd components.} Here the loss allowance is strictly smaller than \(w=W-1\); for \(q=4\), the early surplus excludes \(w\le3\). At least two rows have all \(b\) contacts, because otherwise the \(w\) rows besides \(x_0\) each lose at least one contact. Only \(q-r_0\) additional positions outside \(A_0\) are available to the second full row. Since \(a\ge2\), at least \(b-ar_0\) anchors have \(a\) consecutive two-gaps behind them. Each is forbidden to the other full row. If \(r_0<q\), then \(b-ar_0\ge a(q-r_0)-1\ge q-r_0\).
In the only possible equality \(a=2,\ q-r_0=1\), both ends of a run of two two-gaps are forbidden, which suffices.

It follows that \( r_0 = q \). There are \( q \) three-gaps and all remaining gaps have length two. All exterior contacts are on \( A_0 \). Every edge away from \( A_0 \) runs from \( I \setminus J \) to \( J \setminus I \). Thus with \( A_0 \) as the \( b \) hubs the total number \( D' \) of missing crossings is at most \( q^2 - C_0 \). If \( \eta = 0 \), one genuine gap edge starts the additional even block. If \( \eta = 1 \), put different gap edges at opposite ends of an odd path of order at least five. The remaining portion of this path starts and ends with a hub, using one fewer hub than its ordinary alternating order. The edge \( uv \) is still reserved.

For each chosen gap edge use the end of smaller deficit as the entrance. The sum of the two smaller deficits is at most \( D'/2 < b \). Thus there is a common hub if the path is \( P_5 \). For a longer path we can choose distinct hubs, since neither entrance is empty and their combined degree exceeds \( b \). There remain \( \lambda = b + q \) slots for \( \eta = 0 \), or \( \lambda = b + q - 2 \) for \( \eta = 1 \), on \( m = \lambda + W - 2 \) unused rows. For \( 1 \le j \le \lambda \),
\[
 \lceil j/2\rceil( m - j + 1 ) > D'.
\]
Indeed test \( j = 1, 2, \lambda \) using concavity of \( j( m - j + 1 ) \) on \( [ 2, \lambda ] \), \( b \ge 2q - 1 \) for \( q = 3, 4 \), and \( b \ge 3 \) for \( q = 2 \). Lemma~\ref{lem:hall} completes all the paths.

\subsection{More than \texorpdfstring{\( b \)}{b} contacts}\label{sec:more}
Let \( p = b + i > b \). If \( d = 1 \), the distance test just used bounds every other active row by \( a\kappa \). Indeed it has at most \( \kappa - r_0 \) contacts outside the anchors, and at most \( ar_0 \) anchors fail the preceding two-gap test. For inactive components the slope is at most \( 3/2 \). Thus
\[
 E \le p + \beta w, \qquad \beta = \max\{a\kappa, 3/2\}.
\]
The four possible parameter bounds, including the shift at the first host, are evaluated in Appendix~\ref{sec:tiny}. They contradict the palette.

For \( d \ge 2 \) we have \( q = 3, 4,\ i = 1,\ \kappa = 0, 1 \). Put \( p = b + 1 \) hubs at \( A_0 \) and use the other \( m = p + \kappa + W = b + q + w \) vertices as rows. This is exactly the alternating hub requirement of \( F - P_2 \). The number of slots is \( \lambda = b + q + 1 \). Let \( D' \) count missing crossing edges and \( Y \) count edges among rows. We claim
\begin{equation}\label{eq:adapt}
 Y \le \kappa + D'/2, \qquad D' \le 2( m + \kappa - C_0 ) \le 2( m - 5 ).
\end{equation}
At most \( \kappa \) edges lie entirely on cycle rows. For an exterior vertex \( y \) let \( h_y \) and \( n_y \) count its anchor and nonanchor cycle contacts. Charge the quantity
\[
 p - h_y - 2n_y = p - d_{C'}( y ) - n_y.
\]
If \( n_y > 0 \), the two-cut bound gives \( d_{C'}( y ) \le 1 + \kappa \), since every nonanchor lies in \( I \cup J \). For \( d = 2 \) an inactive leaf of an active star pays \( p \), and an edge with both ends active pays at least two in sum by the adjacent bound or the nonanchor bound. For \( d = 3 \) we have \( q = 4, \kappa = 0, p \ge 8 \). Two ordinary rows each paying at most two in the same component would have combined degree at least \( 2p - 4 > 2c/3 \). A row touching a nonanchor pays at least six. Thus each active component of order \( v \) pays at least \( 3( v - 1 ) \). Inactive components are covered by \( p \ge d + 2 \). These charges pay twice the exterior internal edges after deducting \( 2n_y \), as required for the first inequality. For the second use \( B_p( M ) - B_b( M ) = m \) and \eqref{eq:floorA}. Retaining \eqref{eq:floorB} excludes \( w \le 3 \) here. For example at the least budget \( q = 3, b = 5, w = 3 \) the surplus before the allowance for \( \eta \) already exceeds the available \( m = 11 \).

Every hub sees the common row \( x_0 \) and both its cycle neighbors. Call a pair bad if its list has at most one row. Two disjoint bad pairs cost at least \( 2( m - 1 ) \) misses. A triangle of bad pairs costs at least \( 2m - 3 \), by counting at most three pair intersections. Hence the bad pairs form a star. Place its center at a terminal hub of an odd block, with just one two-hub demand. Every pair list contains \( x_0 \) and every singleton list has at least two choices. This proves Hall for families of size at most two. For \( 3 \le j \le \lambda \), the charge \( \lceil j/2\rceil( m - j + 1 ) \) exceeds \( 2( m - 5 ) \), by checking \( j = 3, 4, \lambda \) and using \( m - \lambda + 1 = w \ge 4 \). This proves the last case of the residual cycle argument.

%% file: core.tex
\section{Five or more odd paths after folding}\label{sec:core}
\subsection{Retaining the excess inside a dense set}
It remains to consider \( q \ge 5 \) and odd orders at least five. Thus \( b \ge 2q - 1 \), with \( b \ge 2q \) when \( \eta = 0 \). We need only this specialization of the folded argument. There are no successive deletions of triples within this section. Take \( 3 \le w \le \lceil x\rceil \), using Section~\ref{sec:firsthost} for \( w = 2 \). Put
\[
 s = b + \lfloor q/2\rfloor, \qquad l = \lceil q/2\rceil, \qquad
 R_0 = \left\lceil\frac{q + ( 2q - b )_+ - 1}6\right\rceil, \qquad P = l + 1 + R_0.
\]
Here \( s = \lfloor( k - 1 )/2\rfloor \), \( s + P = k - b + R_0 \). We keep the full representative of Section~\ref{sec:fold}. Among its folded packings of the specified type maximize the sum of the degrees of the unused rows. If a canonical block occurs, Section~\ref{sec:peel} applies. Otherwise every middle replaceable by an unused row \( y \) has representative degree at most \( d_R( y ) \). Indeed the exchange puts that middle outside, and the new outside set is independent.

\begin{lemma}\label{lem:surviving}
There is a set \( U \subseteq S \) inducing minimum degree at least \( s + 1 \) and satisfying
\begin{equation}\label{eq:retained}
 e_R( U ) > B_s( u ) + \cb{P - 1}, \qquad u = |U| \ge s + P .
\end{equation}
\end{lemma}
\begin{proof}
Disintegrate \( R[ S ] \) at \( s \). Each deletion of degree \( a \le s \) gains \( s - a \) in the difference between the edge count and \( B_s \). We account for selected deletions first. Put \( \rho = b - q + 1 \). On a folded, ordinary odd and ordinary even block use the respective reference degrees \( a - 1, t - 1, d \) from Section~\ref{sec:contact}. Their sum is \( \rho - \theta \). We except at most one row per ordinary block, as in Lemma~\ref{lem:contacts}. For an ordinary odd block take the row of degree at least \( t \) if it exists. Otherwise set aside the row with multiple unit gaps if there is one. On the even block set aside the row with multiple unit gaps if present, regardless of its degree. The union of the exceptional rows has size \( J \le q \), and \( J \le q - 1 \) for the sole pair.

For each remaining row the block deficiencies are the reference degrees minus its actual degrees. Put in class two the folded blocks, odd blocks with a row of degree at least \( t \), and the even block when it has a multiple-insertion exception. Put the other blocks in class three. Let \( a_0 \) be the number of ordinary odd blocks in class three. For a nonexceptional row with deficiency sums \( H_2, H_3 \) the number of two-gaps is at least
\begin{equation}\label{eq:twogaps}
 \rho - \theta - a_0 - 2H_2 - 3H_3.
\end{equation}
Here are the local counts. On a folded block the gap excess above two is \( 3 + 2h \) at deficiency \( h \), and every longer gap has length at least four, one at least five. This gives \( a - 1 - 2h \) two-gaps. On an ordinary odd block with a canonical row every other row is supported on even positions. If instead the exceptional row has a unit gap, another row cannot have a unit gap, by the sole-unit observation in Lemma~\ref{lem:contacts}. At most one three-gap can cover the fixed insertion. In either situation there are at least \( t - 1 - 2h \) two-gaps. For an ordinary odd block in class three the bound is \( t - 2 - 3h \) without a unit gap. If just one row has a unit gap and it is unique, choose that row as the exception for this block. When the insertion is shared, a three-gap is impossible on an inserting row and the lower bound is \( t - 2 - 2h \). For the even block with a multiple insertion there are no other unit gaps and at most one three-gap per remaining row, giving \( d + 1 - 2h \). Otherwise at most one unit gap gives \( d - 3h \). This proves \eqref{eq:twogaps}.

Let \( a = w + \theta - J \) be the number of ordinary rows after these exceptions. When \( a \ge 2 \), denote their mean deficiencies by \( \overline H_i \). The proof of Lemma~\ref{lem:contacts} bounds the excess on a class-two ordinary odd block above three by twice its mean deficiency. For a multiple-insertion even block the excess over its reference degree is strictly less than twice its mean deficiency whenever it is positive. Thus the total crossing count is at most
\begin{equation}\label{eq:crossdef}
 ( \rho - \theta )( w + \theta ) + 3( q - 1 - \theta - a_0 )
 -( a - 2 )\overline H_2 - a\overline H_3 .
\end{equation}
For an even exception of degree at most \( d \), all other rows have degree at most \( d - 1 \). This also gives strictness in the class-two payment.

Choose a row giving at least the mean number of two-gaps. Their middles are distinct and each has degree at most \( \rho - \theta \). Delete them first. Combining \eqref{eq:twogaps} and \eqref{eq:crossdef}, and putting
\[
 g = \min\{3, ( x - J - 2 )/2, ( x - J )/3\},
\]
gives the following lower bound for the retained difference.
\begin{equation}\label{eq:coreprice}
 1 - 2k + \cb{b + l + 3} - \rho x - 3( q - 1 ) + g\rho .
\end{equation}
For clarity, at \( w = x, \theta = 0 \) a deleted middle gains at least \( s - \rho \ge g \). The two deficiency coefficients pay \( 2g \) and \( 3g \), and each of the \( a_0 \) blocks saves three. This proves \eqref{eq:coreprice}. For \( J + 2 \le w < x \) moving the coefficients from \( w \) to \( x \) costs at most \( \rho( x - w ) \), already in the constant term since \( \overline H_2 + \overline H_3 \le \rho \). For \( w > x \) the palette gains \( b( w - x ) \). For \( w < J + 2 \) one can instead use the aggregate bound \( \rho w + 3( q - 1 ) \) before exchange, since \( x - w \ge g \). This argument requires no average over an empty set. With two folds the smaller support gains \( s \), and the change of the exterior baseline gains \( w + 1 - \rho \). The additional saving of three pays for the loss of one possible two-gap, leaving a strictly positive gain.

The comparisons in Appendix~\ref{sec:pricecore} put \eqref{eq:coreprice} strictly above \( \cb{P - 1} \), using the strict payment in \eqref{eq:crossdef} at a boundary. If the deletions could reach \( s \) vertices, the difference there would be nonpositive. The process therefore stops earlier, and \( e_R( U ) \le \cb u = B_s( u ) + \cb{u - s} \) gives the asserted order.
\end{proof}

\subsection{Reserving an edge outside the surviving set}
If \( u \ge k + 1 \), reserve any pair outside \( S \). On \( U \) a single ban leaves minimum degree \( s + 1 \) except for at most two nonadjacent vertices of degree \( s \). For \( u \le 2s + 3 \), \eqref{eq:cone} is impossible. The only larger order is \( u = k + 2 = 2d + 2 \) with \( k = 2d,\ d = s + 1 \). Delete an exceptional vertex if present, and otherwise a vertex of degree \( d \) unless Dirac already applies. On \( 2d + 1 \) vertices the minimum degree is at least \( d - 1 \). An obstruction to a Hamilton path has index \( d \) and therefore at most \( \cb{d + 1} + d( d - 1 ) \) edges. Adding back at most \( d \) edges gives at most \( ( 3d^2 + d )/2 = B_s( u ) + 2 \), impossible by \eqref{eq:retained} even after the ban. A path on \( k + 1 \) vertices and the reserved edge suffice.

Now \( u \le k \). Choose a minimum-loss reserve outside \( U \), require every original \( U \)-edge except that of the banned color \( \gamma \) to be retained, and then maximize the component containing \( U \). The prescribed \( U \)-edges are all eligible. They connect \( U \) even after the ban. In fact the original graph on \( U \) is Hamiltonian after any two bans. Close pairs of ordinary vertices first, since \( 2s + 2 \ge u \). With disjoint deleted edges at most four vertices are exceptional, of degree at least \( s \). Ordinary vertices now have degree at least \( u - 5 \). With incident edges at most three vertices are exceptional, of degree at least \( s - 1 \), and ordinary degrees are at least \( u - 4 \). In both cases \( s \ge 5 \) allows closure from ordinary to exceptional vertices and then within the exceptional set.

Let \( G \) be the surviving representative on \( M = k + w \) vertices and \( L \) its component containing \( U \). By the two cheapest vertices in the original \( W \) and Lemma~\ref{lem:price},
\begin{equation}\label{eq:retainedprice}
 D \le 2\rho + 1 + \frac{6( q - 1 )}w, \qquad
 D \le 2d_G( v ) + 3\quad( v \notin U ).
\end{equation}
If \( |L| \le k \) put \( H = V( L ) \). Otherwise the retained graph on \( U \), after the loss of at most one edge, has at least \( B_s( u ) + \cb{P - 1} \) edges. Disintegration at \( s \) therefore leaves a set of order at least \( s + P - 1 \) and minimum degree at least \( s + 1 \). Apply Lemma~\ref{lem:cone} to \( L \) with this surviving set. Its conclusion gives an \( H \) of order \( k - j \) with \( j \le k - ( s + P - 1 ) < s \), since \( k \le 2s + 2 \) and \( P \ge 5 \). Now use the deletion order at level \( j \). The original set \( U \) still has minimum degree at least \( s \) after the ban, so none of its vertices can be the first one removed from \( U \). Thus \( U \subseteq H \), recovering the full bound \( h \ge s + P \). Write
\[
 h = |H| = k - j, \quad 0 \le j \le b - R_0, \quad
 \mu = \cb h - e( G[ H ] ), \quad z = M-|L|.
\]
The component contributes at most \( \cb h - \mu + j( |L|-h ) \). If \( |L| > h \), the first deleted vertex has degree at most \( j < s \), so it lies outside \( U \) and \( D \le 2j + 3 \).

\subsection{Paying for a joining color}\label{sec:rootprice}
Fix a root in \( U \). After one more color ban the main component has a path at that root of order at least
\[
 L_0 = \max\left\{u,\ h - \frac{2( \mu + 1 )}{h - 1}\right\}.
\]
Indeed the graph on \( U \) remains Hamiltonian by the same closure calculation. If the second term is larger, the cycle bound on \( H \) gives a cycle at least that long. Since \( 2u > h \), it meets \( U \). Reach it from the root and traverse it.

Set \( T = \lceil L_0\rceil \). If the exterior contained a path on \( k + 3 - T \) vertices, join its endpoint to the fixed root by a host edge. If the joining color is \( \gamma \), spend it on the join, omit the old reserve and obtain \( P_N \). Otherwise that color cannot be represented in an exterior component. Moving its representative to the join would enlarge the component of \( U \), even if the other component split. This change would preserve every required edge in \( U \). Ban the joining color in \( L \), concatenate, and take \( k + 1 \) vertices while retaining the old reserve. This again gives \( F \). Consequently for \( \alpha = ( \mu + 1 )/( h - 1 ) \),
\begin{equation}\label{eq:offmain}
 e( G - V( L ) ) \le \frac{k + 1 - T}2z
 \le \min\left\{\frac{k + 1 - u}2,\,\frac{j + 1}2 + \alpha\right\}z .
\end{equation}
The subtraction of two in the path bound is essential here.

\subsection{The three residual orders}
For \( j \ge 2 \) and \( z \le h - 1 \), the term \( \alpha z \) costs at most \( \mu + 1 \). If \( z > h - 1 \), \( w + j \ge z \ge h \) gives \( 2j \ge k - w \ge k + 1 - u \). In either case
\[
 e( G ) \le \cb{k - j} + j( M - k + j ) + 1.
\]
Appendix~\ref{sec:jprice} compares this with \eqref{eq:retainedprice} and the palette. For \( j = 1 \),
\[
 e( G ) \le C - k + w + 2 - \mu + \alpha z .
\]
We have \( D \le 5 \) if a vertex was deleted from the main component. Otherwise \( z = w + 1 > 0 \) and the exterior average degree gives \( D \le 7 + 4\alpha \). Since \( z + 4 \le w + 5 \le k - 2 \), the total is at most \( C - k + w + 10 \), below \( K \).

For \( j = 0 \) the main component is \( H \) itself, \( z = w \), and
\[
 \frac{\mu + 1}{k - 1} \le
 \frac{w/2 + 2\rho + 6( q - 1 )/w - \xi}{k - 1 - w} < \frac{33}{20}.
\]
This last comparison is in Appendix~\ref{sec:jprice}. After a further ban, a Chv\'atal obstruction to a Hamilton cycle with index \( i \ge 2 \) requires at least
\[
 i( k - 1 - i ) - \cb i
\]
missing pairs. The concave expression at \( 2, \lfloor( k - 1 )/2\rfloor \) exceeds \( 33( k - 1 )/20 \) for \( k \ge 24 \). At index one delete the vertex of degree at most one, necessarily outside \( U \). It accounts for at least \( k - 2 \) misses. Ore's theorem now gives a cycle on the other \( k - 1 \) vertices through the fixed root. Thus the proof of \eqref{eq:offmain} gives \( e( G - V( L ) ) \le w \). The reserve loss is at most seven, so \( \mu \le w + 5 \le k - 5 \). Among the original \( w + 2 \) outsiders some pair and a disjoint spoke differ in color, or all exterior colors coincide. Even after banning both colors the \( k \)-set is Hamiltonian. Open it at the spoke and keep the pair.

This contradiction finishes the induction in Section~\ref{sec:fold}. Together with Sections~\ref{sec:nopair} and~\ref{sec:span} it proves Theorem~\ref{thm:main}, subject to the auxiliary inputs specified in Appendix~\ref{sec:inputs}.

%% file: cover.tex
\section{A complete cover argument in the large matching range}\label{app:cover}
This appendix proves the bound without an edge component when \( b \ge 20m \), where \( m = q + 2 \). It works with all the odd components, including triples. It is a useful independent part of the proof because one cover calculation suffices for both choices of \( \eta \). We use the notation of Section~\ref{sec:nopair}. Take a least counterexample with \( S \) colors, put \( k = N - 2 = 2b + m \), and set
\[
 d = n - k, \qquad d_0 = n_* - k, \qquad
 \sigma = S - \cb k \ge 2 + b( d - d_0 )_+ .
\]
Use the partition in \eqref{eq:partition} and let \( R_0 \) be the internal graph of its representative \( R \).

\subsection{Spokes and the size of a cover}

Let \( C \) be a longest cycle in \( R_0 \), of order \( c \), and \( Q = R_0[ V( C ) ] \). Under \( b \ge 20m \) such a cycle exists and \( c > 1.6b - 2 \). Since \( e( R_0 ) \ge S - ( n - 1 ) > n - 1 \), the internal graph contains a cycle. The cycle bound of Erd\H{o}s and Gallai \cite{EG} gives \( c \ge 2S/( n - 1 ) - 2 \). For \( n \le 5b/2 \) use \( S \ge \binom{2b + 2}2 + 2 \), and for \( n \ge 5b/2 \) use \( S \ge B_b( n ) + 2 \). Both estimates give the strict lower bound.

By Section~\ref{sec:tools}, \( c \le k \). Write
\[
 X = V( R ) \setminus V( C ), \quad P = |X| = d + \ell, \qquad
 \ell = k - c, \qquad J = \ell + 1, \qquad
 \Delta = \binom k2 - \binom c2.
\]
Here \( J = N - 1 - c \). Let \( Z \) be the set of \( z \) vertices outside the part containing \( C \). Every internal path in another part has order at most \( J \), since an open cycle could otherwise be joined to it. By the path bound of Erd\H{o}s and Gallai, these other parts and all the crossing representatives together cost at most \( ( 1 + ( J - 1 )/2 )z \) edges.

Put \( A_x = N_{R_0}( x ) \cap V( C ) \), \( p_x = |A_x| \), and \( p = \max_{x \in X}p_x \). Root a depth-first search in each component of \( R_0[ X \setminus Z ] \) at a vertex adjacent to \( C \). A branch has at most \( J \) vertices, since it extends the open cycle. Charge an edge to its deeper endpoint. A component of \( v \) vertices has at most \( ( J - 1 )( v - 1 ) \) internal edges, the root receiving no charge.

Orient \( C \) and denote successors by a superscript \( + \). Each \( A_x \) has no consecutive vertices. For distinct \( u, v \in A_x \), a spanning \( u, v \)-path in \( Q \) would close a longer cycle through \( x \). Adjoin an auxiliary vertex adjacent precisely to \( u, v \). Cutting \( uu^+, vv^+ \) and joining through the auxiliary vertex gives a Hamilton path between \( u^+, v^+ \), but the augmented graph has no Hamilton cycle. Therefore the successors are nonadjacent and their degrees in \( Q \) sum to at most \( c \). Indeed, on a Hamilton path of a non-Hamiltonian graph, the neighbor indices of the first endpoint shifted back by one and those of the last endpoint are disjoint. Neither successor meets the auxiliary vertex.

Choose \( x_* \) with \( p_{x_*} = p \), and write \( I = A_{x_*}^+ \). If \( p \ge 2 \), summing the preceding degree bound over pairs in \( I \) gives \( \sum_{v \in I}d_Q( v ) \le pc/2 \). The set \( I \) is independent. Subtracting the \( \binom p2 \) double counts among missing pairs gives
\[
 \mu = \binom c2 - e( Q ) \ge p( c - p - 1 )/2 .
\]
Let \( U = \mu - p( c - p - 1 )/2 \) and \( g = c/2 - p \). The total number of edges off \( Q \) is \( \mu + \Delta + \sigma \). Counting spokes and adding the rooted-search and partition charges yields
\begin{equation}\label{eq:first}
 0 \le U + \sum_{x \in X \setminus Z}( p - p_x ) + ( p - 1 )z
 \le p\big( P - ( c - p - 1 )/2\big ) + \ell P - \Delta - \sigma .
\end{equation}

\subsection{Matching outside the successor set}
Call an outsider high if \( p_x > c/3 \), and let \( L \) count all other outsiders, including \( Z \). A component outside \( C \) contains at most one high vertex. For two vertices \( x, y \) joined by an exterior path, successive positions of \( A_x \cup A_y \) have cyclic gaps at least two. After a common position the gap is at least three. Otherwise insertion of one outsider, or of the path joining both, lengthens \( C \). Counting gaps gives \( c \ge 2|A_x \cup A_y|+|A_x \cap A_y| \ge 3\min( p_x, p_y ) \). Thus the high vertices are independent. Choose each search root high when possible. The main exterior then costs at most \( \ell( L - z ) \) internal edges. The vertices in \( Z \) have no internal spokes, and their partition charge is at most \( ( 1 + \ell/2 )z \).

Put \( \alpha = p - c/3 - \ell \). Relative to \( p \) possible spokes per exterior vertex, a low vertex saves at least \( \alpha \) after these charges. With \( t \) the matching number of the edges joining \( I \) to the high vertices, define
\[
 D = U + \sum_{x\ {\rm high}}( p - p_x ) + \alpha L .
\]
The resulting inequalities \cite{Few} are
\begin{align}
 D & \le p\big( P - ( c - p - 1 )/2\big ) - \Delta - \sigma,\label{eq:dup}\\
 D & \ge \alpha L + \left[ t\big( p - ( t + 1 )/2\big ) - pg\right ]_+,\label{eq:dlo}\\
 \tau( R )& \le c - p + L + t .\label{eq:cov}
\end{align}
Here \( \tau( R ) \) is the minimum size of a vertex cover. The first inequality counts the edges off \( Q \). To see the second, take a matching of size \( t \). A matched edge \( vx \), \( v \in I \), has \( v^+ \notin I \) in the independent set \( A_x^+ \). These distinct successors each miss at least \( p_x - 1 \) core neighbors. Their missing pairs are distinct from pairs within \( I \), with at most \( \binom t2 \) double counts among themselves. Now \( \mu - \binom p2 = U + pg \). Adding the \( t \) matched deficits \( p - p_x \) gives \eqref{eq:dlo}. Finally, K\H{o}nig's theorem covers all edges between the two independent sets by \( t \) vertices. The surviving independent set has at least \( p + P - L - t \) vertices in the full representative, since every interpart edge meets \( Z \). This proves \eqref{eq:cov}.

\subsection{A cycle of the largest possible order}
\begin{lemma}\label{lem:exact}
In the no-edge-component case, suppose \( b \ge 5,\ m \le b + 2 \) and \( c = k \). Then
\[
 p \le h - r - 1 \le b, \qquad
 \tau( R ) < b + 2m + \frac{m( m - 1 ) - 2\eta}b.
\]
\end{lemma}
\begin{proof}
We have \( d - \sigma \le d_0 - 2 \le k - 5 \), since \( ( b + 2 )( b + 1 ) \le 3b^2 - 5b \) for \( b \ge 5 \). If at most \( d \) representative edges lie off the core, then at most \( k - 5 \) core edges are missing. Some exterior host edge \( xy \) and incident spoke \( ya \) have different colors. Otherwise each exterior edge forces its color on all spokes at both ends, and the entire exterior contributes just one color. Delete these two colors in the core. The at most \( k - 3 \) missing pairs leave a Hamilton cycle. Open it at \( a \) and append \( y, x \), obtaining \( P_N \).

Here \( J = 1 \) and all parts other than the main part are singletons. If there is a main outsider, some such vertex has a representative spoke by internal connectedness. A fresh crossing from this vertex to another part would already complete \( P_N \). If there is none, the off-core count is at most \( d \). Hence there is only one part. The exterior is independent by the rooted path bound, each outsider has a spoke and \( p \ge 2 \).

Let \( L_1, \ldots, L_{q + r} \) be the component orders. Take \( z \) attaining \( p \ge 2 \) and any other outsider \( y \). If \( zy \) has a color absent from the cycle, one of the \( p \) representative spokes avoids its color, giving a two-vertex tail. Otherwise open the cycle at that color. Now shorten one component at a time by two and test both endpoints against \( z \), using \( zy \) as the final edge of the tail. The shortened blocks have orders \( L_i - 2 \) and successive blocks are separated by two positions, at most one of which can be a spoke position. For \( L_i = 2u + 1 \), the allowed interior contributes at most \( u - 1 \) positions. For \( L_i = 2u \ge 4 \) it contributes at most \( u - 2 \). The singleton shortened block for \( L_i = 3 \) contributes zero. It follows that \( p \le h - q - 2r + ( q + r - 1 ) = h - r - 1 \). In particular \( p \le b \).

Let \( I = A_{x_*}^+ \). A spoke from \( y \in X \) to \( u^+ \in I \) gives a path from \( y \) through \( u^+ \), around the opened cycle to \( u \), and on to \( x_* \). The two outsiders differ by nonconsecutiveness. Thus \( I \cup X \) is independent. Since \( \mu \le pd - \sigma \), the successor estimate gives
\[
 \tau( R ) \le k - p \le 2d + 1 - 2\sigma/p < 2d_0 + 1 .
\]
The last inequality uses \( p \le b \) and the actual surplus \( \sigma \) on either side of the transition.
\end{proof}

\subsection{The block containing the cycle}
Suppose \( d \le \lceil d_0\rceil \). Then \( d < 0.565b \) by \eqref{eq:cross}, and \( c > 1.6b - 2 \) gives \( \ell < b/2 \). If \( \ell \ge 1 \), the expression
\[
 \frac{\Delta - ( \ell + 2 )P - 2}{\ell}
 = k - d - \frac52 - \frac{3\ell}2 - \frac{2d + 2}{\ell}
\]
is positive. It is concave on \( [ 1, b/2 ] \). At \( 1 \) it is \( k - 3d - 6 > 0 \). At \( b/2 \) use \( k \ge 2b \), \( d < 0.565b \) and \( b \ge 40 \).

Let \( B \) be the 2-connected block containing \( C \). Each component outside \( B \) in the main part has just one attachment vertex in \( B \). A depth-first search from the attachment has depth at most \( J \), since a deeper branch could be joined to \( C \) through \( B \). At most \( J( n-|B| ) \) edges lie off the block, including other parts and crossing representatives. If \( |B| = c \) the positive deficit above rules out \( \ell \ge 1 \). For \( |B| > c \), Kopylov's circumference bound on this block \cite{Kop} bounds its edge count by the larger of
\[
 f( j ) = \binom{c + 1 - j}2 + j( |B|-c - 1 + j ), \qquad j = 2,\ \lfloor c/2\rfloor .
\]
For \( \ell \ge 1 \) the first value plus exterior costs is at most \( \binom{c - 1}2 + ( \ell + 2 )P + 2 < S \). If \( c \le 2b + 1 \), put \( j = \lfloor c/2\rfloor \le b \). Then \( f( j ) = B_j( |B| ) + \binom{c + 1 - 2j}2 \le B_b( |B| ) + 1 \), and \( J \le b \). Even with the exterior costs the count is at most \( B_b( n ) + 1 < S \). Thus \( 0 \le \ell \le m - 2 \). For \( \ell = 0 \), Lemma~\ref{lem:exact} already gives \( \tau( R ) < b + 4m \).

\subsection{Counting the remaining cycle lengths}
Let \( 1 \le \ell \le m - 2 \). Since \( d \le d_0 + 1 \), \eqref{eq:cross} gives \( P < 0.602b \). Also \( \Delta \ge 2b\ell \), so \( \ell P - \Delta < 0 \). If \( p \le 1 \), the rooted-search and partition charges give at most \( JP \) edges off \( Q \), contrary to \( \Delta > ( \ell + 2 )P + 2 \). Now \eqref{eq:first} implies \( p > c - 1 - 2P > 0.79b \), and \( \alpha > 0 \) since \( c \le 2b + m,\ \ell \le m - 1 \).

Retain the exact color surplus in \eqref{eq:dup}. On substituting \( p = c/2 - g \), \( P = d + \ell \), one obtains
\[
 \frac Dp + \frac g2
 \le \frac{3m}4 + \frac{m( m - 1 )}{2b} + \frac{5\ell}4
 +\frac{( p - b )_+}p - \frac{\Delta}p - \frac2p .
\]
In fact \( p( d - d_0 ) - b( d - d_0 )_+ \le ( p - b )_+ \). Since \( p \le b + m/2 \), the fractional correction is at most \( m/( 2b ) \), and together with \( m( m - 1 )/( 2b ) \) it costs at most \( m/40 \). Also \( \Delta/p \ge 80\ell/41 \). Consequently
\begin{equation}\label{eq:smallD}
 \frac Dp + \frac g2 \le \frac{31m}{40} - \frac{7\ell}{10} - \frac2p .
\end{equation}
As \( D \ge 0 \), this gives \( g \le 1.55m - 1.4\ell \) and \( p \ge b - 1.05m + 0.9\ell \). Hence
\[
 \alpha - p/4 \ge b/12 - 269m/240 + \ell/120 > 0 .
\]
For \( t \le p \), \eqref{eq:dlo} and \eqref{eq:smallD} imply \( t( p - 1 )/( 2p ) \le D/p + g < 1.55m \). Thus \( t < 3.2m \) since \( p \ge 32 \). The stronger lower bound \( p \ge b - 1.05m \) gives \( 1 - ( t + 1 )/( 2p ) > 0.9 \). Using \eqref{eq:dlo} once more yields
\[
 D/p \ge L/4 + [ 0.9t - g ]_+, \qquad
 L + t + g \le 4D/p + 19g/9 \le 3.1m + g/9 < 3.28m .
\]
For the middle inequality involving \( L + t + g \), separate \( 0.9t \le g \) and \( 0.9t > g \) in the positive part. Formula \eqref{eq:cov} now gives \( \tau( R ) \le c/2 + g + L + t < b + 3.78m \), and integrality gives the desired cover.

\subsection{Hosts beyond the transition}
Suppose \( d > \lceil d_0\rceil \). The preceding host is admissible since \( d_0 \ge b/2 \) and here \( N - k = 2 \). Its linear term is maximal by \( d - 1 \ge d_0 \), including equality. By minimality a deletion must lose at least \( b + 1 \) colors, each of which is exclusive to the deleted vertex. Hence every full representative has minimum degree at least \( b + 1 \).

The sum of the representative degrees on \( Z \) is at most \( ( J - 1 )z + 2z = ( J + 1 )z \), which is less than \( ( b + 1 )z \) if \( z > 0 \), since \( c > 1.6b - 2 \) and \( k \le 2.05b \). Thus \( R = R_0 \) is connected. A component outside the cycle block would attach at just one vertex. A longest path from that attachment into the component ends at a vertex whose neighbors all lie on the path, so it contains at least \( b + 1 \) vertices outside the block. Connecting the path to \( C \) would exceed the permitted \( J \) exterior vertices. The representative is therefore 2-connected. Dirac's circumference theorem \cite{Dirac} gives \( c \ge 2b + 2 \) (the host itself has at least this order), so \( J \le m \).

The exterior of every longest cycle is independent. Otherwise take a longest path of order \( j \ge 2 \) in a nontrivial exterior component. Joining \( C \) by a shortest link to this path and following its longer half gives \( j \le 2J - 1 < b + 1 \). Both endpoints have at least \( b + 2 - j > 0 \) cycle neighbors, since their exterior neighbors lie on the path. The whole path can now be used as a tail, giving \( j \le J \). The cyclic gap count for its two endpoints gives \( c \ge 3( b + 2 - j ) \). Substituting \( j \le N - 1 - c \) yields \( 2c \le 3( N - b - 3 ) \le 3( b + m ) \), contrary to \( c \ge 2b + 2 \).

Fix \( x \) outside a longest cycle. It has \( p_x \ge b + 1 \) cycle neighbors. At least \( 3p_x - c \) gaps between successive neighbors have length two, since the others have length at least three. Their middle vertices lie in the independent successor set. Replacing any one of them by \( x \) produces another longest cycle. Its exterior is independent, so the displaced vertex has no neighbor among the original outsiders other than \( x \), and it misses \( x \) by nonconsecutiveness. These middle vertices and the original exterior form an independent set. Thus \( \tau( R ) \le 2c - 3( b + 1 ) \le b + 2m - 3 \). We have obtained the required cover at every possible least counterexample.

\subsection{Choosing hubs and reserving the initial paths}
Set \( s = 4m - 1 \). Enlarge a cover of \( R \) to a set \( T \) of \( b + s \) vertices. This is possible since \( n \ge N \) and \( b \ge 20m \). Choose \( H \subseteq T \) of size \( b \) minimizing \( E = e( R - H ) \), and call its vertices \emph{hubs}. Let \( Y = V( R ) \setminus H \), let \( t = \min_{u \in H}d_R( u, Y ) \), and let \( D_0 \) count missing pairs between \( H \) and \( Y \). Exchanging a hub of degree \( t \) into \( Y \) for \( y \in T \setminus H \) shows \( d_R( y, Y ) \le t \). These \( s \) remaining cover vertices cover \( R[ Y ] \), so \( E \le st \). At least \( D_0 \) of the \( B_b( n ) \) pairs meeting \( H \) are absent. With \( x = ( n_* - n )_+ \), equation \eqref{eq:price} gives
\begin{equation}\label{eq:seedbudget}
 D_0 + 2 + \eta + bx \le E \le st .
\end{equation}

Reserve \( v = 4 \) vertices of \( Y \) as a rainbow \( P_4 \) when \( \eta = 1 \), or as two disjoint edges of distinct colors when \( \eta = 0 \).

We require the endpoints used for attachments to have at least four representative neighbors in \( H \). Call vertices of \( Y \) with this property good, and let \( \beta \) count the others. Since \( ( b - 3 )\beta \le D_0 \le s|Y| \) and \( s/( b - 3 ) < 1/4 \), more than three quarters of \( Y \) are good. In particular there is a pair of good vertices outside any prescribed five vertices, as \( |Y| \ge b + m + 2 \).

Suppose some \( v_0 \in Y \) has four distinct representative neighbors \( u_1, u_2, u_3, u_4 \) in the good set. For a \( P_4 \), label the first two neighbors so that the host edge \( u_1u_2 \) differs in color from \( u_2v_0 \). One of \( u_3, u_4 \), say \( w \), gives \( v_0w \) of a color different from \( u_1u_2 \). The path \( u_1u_2v_0w \) has good endpoints. For two disjoint edges, choose a host edge on two good vertices outside \( v_0, u_1, \ldots, u_4 \). Choose a spoke avoiding its color. A spoke used alone has a good leaf available to attach. All chosen edges except possibly one are already in \( R[ Y ] \), so at most one reserved color has its representative on the cut.

Otherwise each vertex has at most three representative neighbors in the good set. There are at most \( 3s \) edges within that set, because \( T \setminus H \) covers it. At most \( 3\beta \) further edges join it to bad vertices, and at most \( s\beta \) lie among bad vertices. Thus
\[
 2 + \eta + bx + ( b - 3 )\beta \le E \le 3s + ( s + 3 )\beta.
\]

Since \( b > 4s + 4 \), this forces \( \beta = 0 \) and \( E \le 3s \). All exterior vertices are now good. The complete host on \( Y \) uses at least \( E \ge 2 + \eta \) colors. On at least five vertices a three-color palette forces a rainbow \( P_4 \), and two colors force two disjoint edges of different colors \cite{BGR}. Thus the required pieces exist also in this case.

Start the sole even component with the four-vertex path, or start two different even components with the two edges. A path of order four may be finished by the first choice. In all cases the number of hub positions saved is two. Continue in alternating order, starting with a hub.

A whole reserved component uses zero attachment edges. In the other cases choose a good endpoint of each piece needing continuation. After banning all reserve colors from the representative cut, a single required attachment has at least one permissible hub. If two attachments are required, the seed consists of just two edges. Each chosen endpoint retains at least two hub neighbors, so the two attachment hubs may be distinct. Orient their hub blocks from opposite ends of the overall order. Their prescribed attachment edges use reserved exterior vertices, hence are disjoint from all free exterior positions.

\subsection{Cut deficits and hub ordering}
Remove the \( v \) reserved vertices from the exterior pool and ban the reserved colors on the cut. Put
\[
 M = n - b - v, \quad a = M + x, \quad
 \rho = \min_{u \in H}d_{\rm free}( u ),
\]
and let \( D \) be the number of missing pairs on this free cut. In the four-spoke case a hub loses at most \( v + 1 \le 6 \) neighbors. Also \( D \le D_0 + 1 \), so \eqref{eq:seedbudget} yields the first inequality below. In the other case \( D \le D_0 + 2 + \eta \le 3s - bx \), yielding it as well. The definition of \( \rho \) supplies the second bound. Together these give
\begin{equation}\label{eq:free}
 D \le s( \rho + 6 ) - bx, \qquad D \le b( a - x - \rho ).
\end{equation}
Indeed,
\[
 a \ge n_* - b - v \ge 3b/2 + 2m - 11/2 \ge 8s + 5/2.
\]
Since \( M - \rho \le D \), it follows that \( ( s + 1 )\rho \ge a - 6s + ( b - 1 )x > 2( s + 1 ) \), so \( \rho \ge 3 \). The misses outside a minimum-degree hub total at most \( D - ( M - \rho ) < ( s + 1 )\rho \). Thus at most \( 2s + 2 \) hubs in all miss at least \( \rho/2 \) free vertices. Call such hubs deficient. There are at most \( 8m \) deficient and at least \( 12m \) other hubs.

List the hubs with no two deficient hubs consecutive, retaining the prescribed first and last hubs when both are required. To see that the ends can be fixed, remove the prescribed endpoints temporarily. Insert a nondeficient hub in each gap between deficient hubs and next to a prescribed deficient end whenever necessary. Even if both prescribed ends are nondeficient, at most one more nondeficient hub than deficient hubs is needed in total for the separation. Place any surplus nondeficient hubs in the resulting gaps. With one prescribed hub put its block first. With two put the blocks first and last, reversing the last component. Divide the remaining list according to the component orders above.

The number of free exterior positions is
\[
 \lambda = N - b - 4 = b + m - 2.
\]
Every position requires adjacency either to one hub or to two consecutive hubs in one block. A one-hub position has at least \( \rho \) candidates. Two consecutive hubs have more than \( \rho/2 \) common candidates because one misses fewer than \( \rho/2 \) free vertices. Each missing crossing disqualifies its exterior endpoint from at most two positions, the two incident with its hub.

\subsection{Hall's inequality}\label{sec:hall}
If Hall's condition \cite{Hall} fails on \( j \le \lambda \) positions, their union has at most \( j - 1 \) vertices. There are at least \( M + 1 - j \) exterior vertices disqualified from every one of these positions. Hence
\begin{equation}\label{eq:hall}
 j > 1 + \rho/2, \qquad j( M + 1 - j ) \le 2D .
\end{equation}
In particular \( j \ge 3 \). Put \( y = a + 1 - \lambda \). Cancellation of the \( v \) reserved vertices gives
\[
 y = n + x - N + 1 \ge d_0 - 1 \ge b/2 + m - 5/2 .
\]
First suppose \( j \le y \). Add \( jx \) to \eqref{eq:hall}, use \( j \le \lambda < 2b \), and substitute \( \rho < 2j - 2 \) in \eqref{eq:free}. The result is \( j( a + 1 - j ) < 4s( j + 2 ) \). But \( j( a + 1 - 4s - j ) > 8s \) by concavity on \( [ 3, y ] \). At \( 3 \) use \( a \ge 8s + 5/2 \). At \( y \) use
\[
 y( \lambda - 4s ) \ge ( b/2 + m - 5/2 )( b - 15m + 2 ) > 8s
\]
for \( b \ge 20m,\ m \ge 2 \). This excludes the first interval.

If \( y \le j \le \lambda \), combine \eqref{eq:free} with weights \( b/( b + s ) \) and \( s/( b + s ) \) to eliminate \( \rho \). Adding \( jx \) in \eqref{eq:hall} now gives
\[
 \lambda y \le j( a + 1 - j ) \le K( a + 6 ), \qquad K = \frac{2bs}{b + s},
\]
where the lower bound is concavity with equal endpoint values. Since \( a + 6 = \lambda + y + 5 \), the margin \( \lambda y - K( \lambda + y + 5 ) \) increases in \( \lambda \) and \( y \) when both exceed \( K \). Their lower bounds \( b + m - 2 \) and \( b/2 + m - 5/2 \) exceed \( 2s > K \). It therefore suffices to show
\[
 ( b + m - 2 )( b/2 + m - 5/2 ) >
 \frac{2bs}{b + s}\,( 3b/2 + 2m + 1/2 ).
\]
At \( b = 20m \), multiplication of the difference by \( 24m - 1 \) gives
\[
 424m^3 - 819m^2 + 429m/2 - 5 > 0 .
\]
Indeed \( 424m - 819 \ge 29 \), and the polynomial equals \( 540 \) at \( m = 2 \). For fixed \( m \), the derivative of the left side is \( b + 3m/2 - 7/2 > 3s \). The derivative of the right side is \( 3s + s^2( 4m + 1 - 3s )/( b + s )^2 < 3s \). This proves the strict comparison for all \( b \ge 20m \), contradicting \eqref{eq:hall} in the second interval.

Hall's theorem assigns distinct free exterior vertices to all positions. Each selected crossing belongs to \( R \) and avoids the reserved colors. The attachments use exterior vertices outside the free pool, so they are distinct edges of the same representative. Reading the component blocks gives a rainbow \( F \), contradicting the assumed least counterexample. This proves \eqref{eq:main} in the stated range of this appendix.

%% file: prices.tex
\section{Host and cycle comparisons}\label{sec:prices}
\subsection{The temporary deletion in the triple step}\label{sec:clip-price}
In \eqref{eq:clip} the term \( 3H - k - 1 \) equals \( H \) for odd \( q \) and \( H - 1 \) for even \( q \). Using \( w \le \lceil x\rceil \) gives
\[
 w - ( 3H - k - 1 ) \le 2 .
\]
For clarity, with \( g = b - q \ge 0 \), the excess in \( x \) over \( 2q - 1 \) is \( ( g( g - 1 ) - 2\eta )/( 2b ) \), less than \( g/2 \) for \( g > 0 \). The upper bounds on \( w - ( 3H - k - 1 ) \) at \( g = 0 \) for \( q = 3, 4, 5, 6 \) are \( 0, 1, 1, 2 \), and a positive \( g \) lowers the last bound to one. A positive first term requires \( w \ge q + l \). The other term in the maximum uses \( G_0 \ge 2q - 2 \). It is at most two, with two possible only at \( q = 3, G_0 = 4 \). There \( w = 5 \), since \( w \le 4 \) gives \( w - 1 + b( x - w ) > 4 \). If the term is one, \( w \le q \) is excluded by the same substitution. For \( q \ge 7 \), \( 2q - 2 \ge 2( T - b ) \). This gives the second entry of \eqref{eq:threecost}. For the first, \( 3k - 6 - \rho_0 l \ge 2T + k \) follows by \( k = 2b + q + 1,\ b \ge q \), with \( l = 0 \) for \( q \ge 7 \). It also exceeds \( n' - 1 \), since \( w \le \lceil x\rceil \).

For the high set use
\[
 k - w - 2 + \xi - ( b - q )l \ge \tfrac32 b + \tfrac12 - A/b - ( b - q )l.
\]
This is positive for \( l \le 1 \). If \( l = 2 \) from the first term then \( b = q \). Otherwise \( q = 3, w = 5 \), giving at least three directly. The restriction \( w \le \lceil x\rceil \) also gives \( 6H - 5 > n' - 1 \) and \( 5 + ( w + 3 )/2 < k + 1 \). These are the only order comparisons needed after the discarded vertices return.

\subsection{Short cycles and the exterior estimate}\label{sec:pricecycle}
We give the numerical details for Section~\ref{sec:cycle}. For \( c \le 2b \), twice the difference between \eqref{eq:floorB} and the first block cap at \( w = x \), before the possible one-unit first-host loss, is
\begin{equation}\label{eq:blockprice}
 2dk - 2d^2 - 3d - ( d + 2 )x + 2 - 4b.
\end{equation}
Use \( x \le b/2 + 3( q - 1 )/2 \), valid here for \( b \ge 3 \), and \( q + 1 \le d \le b/2 + q - 1/2 \). The expression is concave in \( d \). At \( d = q + 1 \) the lower bound is
\[
 ( 7q - 3 )b/2 + ( -3q^2 - 12q + 7 )/2 ,
\]
and at \( d = b/2 + q - 1/2 \) the bound is
\[
 ( b/2 + q - 1/2 )( 5b - 3q + 3 )/2 - 5b - 3q + 5 > 0 .
\]
Both expressions increase with \( b \) from \( b = 3 \) for \( q = 2 \) and from \( b = 2q - 1 \) for \( q = 3, 4 \). The possible first-host loss costs two in \eqref{eq:blockprice}, offset by \( ( d + 2 )( x - 2 ) \). Above \( x \) the increase is \( 2b - d - 2 \) per vertex.

For the second inequality of \eqref{eq:ext}, when \( d \ge 3 \) use the mean contact bound \( \lfloor2c/3\rfloor/2 \) on every nonsingleton active component. Adding \( d/2 \) gives at most \( b \) when \( b \ge q + 1 + d/2 \). If \( q = 3, b = 5, d = 3 \) the floor gives \( 7/2 + 3/2 = 5 \). At \( d = 2 \) a two-active edge costs at most \( \lfloor2c/3\rfloor + 1 \le 2b \). The leaves of any other active star have no contacts. The inactive bound and \( d = 1 \) are immediate.

Put
\[
 W_* = x + d, \qquad L = d\big( c + ( d - 1 )/2\big ) + 1 - 2b .
\]
The lower bound for \( E - \mu \) is \( L + \xi \) except for the one-unit allowance at \( q = 2, w = 2 \). An exterior upper bound with slope \( \beta \in [ 0, b ] \) is most difficult at \( w = x \). At \( w < x \) the extra margin is \( \beta( x - w ) \), and at \( w > x \) it is \( ( b - \beta )( w - x ) \). For \( q = 3, 4 \) we can also compare directly with \eqref{eq:floorA}.

\point{At most one contact.}
For \( p \le 1, d \ge 2 \) we have \( E \le ( d + 2 )W/2 \). At \( d = 2 \) the stronger \( 2( W - 1 ) \) holds. Active singletons, stars and edges cost at most \( 3/2 \) per vertex. Any nonempty inactive part saves at least two from its bound of twice its order. Without such a part \( W \ge 4 \) suffices. The difference at \( d = 2 \) is \( L - 2( W_* - 1 ) = b + 1 - 2A/b > 0 \). At \( q = 2, w = 2 \) the saving \( 2( x - 2 ) \) pays the unit. For \( d \ge 3 \) use \( x \le b/2 + 3( q - 1 )/2 \) to obtain \( L > ( d + 2 )W_*/2 \).

At \( d = 1 \) we have \( E \le 3w/2 \), since the active components are singletons and the inactive ones have circumference at most three. There is an exterior vertex of degree at most two, so \( D \le 7 \). Thus \( E - \mu \ge c - 5 + \xi \), and \( c - 5 > 3x/2 \) if \( q \ge 3 \) or \( b \ge 4 \). For \( q = 2, b = 3, w = 3 \) the four exterior vertices include a vertex of degree at most one. This follows from an active singleton or, in its absence, the exclusion of a four-cycle on four vertices. Then \( D \le 5 \), whereas \( e( G ) \le 28 + 4 = 32 < K - 5 \). For \( w = 2 \) equality requires \( K_8 \sq K_3 \). Every host join between them has the original reserve color, since otherwise opening the two cliques gives the required path and leaves the reserve. Indeed a joining color cannot be represented on a cycle of either clique. A different lost color on a spoke from the old reserve exists since \( D = 7 \). Use it and the join to obtain \( P_N \) by traversing the two cliques.

\subsection{The lower contact range}\label{sec:lowerp}
Suppose \( 2 \le p \le b - 2 \) and write \( t = b - p \). At \( q = 2 \), pairing successors gives \( \mu \ge p( c - p - 1 )/2 \) by summing their degree sums. Twice the margin \( L - ( p + \alpha )W_* + \mu \) is at least
\[
 \begin{cases}
 ( t - \tfrac32 )b - t^2 + 5t - \tfrac12 + 2\eta + ( 2t - 1 )A/b &s = 1, \\
 ( t - 2 )( b - t ) + 2\eta + 2tA/b &s = 2 .
 \end{cases}
\]
The first is at least \( ( 11t - 7 )/2 \) by \( b \ge t + 2 \), and the second is positive. At \( w = 2 \) the saving \( \beta( x - 2 ) \) pays the lost unit because \( \beta = \min\{b, p + \alpha\} \ge 2 \) and \( x \ge 3 \).

For \( q = 3, 4 \) put \( P = ( c + 1 )/4,\ X = W_* - c/2 + 1 \). Up to \( P \), inequality \eqref{eq:chord2} gives the upper bound
\[
 E - \mu \le \alpha W_* + 1 + P X_+
\]
at the real transition. The difference from \( L \) is positive. Here are details of the endpoint test. The variable \( X \) decreases with \( b \). For \( d \ge 2 \) the slope of the displayed upper bound is at most \( \alpha/2 + \max\{0, ( X - P )/2\} \), strictly less than \( 2d - 2 \) already at \( b = 2q - 1 \). At this least budget the margin is at least
\[
 \frac{( 15d - 27 )q - 5d( d + 1 ) + 16}8
 +\ind_{\{d = 2\}}\frac{5q}4 > 0 .
\]
For \( d = 1 \), \( X \le 7/10 \) and \( PX_+ \) decreases while positive. At \( b = 2q - 1 \), \( 1 + P X_+ < q + 1 = L \).

From \( P \) to \( b - 2 \) use \eqref{eq:chord1}. The upper comparison
\[
 ( p + \alpha )W_* - \cb p - p( c - 2p ) + \phi( c - 2p )
\]
is convex in \( p \). At \( P \) the stronger charge dominates the preceding one, since \( ( \kappa + 1 )/2 = P \) and the loss from using \( \phi( \kappa ) \) rather than \( ( \kappa + 1 )^2/8 \) is at most one for \( \kappa \ge 5 \). At \( p = b - 2 \) the upper bound on \( e( G ) - B_b( M ) \) is
\[
 -2b + \cb s + 2s + 5 + \phi( s + 4 ) - ( 2 - \alpha )W_* < 1.
\]
Use \( b \ge 2q - 1,\ W_* \ge 2q - 1 + d \) and \( s = q + 1 - d \). For \( p = b - 1 \ge 2 \) the corresponding expression, with the exterior slope capped at \( b \), is
\[
 -b + s( s + 1 )/2 + 1 + \phi( s + 2 ) - ( 1 - \alpha )_+ W_* .
\]
It is below \( C_0 \) for \( q = 3, 4 \). For \( q = 2 \) use the saving \( \beta( x - 2 ) \) at the first host. The only equality is \( b = 3, \eta = 0, s = 2, w = 3 \). In this case a triple is prescribed. All four exterior vertices would have two contacts each. A common contact supplies the triple and the remaining cycle path supplies all other nonreserved components. Distinct consecutive contacts of different rows give \( P_{k + 1} \). Eight distinct nonconsecutive contacts cannot fit on eight positions.

\subsection{Excess contacts and the smallest target}\label{sec:tiny}
For \( p = b + i > b,\ d = 1 \), take the exterior bound of Section~\ref{sec:more}. The upper estimates on \( e( G ) - B_b( M ) \) at \( w = x \) are
\[
\begin{array}{c|l}
( q, i )&\text{upper bound}\\ \hline
 ( 2, 1 )& b + 2 + ( 3/2 - b )x\\
 ( 3, 1 )& b + 4 + ( a - b )x\\
 ( 4, 1 )& b + 7 + ( 2a - b )x\\
 ( 4, 2 )& 2b + 7 + ( 3/2 - b )x .
\end{array}
\]
Here \( a \le ( b + 1 )/q \). For \( q = 3, 4 \) all entries are below one by \( b \ge 2q - 1 \). For \( q = 2, b = 3 \) the first entry is \( 1/2 \) or \( 1 \) according as \( \eta = 0 \) or \( 1 \), and it decreases for larger \( b \). At \( w = 2 \) and \( b = 3 \) the corresponding bounds after the early credit and the one-unit allowance are zero and one. These are strictly below \( 1 + \eta \).

For \( q = b = 2 \) the only target here is \( P_5 \sq P_3 \sq P_2 \). We need the separate \( d = 1 \) check. There is a six-cycle, and \( W = w + 1 \) with \( w = 2, 3 \). An exterior edge cannot have an attached end because that would give \( P_8 \). If the exterior contains a triple, it is the prescribed \( P_3 \) and we cut \( P_5 \) from the cycle. Thus the exterior is a matching with isolated vertices. The spoke origins have distinct contacts across different rows, since a shared contact gives \( P_3 \) and leaves \( P_5 \). The contact union is nonconsecutive, so there are at most three spokes.

Without a matching edge, \( w = 3 \) gives \( e( G ) \le 18 < 19 \). For \( w = 2 \) a row of degree at most one gives \( D \le 5 \). Equality needs a complete six-vertex core and three spokes. Two distinct origins give \( P_3 \) and \( P_5 \) by extending paths on two and four clique vertices. Otherwise an isolated row gives \( D \le 3 \). With a matching edge, \( D \le 5 \), and counting forces at least two spokes for \( w = 2 \) and three for \( w = 3 \). In either case \( \mu \le 2 \). A represented matching edge and the original reserve have different colors. Joining them by a host edge gives a rainbow triple using one of the two edges. At most one cycle color is banned. Ore's theorem on six vertices gives a cycle, and a surviving spoke gives \( P_7 \), which splits as \( P_5 \sq P_2 \).

\subsection{The core retained after a fold}\label{sec:pricecore}
We check the bound in Lemma~\ref{lem:surviving} for the range used here, \( q \ge 5,\ b \ge 2q - 1 \). In particular \( x \ge 2q - 1 \). Expanding \eqref{eq:coreprice} gives
\begin{equation}\label{eq:scalar}
 ( l - q/2 - 1/2 )b + \frac{( l + 2 )( l + 3 )}2 - 5q + 2+
 ( q - 1 )( q - 3/2 ) - A + \frac{( q - 1 )A}b + g( b - q + 1 ).
\end{equation}
For \( q = 5 \) the expression is \( 6 + ( b - 4 )( g - A/b ) \), with \( P = 5 \). At \( b = 9 \) use \( \eta = 1, J \le 4 \), giving \( g > A/b \). At \( b \ge 10 \) use \( J \le 5 \). The difference is increasing until the cap \( g = 3 \), and stays positive thereafter. At \( b = 10, \eta = 0, J = 5 \) it is zero, but this requires a multiple-insertion exception in the even block. In \eqref{eq:crossdef} its cost is at least one below twice the mean deficiency, by the argument of Lemma~\ref{lem:contacts}(ii). This supplies strictness.

At \( q = 6 \) again \( \cb{P - 1} = 6 \). For \( b = 11 \) we have \( \eta = 1, J \le 5 \), giving \( g \ge 25/11 \) and the bound \( 74/11 \). At \( b = 12 \) and \( J \le 5 \) the bound exceeds six. When \( J = 6, \eta = 0 \) it is \( 35/6 \) before the same one-unit saving. For \( b \ge 13 \) use \( g \ge 11/5 \) and \( A \le 21 \). The resulting lower bound
\[
 -b/2 - 23/2 + 105/b + 11( b - 5 )/5
\]
is increasing and exceeds six at 13. If \( \eta = 1 \) and \( b \ge 13 \), the better bound \( J \le 5 \) also gives \( g \ge 11/5 \).

For \( q \ge 7 \) replace \( A \) in \eqref{eq:scalar} by \( q( q + 1 )/2 \), and use \( l \ge q/2 \). We obtain
\[
 -b/2 + 5q^2/8 - 27q/4 + 13/2+
 \frac{q( q^2 - 1 )}{2b} + g( b - q + 1 ).
\]
Here \( g \ge 9/4 \), and \( g = 3 \) for \( q \ge 9 \), since \( x - q \ge 5q/4 - 2 \). For \( 7 \le q \le 11 \) these lower bounds are increasing in \( b \) from \( 2q - 1 \). At \( q = 7, 8 \) they give at least \( 7q^2/8 - 11q/2 + 27/4 \), with another \( b/2 \) from \( l - q/2 \) at \( q = 7 \). Both exceed 15. For \( 9 \le q \le 11 \) the bound is at least \( 7q^2/8 - 19q/4 + 27/4 \). For \( q \ge 12 \) drop the positive reciprocal term, giving \( 5q^2/8 - 19q/4 + 7 \). Both of the latter bounds exceed
\[
 \tfrac12( 2q/3 + 4/3 )( 2q/3 + 1/3 )\  \ge \ \cb{P - 1}
\]
on their stated intervals. The comparisons follow by subtracting the right side and expanding at the left endpoint.

\subsection{The final disintegration prices}\label{sec:jprice}
For \( j \ge 2 \), subtract the bound on \( e( G ) \) and the price in \eqref{eq:retainedprice} from \( K \). At \( w = x \) the difference is at least
\begin{equation}\label{eq:jend}
 j\left( \tfrac32( b - j ) + 2 - A/b\right ) - 2( b - q + 1 ) - 6( q - 1 )/x .
\end{equation}
For \( 3 \le w < x \) the extra term is \( ( x - w )( j - 6( q - 1 )/( wx ) ) \ge 0 \). For \( w > x \) the palette increase \( b( w - x ) \) pays the change. Concavity in \( j \) reduces the comparison to \( 2, b - R_0 \). At two we obtain \( b + 2q - 4 - 2A/b - 6( q - 1 )/x > 0 \). At the other endpoint it suffices to show
\[
 F( R_0 ) = \tfrac32 R_0( b - R_0 ) - 2R_0 - A + AR_0/b + 2q - 2 > 3 ,
\]
since \( 6( q - 1 )/x < 3 \). This expression increases with \( b \) and with \( R_0 \) in the indicated range, and is smallest for \( A = q( q + 1 )/2 \). For \( q \ge 9 \) take \( b = 2q - 1,\ R_0 = ( q - 1 )/6 \) as lower bounds. Using \( q( q^2 - 1 )/( 12( 2q - 1 ) ) > ( q^2 - 1 )/24 \) gives \( F( R_0 ) > q/2 - 3/2 \). For \( q = 5, 6 \) use \( R_0 \ge 1,\ b \ge 2q - 1 \). At \( q = 7 \) take \( R_0 \ge 1 \) for \( b \ge 14 \) and \( R_0 = 2 \) at 13. At \( q = 8 \) take \( R_0 \ge 2,\ b \ge 15 \). Substitution gives respectively lower bounds \( 14/3,\ 43/11,\ 7/2 \) or larger.

For \( j = 0 \) compare the numerator of the ratio in Section~\ref{sec:core} with \( 33( k - 1 - w )/20 \). On \( [ 3, x ] \) the difference is convex. At 3 the numerator is \( 2b + 3/2 \), and at \( x \) it is at most \( 9b/4 - 5( q - 1 )/4 + 3 \), whereas the denominator is at least \( 3b/2 - q/2 + 3/2 \). Both comparisons are strict. Above \( x \) the term \( -\xi \) decreases the difference. We also have \( w + 5 \le k - 5 \) from \( w \le \lceil x\rceil \) and \( b \ge 2q - 1 \). This is the reason for keeping the real \( x \) until the last integer comparison.

%% file: dependencies.tex
\section{Starting the induction and adding triples}\label{sec:inputs}

\subsection{The initial assertions}\label{sec:inputlist}
We state the exact initial cases needed in Section~\ref{sec:nopair}. The reduction never removes the last odd component.

Let \( G \) be a mixed forest whose even paths have order at least four. For this appendix write \( n_G = |V( G )| \), \( b_G = \nu( G ) - 2 \), and \( \eta_G = 1 \) if and only if it has one even component. Put
\[
 S_G( v ) = \max\{\cb{n_G - 2} + 2,\ B_{b_G}( v ) + 2 + \eta_G\}.
\]
An assertion of forcing at \( S_G( v ) \) is an assertion about arbitrary colorings of the \emph{complete} host \( K_v \). It does not allow previously banned colors to be deleted from that host.

The smaller bases require forcing at \( S_G( v ) \) for \( v \ge n_G \) in two situations. In the first there is one odd component and it is \( P_3 \). In the second there are \( 1 \le Q \le 6 \) odd components, each of order at least five. One may assume that there are either one or two even components by grouping as in Section~\ref{sec:nopair}. The single-even flag must be preserved. For example the last three base intervals use the following parameters, with \( b = b_G,\ \eta = \eta_G \).
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule \( Q \)&\( n_G \)&Least \( b \)&Real intersection \( n_* \)\\
\midrule
4&\( 2b + 8 \)&\( 10 - 2\eta \)&\( ( 5b + 23 )/2 + ( 15 - \eta )/b \)\\
5&\( 2b + 9 \)&\( 12 - 2\eta \)&\( ( 5b + 27 )/2 + ( 21 - \eta )/b \)\\
6&\( 2b + 10 \)&\( 14 - 2\eta \)&\( ( 5b + 31 )/2 + ( 28 - \eta )/b \)\\
\bottomrule
\end{tabular}
\end{center}
Lemma~\ref{lem:outer} proves the initial and far ranges for each base, and Appendix~\ref{app:cover} covers \( b \ge 20( Q + 2 ) \), where \( Q = 1 \) also for the single triple. For the smaller budgets, Lemma~\ref{lem:small34} treats \( P_3 \sq P_4 \). At \( b \ge 2 \), Lemma~\ref{lem:smalltop} and Appendices~\ref{app:shortsmall} and~\ref{sec:middle} treat every possible longest cycle through \( \lceil n_* \rceil \). Lemma~\ref{lem:smalllater} covers subsequent hosts. We include the cycle exchange in Section~\ref{sec:swapmiddle} to describe how to count a witness used in a replacement.

\input{outer}
\input{restore}
\input{exchanges}

%% file: outer.tex
\subsection{Two host ranges independent of the finite packing inputs}\label{sec:outer}

For this subsection take any mixed forest \( G \) without an edge component. Write \( N = n_G,\ b = b_G,\ \eta = \eta_G \), and let \( q \) count \emph{all} its odd paths. The first range follows by forgetting the breaks between components. For the second range we keep the components and remove a shortest odd one.

\begin{lemma}\label{lem:outer}
The upper bound of Proposition~\ref{prop:nopair} holds for
\[
 N \le n \le
 \begin{cases}
 \lfloor( 5N - 6 )/4\rfloor &\text{if \(N\) is even}, \\
 \lfloor( 5N - 9 )/4\rfloor &\text{if \(N\) is odd},
 \end{cases}
 \qquad\text{and for}\qquad n \ge 60N .
\]
\end{lemma}
\begin{proof}
For the first assertion put \( u = \lfloor( N - 1 )/2\rfloor - 1 \). Yuan's path theorem \cite[Theorem~1]{Yuan} gives the two terms \( \cb{N - 2} + 1 \) and \( B_u( n ) + 1 + \ind_{\{N\ {\rm even}\}} \) for \( P_N \). The first is at least the second precisely up to the stated integer bound. A rainbow \( P_N \) can be cut into \( G \).

For the second assertion \( n_* \le 5b + 5 + 1/b < 60N \) by \eqref{eq:cross}. We use induction on \( q \), with the all-even theorem \cite[Theorem~2.2]{Unified} when the last odd path is removed. Appendix~\ref{app:cover} treats \( b \ge 20( q + 2 ) \), so suppose \( b \le 20q + 39 \). Write
\[
 G = P_{2a + 1} \sq J, \qquad T = |V( J )|, \quad g = \nu( J ) - 2, \quad c_0 = 2 + \eta,
\]
where the displayed odd path is shortest. Then \( b = a + g,\ qa \le b,\ T = 2g + q + 3,\ q \le g + 2 \). Here \( g \ge 0 \), and \( g = 0 \) implies \( J = P_4 \). At every order \( y \ge 60T \) the count \( B_g( y ) + c_0 \) forces \( J \). This includes the single even path, with \( P_4 \) covered by \cite[Proposition~3.2]{BGR}.

Take a full representative \( R \) with \( B_b( n ) + c_0 \) edges. Set
\[
 \theta =
 \begin{cases}
 1/20 & g = 0, \\
 1/6 & 1 \le g \le 3, \\
 1/4 & g \ge 4.
 \end{cases}
\]
Delete a vertex of maximum current degree whenever that degree is at least \( g + \theta n \) and the graph left at its new order \( y \) has at least \( B_g( y ) + c_0 \) edges. Let \( A \) be the set deleted, \( s = |A| \), and \( z \) the final surplus above this last count. The number of edges of \( R \) meeting \( A \) is exactly
\begin{equation}\label{eq:outerloss}
 B_a( n ) + g( s - a ) - z.
\end{equation}
Since each deletion removes at least \( g + \theta n \) edges, \( s \le a/\theta \le 20a \). Thus \( n - s \ge 60T \). The original complete host off \( A \) contains a rainbow copy of \( J \). Its edges need not belong to \( R \). Remove its vertices and ban its at most \( T - 1 \) colors in \( R \), obtaining a graph \( D \). It suffices to find a \( P_{2a + 1} \) in \( D \).

We use the connected path bound of Balister, Gy\H{o}ri, Lehel and Schelp \cite[author version, Theorem~1.3 and (1.1)]{BGLS}. For \( a \ge 2 \), a connected \( P_{2a + 1} \)-free graph on \( v > 2a \) vertices, \( v \ge ( 5a - 1 )/2 \), has at most
\begin{equation}\label{eq:outerconn}
 B_{a - 1}( v ) + 1 = ( a - 1 )v - \cb a + 1
\end{equation}
edges. The difference between this and the other connected bound is \( ( a - 2 )( v - ( 5a - 1 )/2 ) \). Every vertex in \( A \) retains at least \( g + \theta n - 2T + 1 > 120\theta a \) edges to vertices present at its deletion, since it lost at most \( T \) endpoints and \( T - 1 \) colors. These edge sets are disjoint. If \( s \ge 1 \) this settles \( a = 1 \) and puts all components meeting \( A \) above both order thresholds of \eqref{eq:outerconn}.

\point{Stopping at a small maximum degree.}
In this case a vertex of the chosen \( J \) has degree at most \( g + \theta n + s \) in the original representative. Consequently
\[
 e( D ) \ge B_b( n ) + c_0 - T( g + \theta n ) - sT - ( T - 1 ).
\]
Put \( K = g + 1/2 - \theta T \). If \( s = 0 \), the Erd\H{o}s--Gallai bound \( ( a - 1/2 )( n - T ) \) contradicts this inequality since
\[
 \frac{\cb{b + 1} + ( g + 1/2 )T}{n}
 < \frac b{240} + \frac{g + 1/2}{60} < K .
\]
For \( q = 1 \) use \( b \le 59,\ T = 2g + 4 \). For \( q \ge 2 \) use \( b \le 2g + 1,\ T \le 3g + 5 \), so the middle expression is at most \( ( 2g + 1 )/80 \).

Let \( s \ge 1 \). If \( D \) avoids the path, the union of its components meeting \( A \), of order \( v \), has more than \( 120\theta as \) edges and at most \( ( a - 1 )v \) by \eqref{eq:outerconn}. Thus \( v > 120\theta s \). Retain one subtraction \( \cb a - 1 \) on this union and use Erd\H{o}s--Gallai on the rest. We obtain
\[
 e( D ) \le ( a - 1/2 )( n - T ) - \cb a + 1 - v/2 .
\]
Combining gives
\[
 Kn \le \cb{b + 1} - \cb a + ( g + 3/2 - a )T + sT - v/2 - c_0 .
\]
The binomial difference is \( ( g + 1 )( a + g/2 ) \le ( g + 1 )b \). Since \( a \ge 2,\ n > 120b,\ n > 60T \), and \( s \le a/\theta \), this requires
\[
 120K \le 3g + 2 + ( T/\theta - 60 )_+ .
\]
For \( g = 0 \) the comparison is \( 36 > 22 \). For \( g = 1, 2, 3 \) the left sides are at least \( 20, 80, 140 \) and the right sides at most \( 5, 14, 35 \), respectively. For \( g \ge 4 \) we have \( 120K \ge 30( g - 3 ) > 15g - 38 \), again a contradiction.

\point{Stopping to preserve the count for \( J \).}
Now the next degree \( d \) is at least \( g + \theta n \) and exceeds \( g + z \). Deleting any \( j \le a \) vertices costs at most \( B_j( n ) \) edges, so \( s \ge a \). The deleted degrees are nonincreasing, and \eqref{eq:outerloss} yields
\[
 z < \frac{B_a( n ) - ga}{s + 1}.
\]
Also \( z < n/2 + N \). Otherwise any two deleted vertices have more than \( 2N \) common neighbors. Order \( a \) of the deleted vertices and insert distinct common neighbors between successive ones, with one neighbor at each end. Avoid the \( T \) vertices of \( J \), edges of its at most \( T - 1 \) colors and the already used vertices of the path. This gives \( P_{2a + 1} \) in \( D \).

Keep only the edges of \( D \) meeting \( A \). Every nontrivial component meets \( A \), so by \eqref{eq:outerconn} the surviving count satisfies
\[
 B_a( n ) + g( s - a ) - z - sT - ( T - 1 ) \le B_{a - 1}( n - T ) + 1 .
\]
In particular \( n \le z + ( s - a )( T - g ) + a + 2T \). On \( a \le s \le 2a \) use \( z < n/2 + N \). On \( 2a \le s \le a/\theta \) use convexity of \( an/s + ( s - a )( T - g ) \). Together these give
\[
 n < \max\{n/2 + N + a( T - g ),\ \theta n + ( 1/\theta - 1 )a( T - g )\} + a + 2T .
\]
For \( q \ge 2 \), \( a( T - g ) = a( b + q + 3 - a ) \) is increasing up to \( ( b + 1 )/q \), giving
\[
 \frac{a( T - g )}{b + 1} \le 21 + \frac{22}q - \frac{40}{q^2} < 25.
\]
For \( q = 1 \), use \( ( b + 4 )^2/4 < 25( b + 1 ) \) for \( b \le 59 \). Thus \( a( T - g )/n < 25/120 \) and \( ( a + 2T )/n < 1/30 \). The first entry of the maximum is too small. In the second entry use \( T = 4 \) for \( g = 0 \), \( T - g \le 11 \) for \( 1 \le g \le 3 \), and the bound \( 25/120 \) for \( g \ge 4 \). This finishes the induction.
\end{proof}

%% file: restore.tex
\subsection{Restoring one triple at every budget}\label{sec:triplelarge}

The difference between the two forcing palettes pays for a center or a triangle. If neither can be removed at this cost, we use the high vertices to build a long path. A small allowance is needed when a triangle costs one color more than the difference.

\begin{lemma}\label{lem:restore}
Let \( G = J \sq P_3 \) have no edge component, with \( J \) mixed. Write \( N = |V( G )|, \ b = \nu( G ) - 2 \), and let \( q \) count all odd paths of \( G \). Suppose the bound for \( J \) holds at orders \( n - 1 \) and \( n - 3 \), where \( n \ge N \). Then \( S_G( n ) \) colors force \( G \).
\end{lemma}
\begin{proof}
Here \( b \ge q \ge 2 \), \( N = 2b + q + 4 \), \( k = N - 2 \), \( H = \lfloor N/2\rfloor \ge 5 \), and \( \varepsilon = N - 2H \). Put
\[
 A = \cb{q + 2} - \eta, \quad n_* = ( 5b + 4q + 7 )/2 + A/b, \quad
 L = b( n_* - n )_+, \qquad \xi = b( n - n_* )_+ .
\]
In particular \( n_* \le 2N - 5 \), since \( A/b \le ( 3b - 1 )/2 \) ( for \( b = 2 \) we necessarily have \( \eta = 1 \) ). Take an avoiding coloring with exactly \( S = S_G( n ) \) colors. The two differences are
\[
 \begin{split}
 S - S_J( n - 1 )&= \min\{3N - 12 + \xi, n - 1 + L\} \ge n - 1, \\
 \Delta = S - S_J( n - 3 )&= \min\{3N - 12 + \xi, n + 2b - 3 + L\}.
 \end{split}
\]
Indeed, \( n - \xi \le n_* \le 2N - 5 \). If a center sees at least \( N \) colors, mark \( N \) differently colored spokes, delete the center and merge all its surviving colors into one. The cost is at most \( n - 1 \). A rainbow \( J \) leaves at least three marked neighbors unused and blocks at most one marked color. This gives the required triple. Thus every color degree is at most \( N - 1 \).

For a rainbow triangle, delete its vertices and merge its surviving colors. If a full representative has \( e \) edges meeting the triangle and \( a \) triangle colors represented off it, the cost is at most \( e + ( a - 1 )_+ \). Indeed, charge every lost color or merged color with a representative on the deleted set to that representative. Only the \( a \) other colors remain, of which one can be kept if \( a > 0 \). A cost at most \( \Delta \) is impossible, since the rainbow \( J \) would leave two of the original triangle colors free. In particular there is no rainbow triangle on three vertices of representative degrees at most \( T \) if \( 3T + 2 \le \Delta \). When two sides are representative spokes to vertices of degrees at most \( T \), it suffices that \( N + 2T - 3 \le \Delta \). The spokes count twice in the degree sum and \( a \le 1 \).

We can assume \( n < 3N - 2b + 2 \). Otherwise \( \Delta \ge 3N - 1 \) ( the first term uses \( b( 3N - 2b + 2 - n_* ) \ge 11 \) ). This excludes every rainbow triangle. A shortest rainbow cycle would give a rainbow triangle by splitting at a chord, so a representative would have at most \( n - 1 < S \) edges.

\point{Selecting a representative.} Minimize the sum of the squares of the representative degrees. Subject to this maximize the number of representative edges induced by vertices of degree at least \( H \). Write \( R \) for the resulting graph, \( L_D = \{v:d_R( v ) \le D\} \) and \( m_D = |\{v:d_R( v ) = D\}| \). Call level \( D \) admissible if there is no rainbow triangle on \( L_D \) and for every two representative spokes \( vx, vy \) to \( L_D \) the color of \( xy \) is one of their colors. Both tests above suffice. The complete coloring on \( L_D \) then has at most \( |L_D|-1 \) colors if \( L_D \ne \varnothing \). At most one representative spoke at each vertex outside \( L_D \) has a color absent from this palette. If \( U_D = V( R ) \setminus L_D \), and \( z \) colors of the low palette are represented inside \( U_D \), at most \( n - 1 - z \) representative edges meet \( L_D \). Moreover two such spokes with \( d_R( x ), d_R( y ) \le d_R( v ) - 2 \) are impossible. For example, replacing \( vx \) by \( xy \) of the same color changes the square sum by \( 2( d_R( y ) - d_R( v ) + 1 ) < 0 \).

At every admissible level we have
\begin{equation}\label{eq:restoreU}
 |U_D| \ge N - 2 .
\end{equation}
First \( e( R[ U_D ] ) \ge S - n + 1 > \cb{k - 2} \), so \( |U_D| \ge N - 3 \). At equality put \( a = N - 3 \). A monochromatic low graph permits at most \( a + 1 \) edges meeting it, whereas \( S - \cb a \ge a + 2 \). Reserve a rainbow triple there. In \( R[ U_D ] \) ban its colors. The resulting number of missing pairs is at most
\[
 \cb a - e( R[ U_D ] ) + z \le n - N - \xi \le N - 5 = a - 2 .
\]
Adding a universal vertex and applying Ore's theorem gives a spanning path on the original \( a \) vertices, which cuts into \( J \). This proves \eqref{eq:restoreU}.

\point{The first two levels.} Level \( H - 1 \) always passes both tests. In fact \( \Delta \ge N + 2H - 4 \ge 3H - 1 \). For the first inequality compare the linear entry with \( N + 2H - 3 \) at \( n_* \). The difference is
\[
 ( b - 9 )/2 + \varepsilon + A/b > -2 ,
\]
and \( 3N - 12 \ge N + 2H - 3 \). The difference exceeds \( -1 \) if \( q \ge 3 \) or \( b \ge 6 \), using \( A \ge 9 \) or \( A \ge 5 \), respectively. Thus the two-spoke test at level \( H \) also passes unless \( \Delta = N + 2H - 4, \ q = 2, \ 2 \le b \le 5, \ n \le N + 5 \). The following argument covers this possible shortfall of one color.

Suppose the two-spoke test fails at \( H \). Then a vertex \( v \) of degree \( N - 1 \) sees two degree-\( H \) vertices. It has no neighbor of degree less than \( H \), since that neighbor and one of the two would pass the triangle price test and the square-sum switch. Put \( U = U_{H - 1} \), \( l = n-|U| \le 5 \). Call a vertex of \( U \) weak if it has at least two neighbors outside \( U \). Each weak vertex has degree \( H \), by the switch. None is adjacent to \( v \). Indeed, replace one of its spokes to two low neighbors by the edge between them of the same color. The recipient must have degree \( H - 1 \) by minimality, so the new graph is still square-minimal. Now \( v \) sees a vertex of degree \( H - 1 \) and another of degree \( H \). The cheaper triangle and the strict switch give the same contradiction in this new representative.

If \( e \) vertices are weak then \( e \le 5 - l \). For \( l > 0 \), writing \( k_z \) for the number of neighbors of \( z \in U \) off \( U \), the low palette also gives
\[
 e( R - U ) + \sum_{z \in U}( k_z - 1 )_+ \le l - 1 .
\]
Hence \( e \le 2 \). If \( e = 2 \), each weak vertex has two low neighbors. If \( e = 1 \), it has at most three. Indeed, four require \( l = 4 \) and \( e( R - U ) = 0 \). The equal switch just described would replace a vertex of internal degree \( H - 4 \) by one of internal degree \( H - 2 \), contrary to the secondary choice of \( R \).

The component of \( R[ U ] \) containing \( v \) has order at least \( N \). Every weak vertex has internal degree greater than \( e \), and all other vertices have internal degree at least \( H - 1 \). On a longest path rotate each weak end, keeping the opposite end fixed. An end of degree \( d \) has \( d - 1 \) distinct alternative ends, so together with the old end there are \( d > e \) choices. Both ends can therefore be made nonweak. If the order of the path is at most \( 2H - 2 \), its ends have degree sum at least its order, so it closes and extends. At order \( 2H - 1 = N - 1 \) it either closes or has an end of internal degree \( H - 1 \), which extends by a low neighbor. This contradiction proves the two-spoke test at \( H \).

For \( H \ge 6 \), \( N + 2H - 4 \ge 3H + 2 \), so triangles on \( L_H \) are also excluded. For \( H = 5 \) we have \( N = 10,\ b = q = 2,\ \eta = 1 \). The price \( 3H + 2 = 17 \) is available except at \( n = n_* = 15 \), where \( \Delta = 16 \). For the cost \( e + ( a - 1 )_+ \) to exceed sixteen we need \( e = 15 \) and \( a = 3 \). Thus all three vertices have degree five, there is no internal representative edge, and all three triangle colors have their representatives off the triangle. Its fifteen incident representatives reach just twelve other vertices. Two of them therefore meet at a common neighbor, contradicting the two-spoke test already proved. This establishes admissibility at \( H \).

\point{Choosing the high set.} If an admissible \( D \in \{H, H + 1, H + 2\} \) has \( m_D \le D - H \), take \( U = U_D \). Each vertex of \( U \) has at most \( 1 + m_D \) low neighbors, by the square-sum switch. Thus \( \delta( R[ U ] ) \ge H \). This choice is possible when \( \Delta \ge \max\{3H + 8, N + 2H + 1\} \). Indeed, if all three admissible levels failed the multiplicity test, one, two and three vertices respectively at these levels would induce a forest and meet at least \( 6H + 3 > n - 1 \) edges.

Suppose this choice is unavailable. Put \( x = m_H > 0, \ y = m_{H - 1} \). In the branch \( \Delta \ge \max\{3H + 5, N + 2H - 1\} \) there are at least two vertices of degree \( H + 1 \). As \( L_{H + 1} \) induces a forest and meets at most \( n - 1 \) edges, we have
\[
 ( H - 2 )( x + y ) + x + 2H + 1 \le n - 1 \le 2H + q + 8 .
\]
In the other branch use \( L_H \) instead, to get
\[
 ( H - 2 )( x + y ) + x + 1 \le n - 1
 \le 2H + q + 4 + \ind_{\{H = 5\}} .
\]
For the upper bounds, if \( N \ge 14 \) the clique entry of \( \Delta \) already pays the two tests at \( H + 2 \), so use the linear entry. For \( 10 \le N \le 13 \) the same computation applies at \( n \ge n_* \) since \( 3N - 12 \ge n_* + 2b - 3 \), and the earlier hosts follow from \( n_* \le 15, 17, 20 \) for \( N = 10, 12, 13 \), respectively. Using \( 3q + 3 \le 2H \) we conclude \( x + y \le 4 \), except possibly when \( H = 5, \ x = 1 \).

Use \( U = U_{H - 1} \). There are \( x \) distinguished vertices of degree \( H \) in \( R \). Every other vertex of \( U \) has degree at least \( H \) in \( R[ U ] \). Each distinguished vertex has internal degree at least \( H - 1 - y \), by the switch. If \( x = 1 \) and this vertex is isolated in \( R[ U ] \), discard it and use \( U_H \), where the same ordinary bound holds. In all cases write \( u = |U| \). We have \( u \ge N - 2 \), and if there are distinguished vertices then \( u - x \ge N - 2 \) by \eqref{eq:restoreU} at \( H \). For an ordinary choice of \( U \) with no exceptions write \( x = 0 \) below.

\point{The two small orders.} If \( u = N - 2 \), there are no exceptions. A host edge off \( U \) and an incident spoke to \( U \) can be chosen of different colors. Otherwise all edges meeting the complement have one color, giving at most \( \cb{N - 2} + 1 \). Ban the two colors in \( R[ U ] \), open a Hamilton cycle at the spoke and append the two vertices. If \( u = N - 1 \) and the minimum internal degree is at least \( H \), use a single host spoke and one ban. Here is the cycle check. In order \( N - 1 \) at most two vertices drop to degree \( H - 1 \). In order \( N - 2 \) at most four drop to degree \( H - 1 \) or less and at most one to \( H - 2 \). For even \( N \) in the latter case the largest Chv\'atal index is \( H - 2 \). For odd \( N \), \( H \ge 6 \) and the index \( H - 1 \) also fails its antecedent. This proves Hamiltonicity in both orders by \cite{Chvatal}.

The remaining case \( u = N - 1 \) has just one distinguished vertex \( z \) of internal degree between \( 1 \) and \( H - 1 \). Take a representative spoke from \( z \) to the complement. Close all ordinary pairs by degree sum at least \( 2H \ge u \). If \( z \) has two internal neighbors this gives a Hamilton cycle by closure. If it has only one, use a Hamilton cycle on \( U - \{z\} \) opened at that neighbor. Indeed every vertex there has degree at least \( H \) except one of degree at least \( H - 1 \). Either construction, with the spoke, gives \( P_N \).

\point{Larger high sets.} Assume \( u \ge N \). For \( H \ge 6 \) each distinguished vertex has internal degree at least \( x + 1 \). Thus every component contains an ordinary vertex, and the two ends of a longest path in a component can be made ordinary by successive rotations. Consequently a component of order at least \( N \) gives \( P_N \). A shorter longest path would close by degree sum and then extend. At \( H = 5 \) we still have internal degree at least \( x \) at the distinguished vertices. A longest path with both ends distinguished can make one end ordinary, since the fixed end is unavailable among the at least \( x \) choices. To fail to make the other end ordinary even after repeated rotations fixing the first, all \( x \) distinguished vertices must be reached, all of internal degree exactly \( x \). For \( x = 2 \) both must see both degree-four vertices, contrary to the forest on \( L_H \). For \( x = 1 \) delete the pendant vertex. Only its neighbor can now have degree below \( H \), and that neighbor has degree at least \( H - 1 \). The same rotations give \( P_N \) if at least \( N \) vertices remain in the component. At order \( N - 1 \) use a Hamilton cycle opened at the neighbor and restore the pendant vertex. Finally for \( x \ge 3 \) the ends have sum at least \( 5 + 3 = N - 2 \), so a path in a component of order at least \( N \) reaches order \( N - 1 \). A distinguished end of internal degree \( x \le 4 \) then extends to a low neighbor.

It remains to join two shorter components. When \( H \ge 7 \), each distinguished vertex has internal degree at least \( x + 2 \). Choose any host joining edge and ban its color. At most one component loses an edge. In each take a longest path starting at the prescribed endpoint. Its other end can be made ordinary by rotation, as every distinguished vertex retains degree greater than \( x \). The two orders are at least \( H + 1 \) and \( H \), giving \( P_N \) across the join. For \( H = 5, 6 \) take unbanned paths in the two components. Each has at least \( H + 1 \) vertices since one end can be made ordinary. At \( N = 10 \) the components of \( G \) have orders \( 3, 3, 4 \). At \( N = 12 \) they have orders \( 3, 3, 6 \) or \( 3, 5, 4 \), and at \( N = 13 \) they have orders \( 3, 3, 3, 4 \). In each case partition the components into two groups of total order at most \( H + 1 \) each and cut the paths. This proves the lemma.
\end{proof}

%% file: exchanges.tex
\subsection{Replacing a gap middle and counting the available vertices}\label{sec:swapmiddle}
We give more detail on the changes of cycle used in the small bases. The point is to keep all choices of replacement on one incidence graph. Let \( C \) be a rainbow cycle in a full representative. Cut it into consecutive paths. Suppose the paths to be extended each need one more vertex, and we may choose either of their two ends for this extension. Fix a set \( U \) of pairwise nonconsecutive positions of \( C \), disjoint from all ends at which we propose to extend a path. Write \( u^-, u^+ \) for the two cycle neighbors of a position \( u \in U \).

For each block \( i \) make a list of vertices \( z \) outside \( C \). Put \( z \) on the list if for some permitted end \( a \) of the block either
\begin{enumerate}[label=\textup{(\roman*)}]
\item \( za \) is represented, or
\item there is a position \( u \in U \) for which \( zu^-, zu^+ \) and \( ua \) are all represented.
\end{enumerate}
Use only unoccupied vertices and edges of allowed colors. Keep the marked ends fixed in both tests. A position in the second test may be used only when it is free to change. If the second test has been assigned in advance to one specified column \( z_0 \), one may allow all its possible choices of \( u \) in that column. All other columns then use the first test only. A system of distinct representatives of these lists suffices. Indeed, if it uses the second test, replace \( u \) by \( z_0 \) and append \( u \) at \( a \). The move is valid even if \( u \) lay in the very block to be lengthened. The other tests are unchanged. All the edges now used belong to one full representative. More generally several such columns can be used if their sets of possible removed positions are disjoint. Nonconsecutiveness ensures that the two neighbors used in each replacement stay in place. Merely counting a single vertex once for each possible replacement would give an invalid matching test.

\point{Order of a shortened block.}
For five odd components, write \( c = 2b + s \) and \( N = 2b + 9 \). With no separately occupied initial vertices, exactly \( 9 - s \) shortened odd blocks must be restored. Thus for \( s = 4, 5, 6 \) one needs five, four, three distinct exterior vertices, respectively. An odd path of order \( 2a + 1 \) uses an interval of \( 2a \) vertices before restoration. It suffices that one of its two ends be available. If two exterior vertices have already been assigned to an even path, the count falls by two only when the initial edge and its required continuation are actually supplied.

\point{An interior join.}
Here is a way of taking an initial path on four vertices from two different gaps. Suppose \( \kappa > w \ge 3 \) in the notation of Section~\ref{sec:allow}, with \( \kappa = u \). Fix a strictly interior vertex \( v \) in one gap. Orient the cycle and take the first interior vertex of each of the other \( w - 1 \) exceptional gaps as a possible neighbor of \( v \). None of these pairs is incident to \( J \). None is inside \( I \setminus J \), and none is an anchor incidence. Consequently if the remaining missing-pair allowance in the reverse orientation is less than \( w - 1 \), at least one of these joins is present. Both ends have a cycle edge to another interior vertex of their respective gaps. These two edges and the join form a representative \( P_4 \). A third gap supplies a disjoint edge. For two even groups this gives prefixes saving three hubs, as required if \( p = b - 1 \). The entrance choices must still be checked. The missing incidences of any one end must be paid in full in the orientation which counts them, even when the mean of the two inequalities is used for the total.

\point{Nine units of excess.}
With six odd paths of order at least five and at least two even paths of order at least four, \( c = 2b + 7 \) and \( p = b - 1 \), we have \( \kappa = 9 \). Take a longest cycle and a maximum contact row as in Appendix~\ref{app:shortsmall}. The two-cut test of Section~\ref{sec:full} shows that a second exterior vertex meeting \( I \) or \( J \) has at most ten contacts. To see the allocation directly, a contact in \( I \) forbids every vertex of \( A^{++} \). Hence an anchor that is also contacted has an exceptional gap before it. The reverse assertion holds for \( J \). A row meeting just one of these sets has at most \( 1 + w + ( 9 - w ) \) contacts. If the two contacts are different, there is at most one in each set. A contacted anchor must now have exceptional gaps on both sides. There are at most \( w - 1 \) such anchors, since \( p \ge 13 > w \), so the count is at most \( 2 + ( w - 1 ) + ( 9 - w ) \). A single contact in both sets is counted just once.

When \( w = 1 \) the long gap has ten interior vertices, of which eight lie strictly between the two ends of the interior interval. Both prefixes fit there. When \( w = 2 \), the longer gap has length at least seven. Its strictly interior interval contains a \( P_4 \), and the other gap supplies an edge. These placements keep all regular middles available. In checking a one- or two-slot family one must also retain unused ends of exceptional gaps in the lists. An estimate using only regular middles and outside vertices for large families cannot be substituted for this test.

%% file: finite.tex
\section{The transition and the longest possible cycle}\label{sec:finiteinputs}
We prove the following finite-interval assertion in this appendix and Appendices~\ref{app:pack} and~\ref{app:extract}. We first exclude the longest cycle for which opening at a single edge does not supply the forest. The shorter cycles will give a cut with enough common neighbors to complete all the paths.

\begin{proposition}\label{prop:finite}
Suppose \( F_0 \) has \( q \ge 7 \) odd paths, all of order at least five, and at least one even path, every even order being at least four. Let \( N = |V( F_0 )| \), \( b = \nu( F_0 ) - 2 \) and \( \eta = \ind_{\{\text{one even path}\}} \). Then \( S_{F_0}( n ) \) colors force \( F_0 \) for \( N \le n \le \lceil n_*\rceil \).
\end{proposition}

\subsection{The palette at integer host orders}
In the notation of Section~\ref{sec:nopair}, we have \( q = Q \). Group the even paths into \( r = 2 - \eta \) nonempty even paths, retaining \( \eta = 1 \) for a sole even path and \( 0 \) otherwise. Cutting the groups restores the originals. Put
\[
 \begin{gathered}
 m = q + 2, \quad b = \nu( F_0 ) - 2 \ge 2q + 2( 1 - \eta ), \quad
 N = 2b + q + 4, \quad K = N - 2 = 2b + m, \\
 D = n_* - K = b/2 + m - 1/2 + \big( \tbinom m2 - \eta\big )/b .
 \end{gathered}
\]
On \( N \le n \le \lceil n_*\rceil \) the forcing count is
\begin{equation}\label{eq:realex}
 S = \tbinom K2 + 2 + b( n - n_* )_+ = B_b( n ) + 2 + \eta + b( n_* - n )_+ .
\end{equation}
Both positive parts are zero at an integral crossing. We argue by contradiction, after merging any surplus colors. Use the representative \( R \) of Section~\ref{sec:tools}. A part containing a longest internal cycle is called the main part. By the opening argument there, the length of this cycle is at most \( K \). The linear palette gives \( S > 2( n - 1 ) \), so such a cycle exists.

Among longest internal cycles choose one maximizing an exterior vertex's number \( p \) of internal contacts. All contact numbers below use internal edges only. At a cut the crossing deficit and exterior count use the whole of \( R \), including its representatives between parts.

\subsection{The two positions that must remain free}\label{sec:exactgate}
Suppose the circumference is \( c = K \). We will use both ends of a shortened block, and then the positions of two separate attachments. Write \( W = n - c \), so \( 2 \le W \le \lceil D\rceil \), and \( \mu = \binom c2 - e( R[ C ] ) \).

Lemma~\ref{lem:exact} applies since \( b \ge 14 \) and \( m \le b + 2 \). Its proof excludes the case of at most \( W \) off-cycle representatives, and otherwise shows that all the exterior vertices are independent, belong to the main part and have spokes to the cycle.

Take a maximum row \( x \) with \( p \ge 2 \) contacts. Lemma~\ref{lem:exact} gives \( p \le b + 1 - r \le b \). Select any second outsider \( y \). The color of \( xy \) must occur on \( C \), since otherwise a spoke of \( x \) avoiding it gives a two-vertex tail. Open the cycle there. For \emph{both} \( x \) and \( y \), for every ordering of the block lengths and every block of order \( L \) preceded by total order \( u \), positions \( u + 1, u + L - 2 \) are forbidden. A contact at either position restores a block shortened by two using the two outsiders and \( xy \).

In addition, two distinct outside rows cannot meet cycle positions separated in the directed order by any of
\[
 L - 3, \qquad \textstyle\sum_{i \in T}L_i - 1, \qquad
 1 + \textstyle\sum_{i \in T}L_i, \qquad
 \textstyle\sum_{i \in T}L_i - 3.
\]
For the first use the two ends of one block shortened by two. For the second, \( T \) is nonempty and proper. Shorten one member and one nonmember by one and use their first positions, putting the shortened member first in \( T \) and the shortened nonmember immediately after \( T \). For the third reserve two nonmembers, shorten each by one and use the last position of the first and the first of the second with \( T \) between. For the fourth, \( |T| \ge 2 \), shorten its first and last members by one and use the two outer ends of this sequence. In all four tests the rest fits on the cycle and the two attachments are representative. These tests use no color of \( xy \).

We can apply Lemma~\ref{lem:chord} inside the main part. Its proof uses just the maximizing choice of cycle and witness. With \( \kappa = c - 2p \ge m \ge 9 \),
\[
 \binom p2 + p\kappa - ( \kappa + 1 )^2/8 \le \mu, \qquad
 \mu + 2 + b( W - D )_+ \le e( C, X ) \le pW .
\]
At \( p \le ( c + 1 )/4 \) also \( \mu \ge p( c/2 - 1 ) - 1 \). For \( p > c/4 \) the first lower bound equals
\[
 c( c - 2 )/8 + \kappa( c - 2\kappa )/4 - 1/8 .
\]
An upper count of slope at most \( b \) in \( W \) can be compared at \( D \), because the forcing count gains \( b( W - D )_+ \) at the ceiling.

\subsection{Few contacts and the rounding at the first linear host}
 The inequality \( D \le ( c - 2 )/2 \) holds except at \( ( q, b ) = ( 7, 14 ), ( 8, 16 ) \). Indeed \( 2( ( c - 2 )/2 - D ) = b - q - 3 - ( m( m - 1 ) - 2\eta )/b \), increasing in \( b \), and at \( b = 2q, \eta = 1 \) it is \( ( q - 9 )/2 \). The next integer at \( q = 7, 8 \) suffices even for \( \eta = 0 \). Thus \( 2 \le p \le c/4 \) is excluded by the small-contact floor except at these endpoints. For \( q = 8, b = 16 \), \( c = 42, D = 20.25 \). At \( W = 21 \) the increment is 12, exceeding \( p \le 10 \). At \( W \le 20 \) no increment is needed.

For \( q = 7, b = 14 \), \( c = 37, D = 18, \ p \le 9 \). In the notation \( I = A^+, J = A^-, u = |I \setminus J| \) of Lemma~\ref{lem:chord}, \( u \ge 1 \). For \( u \ge 2 \) the exceptional successors have total degree at most \( 18u + 1 \) by pairwise sums at most 37. The other successors have degree at most \( p \). Counting as in that lemma gives \( \mu \ge \binom p2 + p( 37 - 2p ) - u( 18 - p ) + \binom u2 - 1 \ge 18p - 1 \),
the minimum being at \( u = p \). For \( u = 1 \), \( \mu \ge \binom p2 + ( p - 1 )( 37 - 2p ) \ge 18p - 1 \) for \( 3 \le p \le 9 \), by concavity. At \( p = 2 \) this yields 34. Equality requires \( W = 18, \ \mu = 34 \) and every exterior degree two. Every exterior row must have a two-gap, by the preceding \( u \ge 2 \) result. Each displaced middle misses at least 34 pairs, so they must have the same middle. Thus two rows see positions at distance two, forbidden by the \( P_5 \).

\subsection{Counting contacts on translates}
Suppose \( 2q \le b \le 3( q + 2 ) \). Now \( p > c/4 \). The missing-pair bound gives \( W > ( c - 2 )/4 \) from \( p < c/2 \), hence \( W \ge 7 \). If \( P_5 \) occurs, distances \( 2, 4, 6 \) are forbidden between different rows. In any translate of \( 0, 2, 4, 6 \), either there is only one occupied position or all contacts come from one row. This gives at most \( W \) contacts per translate and \( e( C, X ) \le cW/4 \). This contradicts the missing-pair bound when \( D \le ( c - 2 )/2 \). At \( ( 8, 16 ) \), use the increment 12 if \( W = 21 \), greater than \( c/4 \). At \( ( 7, 14 ) \), \( 9 \le \kappa \le 17 \) gives \( \kappa( c - 2\kappa ) \ge 51 \), more than enough for \( D = 18 \).

Without a \( P_5 \), \( b \ge 3q \) and there is a \( P_7 \), since \( 4q > 3( q + 2 ) \). This forbids \( 4, 6, 8 \). If an even group has order \( E = 4, 6, 8 \), use the four positions \( 0, 1, E, E + 1 \). All their positive differences are forbidden by the \( P_7 \), the \( E \)-block and the adjacent-position test. For \( E = 10 \) use \( 0, 1, 7, 8 \), since \( 10 - 3 = 7 \). The same four-position bound follows.

Otherwise the even groups cost at least six matching units. Hence \( b \ge 3q + 4 \) and at most two odd orders exceed seven, giving at least five copies of \( P_7 \). In a window of 35 consecutive positions all positive differences congruent to \( 1, 4, 6 \) modulo seven are forbidden for different rows. Use \( 7i + 1, 7i - 3, 7i - 1 \) as above, with \( i \le 5 \). A set avoiding these differences occupies at most three nonconsecutive residues modulo seven. If three, one cyclic gap is three. For that ordered pair of residues all positions of the first must precede all positions of the second, since the opposite difference is four modulo seven. Together they contribute at most six positions, as the union of those two residues alternates. The third contributes at most five. To count actual incidences, keep all positions with at least two contacts and a largest single residue class of positions with just one contact. The retained positions avoid the forbidden differences. They number at most 11, and \( W \ge 7 \) shows the original window has at most \( 11W \) contacts. Thus \( e( C, X ) \le 11cW/35 \), whose slope is at most \( b \). The required \( 11D/35 \le ( c - 2 )/8 \) follows by multiplying by \( 280b \). The difference is \( 26b^2 - 53bq - 132b - 44( q^2 + 3q + 2 - 2\eta ) \), increasing at \( b \ge 3q + 4 \) with initial value \( 31q^2 - 116q - 200 + 88\eta > 0 \).

\subsection{Junctions of consecutive odd blocks}
It remains to exclude \( p > c/4 \) when \( b > 3( q + 2 ) \). The argument here works for \( b \ge 3q \). Put \( t = b - p \) and \( T = ( q - 1 )/3 \). The excess allowed by the missing-pair test at \( D \) is
\[
 U( t ) = \binom m2 + ( m + 1 )^2/8 - 2 - \eta + ( 3m/2 - b - D )t + 2t^2.
\]
Necessarily \( U( t ) \ge 0 \). It is negative at \( t = b - c/4 \) by \( D \le ( c - 2 )/2 \) and the large-contact floor. At \( T \) it is largest at \( \eta = 0, b = 3q \), where
\[
 -U( T ) = ( 39q^3 - 254q^2 + 7q - 8 )/( 72q ) > 0 .
\]
Convexity gives \( t < T \).

For each other outsider \( y \) use the common opening for \( xy \), placing all odd blocks first. For an odd order \( L = 2a + 1 \) the allowed interior \( u + 2, \ldots, u + L - 3 \) holds at most \( a - 1 \) contacts of \( x \). Equality forces both extremes, by uniqueness of the maximum independent set of this odd interval. At most \( t \) such interiors are deficient, since the summed interval and gap capacities are \( b + 1 - r \). At a junction between successive odd blocks, \( y \) cannot use \( u + L - 1 \) if the preceding interior is full for \( x \), by distance \( L - 3 \) from \( u + 2 \). Nor can \( y \) use \( u + L \) if the following interior is full, by that following block's corresponding distance. Thus at least \( q - 1 - 2t \) junctions are empty for \( y \). This proves
\[
 e( C, X ) \le p + ( W - 1 )( b - q + 1 + 2t ).
\]
The slope lies in \( [ 0, b ] \). The new excess at the crossing is \( U( t ) - ( D - 1 )( q - 1 - 3t ) \), a convex quadratic. At \( T \) it equals \( U( T ) < 0 \), and at zero its negative is at least \( ( 49q^3 - 94q^2 - 19q - 8 )/( 24q ) > 0 \), by putting \( b = 3q, \eta = 0 \). Indeed \( D \) increases with \( b \) here and the coefficient in \( \eta \) in this negative is \( 1 - ( q - 1 )/b > 0 \). This contradiction verifies the exact-cycle exclusion for both flags and all integer hosts in the stated interval.

%% file: packing.tex
\section{Packing on a fixed cut}\label{app:pack}
We give sufficient conditions on one cut of one full representative. The minimum crossing degree will pay for the small families of demands. The total number of missing edges will pay for the larger families. When \( b < 3q \), the number of slots that can require two neighbors is smaller than \( 2q \). Keeping that restriction reduces the bound needed in the next appendix.

\subsection{Two simultaneous comparisons}\label{sec:packtest}
Use the parameters of Proposition~\ref{prop:finite}. Choose \( b \) hubs \( H \) and follow Section~\ref{sec:freepositions}. Write \( Y = V \setminus H, \ M_0 = |Y|, \ M = M_0 - 4, \ X = ( n_* - n )_+, \ Z = M + X, \ \lambda = b + q \). Denote the crossing degree minimum by \( F \), the exterior count by \( E = e( R[ Y ] ) \) and missing crossings by \( D_0 \). Write \( Z_* = n_* - b - 4, \ \ell = \min( 2q, b - q ) \), \( R_q = ( 4q + 2 )/3 \). In either construction of \eqref{eq:budgetrow}, \( M - \lambda = n - N \). Fixing an entrance takes no additional free row.

\begin{lemma}\label{lem:packtest}
A rainbow \( F_0 \) exists in the following cases. The first is \( E \le \max( 8q + 5, 5M_0/4 ) \). In the second case assume
\begin{equation}\label{eq:gates}
 E \le R_qF, \qquad E \le q( Z - \ell + 1 ) + 1.
\end{equation}
When \( \ell < 2q \), put \( A_j = \max( \lceil j/2\rceil, j - \ell ) \). For \( 2q \le j \le \lambda \) require either
\begin{equation}\label{eq:gatess}
 E \le A_j( Z - j + 1 ) + 1 + \eta, \qquad \text{or}\qquad
 A_j( M - j + 1 ) + bX > R_q( j + 3 ) - 2 - \eta .
\end{equation}
\end{lemma}

\noindent\emph{Proof of Lemma~\ref{lem:packtest}.}\enspace The forcing palette gives \( D_0 + bX \le E - 2 - \eta \), with any omitted hub edges an additional cost. Direct substitution gives
\[
 M \ge \lambda, \quad Z \ge 5.25q + 0.25, \quad
 Z \ge \lambda + 2q - 1, \quad M_0 \le Z + 4 \le 3B, \qquad B = b - ( 1 - \eta ) \ge 2q .
\]
For the last inequality use \( Z + 4 \le b + m + D + 1 \), first at \( b = 2q, \eta = 1 \) and \( b = 2q + 2, \eta = 0 \), then use the increasing difference. All row assignments below are made on the actual \( M \) rows. Adding \( bX \) is a way of checking incidence inequalities only.

\subsection{Protecting neighbors when the exterior count is small}

If \( E \le \max( 8q + 5, 5M_0/4 ) \), re-minimize \( E \) over all hub sets of order \( b \) in this fixed representative, using primes for the resulting quantities. This is the only unrestricted interchange. We retain the upper bound on \( E' \) and the forcing inequality. We no longer need \eqref{eq:gates}. Each exterior degree in \( R[ Y' ] \) is at most \( F' \), by interchange. Thus \( F' \ge 2 \) from \( E' \le M_0F'/2 \) and \( E' \ge M_0 - F' + 2 + \eta \).

Call a row good if it has at least three hub neighbors. The number \( \beta \) of others satisfies \( ( b - 2 )\beta \le D'_0 \), so \( \beta \le 4 \). At most one hub has degree at most six. Indeed \( 2( M_0 - 6 ) > D'_0 \). When using the \( 8q + 5 \) bound, \( M_0 = Z + 4 - X \ge 5.25q + 0.25 - 3/( 2q ) \) by \( bX \le 8q + 3 \). When using \( 5M_0/4 \), use \( M_0 \ge b + q + 4 \).

If \( F' = 2 \), equality forces \( \eta = 0, \ E' = M_0 \), a 2-regular exterior graph and all misses at the minimum hub. Leave its two neighbors untouched. Two disjoint representative edges remain, since after discarding the two neighbors there are at least \( M_0 - 4 \) edges and maximum degree two. If \( 3 \le F' \le 6 \), put aside three of the minimum hub's neighbors. The good vertices outside this set still induce at least
\[
 E' - ( 3 + \beta )F' \ge M_0 - 4F' + 2 + \eta + ( b - 3 - F' )\beta \ge 2 + \eta
\]
representative edges. In fact each bad row misses at least \( b - 3 \) of the other hubs. On this complete subhost merge all colors represented on an edge meeting the hubs into a single color. The indicated exterior representatives keep their distinct colors. The elementary rainbow \( P_4 \) and two-edge tests on at least five vertices now supply a \( P_4 \) if \( \eta = 1 \), or two disjoint differently colored edges if \( \eta = 0 \). At most one crossing representative is lost. At least two of the three protected incidences survive. For completeness two colors force a pair of disjoint edges of different colors by comparison through a disjoint edge. For the other test, a rainbow three-star yields a rainbow four-vertex path using a leaf-to-leaf edge in a suitable direction, or gives a rainbow triangle. A rainbow triangle forces a four-vertex path unless each spoke from each outsider matches its opposite triangle edge, in which case two outsiders and two triangle vertices give such a path. Otherwise every vertex sees at most two colors. The vertex palettes intersect pairwise, so they have a common color or three of them force a rainbow triangle. With one common color and at least two more colors, edges of two noncommon colors are disjoint and joined by the common color.

If \( F' \ge 7 \), use the same construction on the good vertices if they induce at least \( 2 + \eta \) representatives. Otherwise some bad row has at least four representative neighbors in the good set, because \( 1 + \eta + 3\beta + \binom\beta2 < 2 + \eta + ( b - 2 )\beta \). For a \( P_4 \), name two of them \( u_1, u_2 \) so that \( u_1u_2 \) has color different from the representative \( u_2v \) to the bad row \( v \). At least one of the other two, \( w \), has \( vw \) distinct from that first color. Use \( u_1u_2vw \). For two edges, use a host edge on two further good vertices and one of the four spokes of different color. These choices cost at most one crossing ban.

The sole even path either ends at the \( P_4 \) or continues through a hub. Two even groups both continue from their own two vertices. Choose the entrance hubs distinctly. Each attaching end has at least two available choices after the ban. If the seed was chosen on the host, up to three unused exterior representatives can also be lost, or two for the two edges. We use no such edges after this step. Each free hub degree is at least two and the new crossing deficit \( D' \) satisfies
\[
 D' + bX \le E' - 1 - \eta < \min\{2( Z - 3 ), \, Z + 2( b - r_* - 2 )\},
 \quad r_* = \text{number of prescribed entrances}.
\]
For \( 8q + 5 \) use \( Z \ge 5.25q + 0.25 \) and \( b \ge 2q + 2( 1 - \eta ) \). Here \( r_* \le 2 - \eta \), and \( r_* = 0 \) if \( b = 2q \), since the only even path is then a four-vertex path. For \( 5M_0/4 \) use \( M_0 \le Z + 4 \) and \( Z \le 3B - 4 \). The latter follows as for the bound on \( M_0 \).

Pairs of hubs with at most one common free neighbor form a star, if there is any such pair. Two disjoint pairs cost \( 2( M - 1 ) \) misses. A triangle costs at least \( 2M - 3 \), since each row with \( j \) of the three neighbors misses \( 3 - j \ge 2 - \binom j2 \) and the three codegrees sum to at most three. Both contradict \( D' < 2( M - 3 ) \). Place the center at an odd terminal unless already fixed at an even entrance. It has at most one free pair demand. If needed it has a nonprescribed partner with a common row. Otherwise its \( d \ge 2 \) neighbors avoid at least \( b - r_* - 1 \) other hubs, forcing \( D' \ge M - d + ( b - r_* - 1 )d \), excluded above. Assign the center first and use the partner in its own path. A nonfixed center can be put on any odd path. If already fixed, its even path either has no remaining pair or has an available second hub position. Thus all singleton demands have at least two choices and at most one pair demand has fewer than two, with that one nonempty. For \( 3 \le j \le \lambda \), Hall failure costs at least \( \lceil j/2\rceil( M - j + 1 ) \) misses. After adding \( bX \), this is at least \( 2( Z - 3 ) \) by the endpoints \( 3, 4, \lambda \), using \( Z \ge \lambda + 3 \). This finishes the low-count case.

\subsection{Initial paths in the representative}

Now \( E > \max( 8q + 5, 5M_0/4 ) \). Thus \( F \ge 7 \). Keep the original cut. Choose the \( r \) hubs of smallest deficit. Every chosen deficit is at most \( D_0/B < ( M - \ell + 1 )/2 \). For each chosen hub there are at most \( \beta = D_0/B \) rows outside its neighborhood. Here \( D_0 < q( M - \ell + 1 ) \) follows by subtracting \( bX \) in \eqref{eq:gates}.

For a sole even path there is an exterior representative \( P_4 \) ending in that hub's neighborhood. Otherwise deleting edges between two nonneighbors leaves at most \( M_0 \) edges. Indeed every nontrivial component has a neighbor of the chosen hub. Root there. A path of order four starting at the root is forbidden, so on deleting the root each remaining branch is a singleton, a star attached only at its center, or an edge attached at both ends. Two triangles at the root would give a four-vertex path starting at a nonroot neighbor of the hub, since every retained edge has an endpoint in its neighborhood. Hence each component has at most one cycle. For two even groups let each of the two edge families consist of all exterior representatives incident with its chosen hub's neighborhood. If both have more than \( M_0 \) edges the first has two disjoint edges and the second cannot meet both with every edge, as at most four edges can do this. In either case failure implies \( E \le M_0 + E^2/( 2B^2 ) \).

This last estimate is impossible. The convex function \( M_0/E + E/( 2B^2 ) \) is less than one at both endpoints \( 5M_0/4, \ q( Z - \ell + 1 ) + 1 \). At the first it is at most \( 4/5 + 15/( 8B ) < 1 \). At the second, the summands are at most \( ( 4q + 4 )/( q( 2q + 1 ) ) \) and \( 5/8 \) respectively, using \( Z - \ell + 1 \ge 2q + 1, \ Z + 4 \le 3B, \ q/B \le 1/2 \). Their sum is less than one. All seeds in this case are representative. Fix the designated entrances when needed. These prescribed first hubs remain distinct. Four rows are now removed. The free crossing degree is at least \( f \ge F - 4 \), with actual crossing deficit \( D' \le D_0 \).

\subsection{Choosing terminal pairs and middle vertices simultaneously}\label{sec:centralrows}

Here is a direct Tutte argument for the actual lists. Denote the deficit of a hub \( h \) on the \( M \) free rows by \( d_h \). Choose as terminals the \( 2q \) largest deficits after excluding prescribed entrances. There are enough labels, since the odd paths alone use at least \( 2q \) hubs. Distribute the remaining labels to the interior positions of the odd paths and the even continuations, keeping the fixed first hubs. Every nonterminal has \( d_h < ( M - \ell + 1 )/2 \), by the entrance bound and \( D' < q( M - \ell + 1 ) \). An odd path using at least three hubs has two \emph{stubs}, one for each terminal incidence with an interior label. These are distinct demands even for a single interior hub. Every stub label has deficit no larger than any terminal. There are at most \( 2q \) stubs. At least \( d_* = 2q - \ell \) of the odd paths have order five, since \( b \ge \sum_i a_i \). Hence there are at most \( 2q - 2d_* \) stubs.

For the argument with actual row lists we need
\[
 D' < q( M - \ell + 1 ), \qquad
 D' < M + ( 2q - 2 )r_0, \qquad
 r_0 = \min\{f, \lfloor( M - \ell + 1 )/2\rfloor\}.
\]
At the floor cap, \( M + ( 2q - 2 )r_0 \ge q( M - \ell + 1 ) + \ell - q \), so the second follows from the first. Otherwise it follows from \( D' + bX \le R_qF - 2 - \eta \), since \( Z + ( 2q - 2 )( F - 4 ) > R_qF - 2 \) at \( F = 7 \) and the left side grows faster. No fictitious row is used.

We use a graph that records the capacity of a row. Introduce two vertices \( A_y, B_y \) per free row \( y \) and join them together. A terminal sees both vertices of each row it contacts. A stub sees only \( B_y \) of a row it contacts. The terminal and stub vertices have no other edges. A perfect matching uses each employed row exactly once for either two terminals or a terminal and one stub. The unused rows match internally. Thus the matching fixes exactly as many terminal pairs as there are five-vertex odd paths. The two terminals assigned to the stubs of any longer odd path take its two ends. The paired terminals can be assigned arbitrarily to the five-vertex paths. This produces the correct lengths and disjoint labels.

Suppose the condition of Tutte's theorem \cite{Tutte} fails. Delete \( s \) terminal or stub vertices, both vertices of \( L \) rows and a single vertex of some other rows. Write \( u \) for the number of remaining terminals, \( t \) for the number of remaining components containing a terminal and \( h \) for the number of remaining stubs in components without a terminal. Let \( l \) count singly deleted rows seeing a remaining terminal. Any odd component counted neither by \( t \) nor by \( h \) is an isolated half-row, paid by a single deletion outside these \( l \) rows. The original graph has even order. Thus
\[
 t + h \ge s + 2L + l + 2.
\]
In particular \( u > 0 \). Put \( a = t - 1 \), so \( 0 \le a \le u - 1 \). The row sets of different terminal components are disjoint outside the \( L \) doubly deleted rows. Each has size at least \( ( r_0 - L )_+ \).

If \( h = 0 \), then \( a \ge 1, \ 2L \le a - 1, \ u - t \ge 2( q - a + L ) \). Choose one terminal per component. Their deficits total at least \( a( M - L ) \). Every further terminal misses at least \( a( r_0 - L )_+ \) rows in the other components. For \( a \ge q \), the first bound alone contradicts \( D' < q( M - \ell + 1 ) \), since \( L \le q - 1 \). For \( 1 \le a < q \), the total is at least
\[
 a( M - L ) + 2a( q - a + L )( r_0 - L )_+ \ge M + ( 2q - 2 )r_0 .
\]
At \( r_0 = L \) the difference is \( ( a - 1 )M - ( a + 2q - 2 )L \ge 0 \). Above \( L \) use \( a( q - a ) \ge q - 1 \), and below \( L \) the inequality only improves.

If \( h > 0 \), choose one of these separated stubs with label deficit \( v \), where \( v < ( M - \ell + 1 )/2 \). The union of remaining terminal rows outside the \( L \) rows has at most \( v + l \) members. Every intact row common to these terminals and the stub would have put the stub in a terminal component. Thus it is their \emph{common} rows with this one stub that matter. Hence
\[
 ( a + 1 )( r_0 - L )_+ \le v + l, \qquad
 2L + l \le u + a - 1 - 2d_* .
\]
The last inequality uses \( s \ge 2q - u, \ h \le 2q - 2d_* \). Summing one terminal per component and then the rest, and charging each of the \( 2q - u \) removed terminals at least \( v \), gives
\[
 \begin{aligned} D' & \ge u( M - L ) - ( u - a )( v + l ) + ( 2q - u )v\\
 & \ge u( M - u + 1 ) + a( a - 1 ) + ( u - 2a )L + ( 2q - 2u + a )v + 2d_*( u - a ) .\end{aligned}
\]
The first inequality uses a missing count of at least \( ( a + 1 )( M - L ) - ( v + l ) \) for the chosen representatives and at least \( M - L - ( v + l ) \) for every other surviving terminal, even when this latter bound is negative. Here \( a( a - 1 ) + ( u - 2a )L \ge 0 \). If \( u < 2a \), substitute \( L \le ( u + a - 1 )/2 \), obtaining \( u( u - a - 1 )/2 \). Put \( G = M - \ell + 1 \ge 2q + 1 \). For \( u \ge q \) and \( 2q - 2u + a \ge 0 \), one has \( u( M - u + 1 ) \ge qG \) since \( G \ge u, \ell \ge q \). If the coefficient is negative, use \( v \le G/2 \). The result is at least \( qG + u( \ell - u ) + aG/2 + 2d_*( u - a ) \ge qG \), since \( \ell - u \ge - d_* \) and \( G/2 \ge d_* \). For \( u < q \) one has \( u - 1 \ge d_* \) by the displayed bound on \( 2L + l \). Also \( r_0 - v \le u - 1 \). This holds trivially for \( r_0 \le u - 1 \). Otherwise \( r_0 \ge u \) and \( r_0 - v \le u + a - 1 + ( a - 1 )L - ar_0 \le u - 1 \), using \( L \le u - 1 \). Substitute \( M \ge 2r_0 + \ell - 1 \) to obtain
\[
 D' - M - ( 2q - 2 )r_0 \ge
 ( u - 1 )( \ell - u - 1 ) - 2( q - u )( r_0 - v ) \ge 0 .
\]
For the last inequality use \( \ell - u - 1 - 2( q - u ) = u - 1 - d_* \ge 0 \). Both cases contradict the assumed deficit inequalities. Tutte's theorem therefore gives the simultaneous assignment.

\subsection{Assigning rows to all slots}

Release the provisional middle rows, keeping the pair identities. Every other list is a singleton demand with at least \( F - 4 \) choices or an interior link with at least \( \ell \) choices, since its two deficits sum to less than \( M - \ell + 1 \). Prescribed first hubs on even paths were excluded from the terminals and satisfy the same interior bound. An odd block using \( a \) hubs needs \( a - 1 \) two-hub slots. The even continuations need at most one such slot per remaining hub. There are therefore at most \( b - q \) two-hub slots. Each adjacency in the slot graph includes one, since there is no triple. Thus \( j > \ell \) and \( \ell < 2q \) forces a singleton and the matching number on any such family is at most \( \ell \).

Put \( x = \min( F - 4, 2q ) \). Families of size at most \( x \) satisfy Hall by the simultaneous assignment, the presence of a singleton or the long interior list just described. A failure at \( j > x \) would force \( D' + bX \ge \lceil j/2\rceil( Z - j + 1 ) \) by the slot charge \eqref{eq:rowcharge}. For \( x < j \le 2q \), use \( j/2 \) and concavity at \( j = x + 1, 2q \). Here \( 3 \le x = F - 4 \le 2q - 1 \). The difference
\[
 ( x + 1 )( Z - x )/2 - R_q( x + 4 ) + 2
\]
is concave in \( x \). At its endpoints the lower bounds are \( 7( q - 7 )/6 \) and \( 7q( q - 7 )/12 \). Equality at \( q = 7 \) is harmless. For \( \eta = 1 \) we have the extra unit in the palette, and for \( \eta = 0 \) the minimal budget is \( 2q + 2 \), giving strict slack in \( Z \). The endpoint \( j = 2q \) is the same comparison at \( x = 2q - 1 \), or easier.

For \( j \ge 2q, \ \ell = 2q \), the endpoint comparison \( j/2\, ( Z - j + 1 ) \ge q( Z - 2q + 1 ) \) suffices. For \( \ell < 2q \), there is a singleton in every such family. Failure implies \( F \le j + 3 \). Lemma~\ref{lem:hall} gives at least \( A_j( M - j + 1 ) \) actual misses. Since \( A_j \le b \), adding \( bX \) gives at least \( A_j( Z - j + 1 ) \). Either inequality of \eqref{eq:gatess} contradicts the failure. Hall now assigns the rows in all the paths, with the pair identities unchanged. Cutting the grouped even paths gives \( F_0 \).
\hfill\( \square \)

%% file: extraction.tex
\section{Obtaining the cut from a shorter cycle}\label{app:extract}
We finish the proof of Proposition~\ref{prop:finite} for \( c < K \). The main issue is to meet both requirements of Lemma~\ref{lem:packtest} on one cut. We first locate a vertex with many neighbors on a longest cycle. Then we minimize the exterior count over sets avoiding the successors of its neighbors. This restriction keeps the missing pairs counted on the cycle available for the degree estimate.

Keep \( X = ( n_* - n )_+ \) as in Appendix~\ref{app:pack}. Use \( \mathcal W \) for the exterior of \( C \) and put
\[
 \begin{gathered} d = K - c, \quad W = |\mathcal W|, \quad W_* = D + d, \\
 \Delta = \tbinom K2 - \tbinom c2 = d( 2c + d - 1 )/2, \quad
 h = ( d + 1 )/2, \quad P = c/4 .\end{gathered}
\]

\subsection{The cycle interval and the number of contacts}\label{sec:extractcontact}

The tight partition has at most \( n - 1 \) crossing representatives. The internal graph has a cycle, and its circumference is \( c > 3b/2 - 2 \) by the cycle bound \( c \ge 2( S - n + 1 )/( n - 1 ) \) and the linear palette. In the main part, a path entirely outside \( C \) starting at a contacted vertex has at most \( d + 1 \) vertices. A longer one extends the open cycle to \( P_N \). An internal path of order \( d + 2 \) in another part also suffices. Join its endpoint to the open cycle by a crossing edge, whose color does not occur on any internal representative. If the nonmain parts have orders \( z_i \), each is \( P_{d + 2} \)-free in its internal representative. By Erd\H{o}s--Gallai \cite{EG}, it contributes at most \( dz_i/2 \) edges. With \( j \) such parts the contracted forest contributes at most \( j \) edges, including edges to the main part. Thus with \( z = \sum_i z_i \) the total is at most \( dz/2 + j \le ( h + 1/2 )z \). In any main exterior component of order \( v \), a path from a contacted root can reach and traverse any cycle. Its circumference is at most \( d + 1 \), so it costs at most \( h( v - 1 ) \) by the cycle bound. The same bound applies to each side of a bridge if both sides have a contacted root.

In fact \( c \ge 2b + 2 \). Otherwise \( d \ge q + 1 \), and \( d < b + 4 \). Let the maximal 2-connected block containing \( C \) have order \( v \). A branch attached to the block by one vertex has circumference at most \( d + 2 \) including its attachment. Otherwise, starting at that vertex, reach a cycle of order at least \( d + 3 \) and traverse it to obtain at least \( d + 2 \) new vertices. In the other direction reach \( C \) through the block and traverse it. This gives \( P_N \). Thus all edges off the block cost at most \( ( d + 2 )( n - v )/2 \). If \( v > c \), Kopylov's theorem \cite{Kop,Luo} applies to the 2-connected block with forbidden circumference \( c + 1 \le v \), at parameters \( 2, \lfloor c/2\rfloor \). The two caps \( \binom{c + 1 - i}2 + i( v - c - 1 + i ) \) are at most \( \binom c2 + 2( v - c ) \) and \( B_{\lfloor c/2\rfloor}( v ) + 1 \). For \( v = c \) take the first. The second, when applicable, gives at most \( B_b( n ) + 1 \) in total. The first fails since
\[
 2c - 3 > ( 1 + 2/d )( D + 1 ), \qquad
 \Delta > ( d + 2 )( D + 1 + d )/2 .
\]
Indeed \( D + 1 \le 9b/8 + 13/4, \ d \ge 8, \ b \ge 14 \). This application of Kopylov uses the internal block only.

Hence \( c = 2b + s, \ s = q + 2 - d, \ 1 \le d \le q \). If two attached vertices are joined by a path of \( i \) edges outside \( C \), their different contacts have cyclic distance at least \( i + 2 \). Counting in windows of three and four consecutive positions gives degree sums at most \( 2c/3 \) for adjacent vertices and \( c/2 \) if \( i \ge 2 \). Each window holds at most two incidences, since contacts of different rows in the window would have to coincide. Thus each component has at most two rows with more than \( P \) contacts. If there are two, their edge is a bridge.

Write \( e_{\rm out} \) for the number of representatives not inside the cycle vertex set and \( \mu \) for the missing pairs inside it. For \( p \ge 1 \) one has \( e_{\rm out} \le ( p + h )W \). For \( d = 1 \) replace \( h \) here by \( 1/2 \). Indeed an active component is either a singleton, an edge, or a star attached only at its center. With \( p = 0 \) use the bound for \( p = 1 \). Always
\[
 e_{\rm out} \ge \Delta + \mu + 2 + b( n - n_* )_+ .
\]
For \( p > P \), charge \( h \) edges to each light row with at most \( P \) contacts, leaving an isolated heavy root or two heavy roots with their bridge in the counting. Thus \( e_{\rm out} \le \max( P + h, p + 1/2 )W \). When \( p > P + h \) and \( p > c/3 \), the bridge is paid by the integer degree sum, so \( e_{\rm out} \le pW \).

We claim that
\begin{equation}\label{eq:gate1}
 p > P + h, \qquad p > c/3 + 1\quad\text{if }d \ge 2\text{ or }b \ge 3q.
\end{equation}
The coefficient tests below are given explicitly in \path{certificates/check_signs.py}. Put \( W^+ = b/2 + 5q/4 + 9/4 + d \ge W_* \) and \( L( y ) = \binom y2 + y( c - 2y ) - ( c - 2y + 1 )^2/8 \). All upper slopes in these lower-contact tests are at most \( b \), so use the real crossing and then enlarge \( W_* \) to \( W^+ \).

\begin{itemize}
\item For \( p \le 1 \) the difference \( \Delta + 2 - ( 1 + h )W^+ \) is positive, with \( h = 1/2 \) here at \( d = 1 \). For \( 2 \le p \le P \) the other endpoint to check, using \eqref{eq:chord2}, is \( \Delta + 1 - P( W^+ -c/2 + 1 ) - hW^+ > 0 \), with the same adjustment. Both are concave in \( d \) on \( [ 2, q ] \), and positive at \( 1, 2, q \) by expansion in \( q - 7, b - 2q \).
\item For \( P < p \le P + h \) use the concave \( L( p ) \) from \eqref{eq:chord1}, since \( c - 2p \ge 6 \). The difference against the maximum of the two upper lines is concave. At \( P \) the preceding endpoint suffices, using \( p + 1/2 \) throughout if \( d = 1 \). At \( P + h \) use \( \Delta + 2 + L( P + h ) - ( P + h + 1/2 )W^+ > 0 \).
\item Continue if \( d \ge 2 \) or \( b \ge 3q \). At \( c/3 \) use \( \Delta + 2 + L( c/3 ) - ( c/3 + 1/2 )W^+ > 0 \). At \( c/3 + 1 \) use \( \Delta + 2 + L( c/3 + 1 ) - ( c/3 + 1 )W^+ > 0 \), using the integral bridge bound on the interval above \( c/3 \). These are again concave in \( d \) on \( [ 2, q ] \). In the last two tests for \( d = 1 \), expand in \( b - 3q \) instead of \( b - 2q \). Only nonempty intervals need be considered.

\end{itemize}

For \( d \le 2, \ b < 3q \), there is a \( P_5 \) in the target. At most one nontrivial main exterior component has a heavy row. Otherwise choose a two-vertex tail at a heavy row in each of two components. If the tails end at \( x_1, x_2 \), with other ends \( y_1, y_2 \), a common anchor \( a \) supplies
\[
 y_1x_1a x_2y_2 .
\]
The four exterior vertices are distinct because the tails belong to different components. This representative \( P_5 \) consumes just one cycle vertex. The path \( C - a \) has \( c - 1 \ge N - 5 \) vertices and can be cut into all the other components. Adjacent positions make a path on \( c + 4 \ge N \) vertices. Without either, the two contact sets are disjoint with nonconsecutive union, contradicting both sizes greater than \( c/4 \). Thus at \( d = 1 \) in this range \( e_{\rm out} \le pW + 1 \), with just one extra edge in total. Indeed only an edge with both ends active can cost more than \( 2p \) for its two vertices, and both ends must then have degree \( p \) into \( C \).

\subsection{The pairs left after counting successors}\label{sec:allow}

Choose \( x \) and its \( p \) anchors \( A \) as in Appendix~\ref{sec:finiteinputs}, and put
\[
 \begin{gathered} t = b - p, \quad u = c - 2p = s + 2t, \quad L_0 = s + t, \\
 I = A^+, \quad J = A^-, \quad w = |I \setminus J|, \quad
 \Psi = pW - e_{\rm out}.\end{gathered}
\]
Thus \( \Psi \ge 0 \) except that \( \Psi \ge - 1 \) suffices when \( d = 1, b < 3q \). Let \( \chi_w = w( u + 1 - w )/2 \) except that \( \chi_1 = u \). As in Lemma~\ref{lem:chord}, the missing-pair count \( \binom p2 + pu - \chi_w \) is supported only on pairs incident with \( I \) and pairs inside \( J \setminus I \). In particular
\begin{equation}\label{eq:gate2}
 \Psi \le V = pW_* - \Delta - \tbinom p2 - pu + \chi_w - 2 + ( -t )_+ .
\end{equation}
The last term bounds \( p( n - n_* ) - b( n - n_* )_+ \) even when \( p > b \). Integer \( \Psi \) allows rounding \( V \) down.

For positive \( t \) one has
\begin{equation}\label{eq:gate3}
 t < .30s, \qquad t < .22s\ \ ( 2b \ge 5q ), \qquad t < .10s\ \ ( b \ge 8q ).
\end{equation}
Indeed with \( H = ( \binom m2 - \eta )/b \), the right side of \eqref{eq:gate2} is \( \binom s2 - \eta - 2 - ( 3b/2 + 2d + H )t + 3t^2/2 + \chi_w \).
Replace \( \chi_w \) by \( ( u + 1 )^2/8 + 1 \). The resulting expression is convex in \( t \). At \( t = b - P - h \) use the strict endpoint comparison of Section~\ref{sec:extractcontact}, which saves at least \( W_*/2 \) before adding one. At \( t = \alpha s \) for the three values of \( \alpha \), lower bound \( 3b/2 + H \) by \( 3q + ( q + 3 )/4, \ 15q/4 + ( q + 3 )/5, \ 12q \) respectively. Dropping \( -\eta \), the bound before adding one is below \( -2 \). This last assertion follows at \( d = 1, q \) by expansion in \( q - 7 \), and in between by convexity. In particular \( 3t \le q - 1 \) by integrality, also for \( q = 7, 8 \). Thus \( 0 < L_0 \le R_q \).

Minimize \( E = e( R - H ) \) among \( b \)-sets \( H \subseteq T = C \setminus I \). Write \( P_0 = T \setminus H \), of size \( L_0 \), and \( F \) for the minimum hub degree off \( H \). Define the actual charges
\[
 \Gamma = e( \mathcal W ) + e( \mathcal W, I ), \qquad
 \Omega = e( \mathcal W ) + e( \mathcal W_{\rm main}, I \cup J ) + e( \mathcal W \setminus \mathcal W_{\rm main}, C ).
\]
Here \( \mathcal W_{\rm main} \) consists of outsiders in the part of the cycle. This definition of \( \Omega \) charges every nonmain crossing into the cycle, even at a deep position. Interchange gives \( d( v, V \setminus H ) \le F \) for \( v \in P_0 \). Since \( I \) is independent,
\begin{equation}\label{eq:gate4}
 E \le L_0 F + \Gamma - e( P_0 ), \qquad
 e( P_0 ) \ge C_0 - V + \Psi, \qquad
 C_0 = \binom{L_0}2 - \binom{\min( w, L_0 )}2 .
\end{equation}
Indeed at most \( \binom{\min( w, L_0 )}2 \) missing pairs within \( P_0 \) were counted already in the missing-pair floor. No missing pair charged to a successor is counted again. This is why the minimization must use \( C \setminus I \).

\subsection{Paying for edges incident with the exterior}\label{sec:extractprices}

A row contacting a successor cannot contact another successor, nor any second successor in \( A^{ + + } \). For two different anchors, close the path in Lemma~\ref{lem:chord} through that row, first with both successor ends, then with the other successor removed. The latter exposes its successor. More explicitly, for anchors \( a, b' \) the path formed by cutting \( aa^+, b'( b' )^+ \) and joining through \( x \) has order \( c + 1 \) and ends \( a^+, ( b' )^+ \). A second exterior row adjacent to both ends closes a longer cycle. Deleting the latter end exposes \( ( b' )^{ + + } \) and still leaves a path of order \( c \), also impossible to close through that row. At one anchor use nonconsecutiveness. Reversing gives the predecessor assertion. Outside \( I \cup I^+ \) the positions form \( w \) intervals of total length \( u \). Therefore any row meeting either \( I \) or \( J \) has at most
\[
 P_1 = \min\{p, 1 + \lfloor( u + w )/2\rfloor\}
\]
contacts, with at most one in each of \( I, J \). Even \( u = w = 0 \) allows one such contact.

Use the following table to bound \( \Gamma \) by \( D_0 \) or \( \Psi \), and \( \Omega \) by \( \Psi \). The first two columns bound contributions from above and the last two from below. In a \( \Gamma \) comparison a flagged row means one meeting \( I \). In an \( \Omega \) comparison it means one meeting \( I \cup J \), and the \( D_0 \) column is then \emph{not used}. These are separate applications. Put \( a = \lfloor c/4\rfloor, \ a_1 = \min( a, P_1 ) \).

\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Unit & \( \Gamma \) & \( \Omega \) & \( \Psi \) & \( D_0 \)\\
\midrule
Nonmain vertex, in aggregate & \( h + 1/2 \) & \( h + 1/2 \) & \( p - h - 1/2 \) & \( b - 1 \)\\
Flagged root without an edge charge & 1 & 2 & \( p - P_1 \) & \( b - P_1 + 1 \)\\
Light row & \( h \) & \( h \) & \( p - a - h \) & \( b - a \)\\
Flagged light row & \( h + 1 \) & \( h + 2 \) & \( p - a_1 - h \) & \( b - a_1 + 1 \)\\
Pair of roots on a bridge, \( j = 0, 1, 2 \) flagged & \( 1 + j \) & \( 1 + 2j \) & \( 2p - B_j - 1 \) & \( 2b - B_j + j \)\\
\bottomrule
\end{tabular}
\end{center}

Here \( B_j = \min( \lfloor2c/3\rfloor, 2p - j( p - P_1 ) ) \). Unflagged roots with no edge charge have zero charge and nonnegative prices. The bound for a light row for \( d \ge 2 \) follows by charging at most \( h \) per row other than a heavy root, splitting at the bridge if there are two. For \( d = 1 \) instead charge each inactive leaf one, at prices \( p - 1, b \), and use the pair line for any two-active edge, including light ends. In the nonmain line at most \( z \) crossing representatives reach all the \( z \) nonmain vertices from the hubs. A row meeting \( I \) loses that contact when restricted to \( H \), which gives the extra unit in the last column.

Optionally for \( d \le 2, b < 3q \), put aside \emph{one} edge charge in total, denoted \( \epsilon = 1 \), using the disjoint-tail argument. Drop the pair line and charge each heavy row as a root. At \( d = 1 \) put aside the one possible two-active edge with a heavy end and use the light lines at price \( h = 1/2 \) on the remaining two-active edges. Keep inactive leaves as before. At \( d = 2 \) the one edge pays the possible heavy bridge. Other than this option take \( \epsilon = 0 \). All ratios below apply to the remainder after this possible payment. In particular the \( \Psi \) prices then sum to at most \( \Psi + \epsilon \).

\subsection{Selecting additional hubs inside gaps}\label{sec:compcut}

Write \( a_0 = ( -t )_+, \ v = \min( u, L_0 ) \) and \( \sigma = 2a_0 + v = s + t_+ \). When \( p \ge b \) use \( b \) anchors and charge at most \( a_0 M_0 - \binom{a_0 + 1}2 \) edges at the omitted anchors. When \( p < b \) start with all anchors, promote \( t \) vertices by removing them successively from the ends of the intervals strictly inside the longer gaps. A nonempty remainder of one interval stays an interval after each removal, so the number of surviving runs never increases. If all such intervals have been used, take the remaining hubs in \( J \setminus I \). There are enough positions since the intervals and these predecessors together have size \( u = s + 2t \). These sets are all inside \( T \). Minimization gives
\begin{equation}\label{eq:gate5}
 E \le a_0 M_0 - \tbinom{a_0 + 1}2 + \Omega +
 \begin{cases}
 wv,&w > v, \\
 w^2 + 2wz_0 + \binom{z_0}2 +
 ( M_0 - a_0 - v - w - 1 )\min( z_0, \lfloor v/2\rfloor ),&w \le v,
 \end{cases}
\end{equation}
where \( z_0 = v - w \) in the second case. In the first there are no surviving deep vertices and at most \( wv \) edges between opposite ends. In the second the ends contribute at most \( w^2 \), and there are at most \( 2wz_0 + \binom{z_0}2 \) further edges among ends and deep vertices. The \( p - w \) regular middles have no edges to ends or one another by independence of \( I, J \). After exchanging any one with \( x \), that middle cannot see consecutive deep vertices of a surviving run. This also holds for each original main exterior row. Nonmain incidences to the cycle are paid from the aggregate nonmain line, including any crossing to a deep position. There are at most \( w \) runs after trimming, so each row reaches at most \( \min( z_0, \lfloor v/2\rfloor ) \) deep vertices. The original \( x \) reaches none. This explains the factor \( W - 1 + p - w = M_0 - a_0 - v - w - 1 \). The aggregate nonmain line counts every crossing into the cycle, regardless of where it ends.

We have the coarse bound, with \( Z + 4 \) in place of \( M_0 \),
\begin{equation}\label{eq:gate6}
 E \le \sigma ( Z + 4 )/2 + \sigma^2/8 + ( d + 5 )( D + d )/2.
\end{equation}
Indeed the aggregate exterior charge is at most \( ( h + 2 )( W - 1 ) \) because the row \( x \) is unflagged and is available as one root. The nonmain part costs at most \( h + 1/2 \) per vertex. Use \( W - 1 \le D + d \). In the second line of \eqref{eq:gate5} substitute \( v/2 \) in the last factor and use \( w( v - w )/2 \le v^2/8 \). For \( w > v \), \( w \le u \le 1.6s < ( Z + 4 )/2 \) suffices. In fact the square term in \eqref{eq:gate6} can be reduced to \( v^2/8 \) in both cases. The omission term costs at most \( a_0M_0 \) and the remaining cycle term is bounded by \( vM_0/2 + w( v - w )/2 \) for \( w \le v \). The bounded certificate uses this refinement. In both formulas the slope in the row count, once the aggregate charge has been bounded, is at most \( \sigma/2 \le q \). Thus it suffices to test a cap of slope at least \( q \) at the real crossing, using \( Z + 4 \) on the earlier side. For the \( D_0 \) comparison in \eqref{eq:gate4}, nonmain edges with neither endpoint in \( H \) cost at most the stated aggregate bound, whether or not every crossing is needed.

\subsection{Verifying the two inequalities on this cut}\label{sec:scalars}

These checks use a single cut for the two estimates. They do not require a maximum-degree interchange outside \( T \). In this subsection only, write \( R = R_q \) for the scalar \( ( 4q + 2 )/3 \).

\point{Two tests for \( E \le RF \).} If the maximum ratio in the \( \Gamma, D_0 \) columns is \( \gamma \), then \( \Gamma \le \epsilon + \gamma( E - 2 - \eta ) \). Consequently the required bound follows at \( E > 8q + 5 \) when
\[
 u_0 = 1 - L_0/R - \gamma \ge 0, \qquad
 u_0( 8q + 5 ) + ( 2 + \eta )\gamma + e_{\min} \ge \epsilon ,
\]
where \( e_{\min} \) is any lower bound on \( e( P_0 ) \). Otherwise it suffices to show
\begin{equation}\label{eq:gate7}
 \Gamma - e( P_0 ) \le \min\{7( R - L_0 ), \, 6( R - L_0 ) + 1\}.
\end{equation}
If \( F \le 6 \) this gives \( E \le 6R + 1 = 8q + 5 \), and for \( F \ge 7 \) it gives \( E \le RF \). If even one of these comparisons is needed, the scalar check must use \emph{the same \( w \)} in the missing-pair floor and the price table.

\subsection{The bounded calculation}
 The integer calculation in \path{certificates/check_finite.py} covers \( 7 \le q < 40, \ 2q + 2( 1 - \eta ) \le b < 8q \). It involves no graph or path-order enumeration. We describe the computation so that each test can be reproduced directly.

\begin{enumerate}
\item Give all host expressions denominator \( 2b \). For each admissible \( d, t, w \), use \eqref{eq:gate1}--\eqref{eq:gate3}, \( 0 \le w \le \min( p, u ) \), \( w = 0 \) exactly when \( u = 0 \). Set \( V_0 = \lfloor V\rfloor \). Discard negative allowances except for the possible single unit at \( d = 1, b < 3q \). For a table with nonnegative prices use \( e_{\min} = \max( 0, C_0 - V_0 - \epsilon ) \) in \eqref{eq:gate4}. In the ratio test alone one may always take \( e_{\min} = 0 \).
\item When all \( \Psi \) prices are positive, if \( g \) is the maximum \( \Gamma/\Psi \) ratio, then \( \Gamma \le \epsilon + \lfloor g( V_0 + \epsilon )\rfloor \). For \( g \le 1 \), \eqref{eq:gate4} also gives \( \Gamma - e( P_0 ) \le V_0 + 2\epsilon - C_0 \). Check \eqref{eq:gate7} or the first test above. Use the analogous \( \Omega/\Psi \) ratio for the aggregate bound in \eqref{eq:gate5}, taking the minimum with \eqref{eq:gate6}'s exterior allowance. A zero or negative \( \Psi \) price never licenses a ratio. One may skip the \( w \)-checks only if \eqref{eq:gate6} already meets the cap and the \( D_0 \) comparison passes with the largest possible \( w \), using \( e_{\min} = 0 \).
\item Start the cap at \( q( Z_* - \ell + 1 ) + 1 \). For \( \ell < 2q \), in \eqref{eq:gatess} the smallest actual value of \( A_j( M - j + 1 ) + bX \) is
\[
 A_j( Z_* - j + 1 ) +
 \min\{( b - A_j )( Z_* - \lfloor Z_*\rfloor ), \ A_j( \lceil Z_*\rceil - Z_* )\}.
\]
If this does not strictly exceed \( R( j + 3 ) - 2 - \eta \), include \( A_j( Z_* - j + 1 ) + 1 + \eta \) in the minimum cap. Compare \eqref{eq:gate5} or \eqref{eq:gate6} there. All the cap slopes are at least \( q \). This is the place where using the ceiling as the real intersection could change the test.
\item The program checks every comparison in this bounded range with integer inequalities, using the displayed formulas. Its output covers 9,042 triples \( ( q, b, \eta ) \). The arithmetic proof is computer-assisted in this bounded region. The tests are for sufficient conditions only.

\end{enumerate}

\subsection{The unbounded ranges}
 It remains to treat \( b \ge 8q \) or \( q \ge 40 \). The accompanying symbolic calculation expands each of the indicated polynomials. Set \( B' = b - 2q \). The real pool and cycle surplus satisfy
\[
 Z_* + 4 \ge L_* = 21q/4 + 17/4 + 13B'/10, \qquad
 D \le D^* = 9q/4 + 9/4 + B'/2 .
\]
At \( b = 2q \) the first bound is exact for the smaller surplus \( \eta = 1 \). For the first bound use the derivative \( 3/2 - ( \binom m2 - \eta )/b^2 > 1.30 \) on \( b \ge 2q \).

For \( b \ge 8q \) replace \( t \) by \( s/10 \). For \( q \ge 40, \ t \le \tau = ( 2q - 1 )/9 \) replace \( t \) by \( \tau \). In either case the \( \Gamma, D_0 \) ratio is bounded by the largest of
\[
 \frac{h + 1/2}{b - 1}, \quad\frac h{b - P}, \quad
 \frac{h + 1}{b - P + 1}, \quad
 \frac 3{2( b - s - 2t )}, \quad\frac 2{b - s - t}.
\]
For the last two use \( P_1 \le u + 1 \) and the extra lost contact of a flagged row. They also dominate the singleton flag. For an unmarked pair use the adjacent cap, giving at most \( 3/( 2( b - s ) ) \), dominated after replacing \( t \) by its nonnegative upper bound even if the original \( t \) was negative. These are at most \( 1 - L_0/R \), by expanding at \( b = 8q \) or \( 2q \) respectively in \( d - 1, q - 7 \) or \( d - 1, q - 40 \). The ratios decrease with \( b \) in these bounds. Use no bridge discount. When \( d = 1 \), the inactive-leaf ratio \( 1/b \) is also covered.

For \( q \ge 40, \ \tau < t < .30s \), each \( \Gamma \) price can be paid by the \( \Psi \) column after allowing at most the single discount. For a flagged root \( p - P_1 \ge b - s - 3t - 1 \), an integer at least three for \( d \ge 2 \), and at least two when \( d = 1 \). In the latter case \( b < 3q \) permits putting aside the bridge. Otherwise the bound is again at least three. For light rows \( p - P \ge 2h + 1 \) follows since \( p - P - ( 2h + 1 ) > .45( q - d ) - 3.1 \) and \( d < q + 2 - 10\tau/3 \). Unflagged bridges use \( p > c/3 + 1 \) except in the discounted case. In particular \( \Gamma \le \Psi + 2 \). In \eqref{eq:gate4}, \( V - C_0 \) is bounded by
\[
 J_0 = \binom s2 - 2 - ( 3q + ( q + 3 )/4 + 2d )t + 3t^2/2 + ( s + t )( t + 1 )/2 .
\]
For \( w \le L_0 \) use \( \chi_w + \binom w2 \le L_0u/2 \), also for \( w = 1 \). For \( w \ge L_0 \) the parabola is decreasing. Now \( J_0 + 2 \le 6( R - L_0 ) \) by separate concavity of the difference at \( d = 1, q \) and \( t = \tau, ( q - 1 )/3 \). This proves \eqref{eq:gate7}.

For the remaining absolute bounds use \eqref{eq:gate6}. In the table below, \( C( z, y ) = z( Z_* - y + 1 ) + 1 \). Comparing \eqref{eq:gate6} with \( C( z, y ) \) only requires
\[
 ( z - \sigma/2 )L_* - z( y + 3 ) + 1 - \sigma^2/8 - ( d + 5 )( D^* + d )/2 \ge 0.
\]
Use the tabulated upper bound on \( \sigma \).

\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Range & \( \sigma \) at most & Pairs \( ( z, y ) \) tested\\
\midrule \( q \ge 40, \, 0 \le B' \le q/2 \) & \( 1.30s \) & \( ( q, \ell ) \)\\
\( q \ge 40, \, q/2 \le B' \le q \) & \( 1.22s \) & \( ( q, \ell ), ( \ell, 2\ell ), ( 3q/2, 3q ) \)\\
\( q \ge 40, \, B' \ge q \) & \( 1.22s \) & \( ( q, 2q ) \)\\
\( q \ge 7, \, B' \ge 6q \) & \( 1.10s \) & \( ( q, 2q ) \)\\
\bottomrule
\end{tabular}
\end{center}

The differences are separately concave in \( d, B' \). Test the indicated endpoints and \( d = 1, q \). On each unbounded ray the slope in \( B' \) is positive. The coefficients in \( q - 40 \) or \( q - 7 \) at these endpoints are nonnegative.

Here are the intermediate Hall checks for the first two lines. For the first, on \( [ 2q, 2\ell ] \) compare \( j( Z_* - j + 1 )/2 \) with \( R( j + 3 ) - 2 \). On \( [ 2\ell, \ell + 5q/3 ] \) compare \( ( j - \ell )( Z_* - j + 1 ) \) with the same quantity. Concavity reduces both to the three endpoints. The differences are positive by \( Z_* \ge L_* - 4 \), testing \( B' = 0, q/2 \). Above \( \ell + 5q/3 \) the second charge is increasing up to \( \lambda \) and dominates \( q( Z_* - \ell + 1 ) \), since \( Z_* - \ell + 1 \ge 17q/4 \). For the second line use the first comparison up to \( 3q \) at \( B' = q/2, q \). From \( 3q \) to \( 2\ell \) the two extra caps in the table suffice by concavity. From \( 2\ell \) onward the second charge is increasing. The last two lines have \( \ell = 2q \), so no extra cap is needed.

The minimizing cut therefore satisfies either the first alternative of Lemma~\ref{lem:packtest}, or both comparisons in its second alternative. Applying that lemma finishes the case \( c < K \). Together with Appendix~\ref{sec:finiteinputs}, this proves Proposition~\ref{prop:finite}.

%% file: small-exact.tex
\section{The smaller bases and the first cycle test}\label{app:small}
We consider the remaining finite intervals of Section~\ref{sec:inputlist}. The first assertion below deals with the only budget of one. At higher budgets we treat the last possible cycle by counting two attachments. The proof uses the same prescribed orders as in Appendix~\ref{sec:finiteinputs}.

\subsection{The two shortest paths}\label{sec:small34}
\begin{lemma}\label{lem:small34}
The \( S_G( n ) \) colors suffice for \( G = P_3 \sq P_4 \) at every \( n \ge 7 \).
\end{lemma}
\begin{proof}
The palette has size at least \( \max\{12, n + 2\} \). By Yuan's theorem \cite[Theorem~1]{Yuan} it gives a rainbow path \( v_1 \ldots v_6 \). Call a color new if the chosen path does not use it. A spoke of a new color to \( v_1 \) or \( v_2 \) would give a triple with \( v_1v_2 \), disjoint from \( v_3 \ldots v_6 \). One to \( v_3 \) would extend \( v_1v_2v_3 \), leaving \( v_4v_5v_6 \). Reversing the order excludes every new spoke.

Suppose a new color occurs entirely off the path. Keep the path in a full representative. Its exterior edges form a matching, since two adjacent ones supply a triple. The six vertices therefore induce \( e \ge \max\{12, n + 2\} - \lfloor( n - 6 )/2\rfloor \ge 10 \) representative edges, where \( e \) denotes their number. Use an exterior representative edge and a host spoke to a vertex of minimum internal degree. These two colors differ. Even after banning the spoke color at least \( e - \lfloor e/3\rfloor - 1 > 5 \) edges remain on the other five vertices. They give a four-vertex path by Erd\H{o}s--Gallai.

Thus all colors are represented on the six vertices. Use a spoke from any outsider to \( v \) on the path and ban its color. At most four pairs are missing on the six vertices. One can choose a neighbor \( u \) of \( v \) so that at most two pairs are missing off \( \{u, v\} \). This holds for any neighbor at degree at most three. At degree four take a neighbor meeting a missing pair among the other five if there are three such pairs. At degree five take a neighbor meeting at least two missing pairs if there are four. The spoke followed by \( vu \) gives the triple, and at least four edges on the other four vertices give the path.
\end{proof}

\subsection{The cycle two vertices short of the target order}\label{sec:smallex}
\begin{lemma}\label{lem:smalltop}
Take \( 1 \le q \le 6 \) odd paths of order at least five, or take just \( P_3 \) as the odd path, and one or two even groups of order at least four. Let \( b \ge 2 \), and keep the notation and host interval of Appendix~\ref{sec:finiteinputs}. In an avoiding coloring a longest internal cycle cannot have order \( K \).
\end{lemma}
\begin{proof}
The opening and contact tests in Section~\ref{sec:exactgate} apply without a lower bound on \( q \). To justify the reduction to independent exterior vertices, the only size condition used in that part of Lemma~\ref{lem:exact} is \( \lfloor D\rfloor - 2 \le K - 5 \). For \( b = 2 \) we have \( q = \eta = 1, D = 9/2 \). For \( b \ge 3 \) use \( q \le b/2 \) and \( \binom{q + 2}2/b \le ( q + 3 )/4 + 1/( 2q ) \). Thus we may take \( p \ge 2 \), all \( W \) outsiders independent with spokes, and \( p \le b + \eta - 1 \). If one odd path is \( P_3 \), two different outsiders cannot share an anchor. They would give the triple and leave a path on \( K - 1 = N - 3 \) vertices. No two contacts are consecutive, even from different rows. Hence the total is at most \( \lfloor K/2\rfloor \), whereas nonadjacency and degree sums of the \( p \) successors give \( \mu \ge p( K - p - 1 )/2 \ge K - 3 \). This is impossible since \( \mu + 2 > \lfloor K/2\rfloor \).

For the rest put \( c = K \), \( u = |I \setminus J| \), and \( \kappa = c - 2p \). We need
\begin{equation}\label{eq:smallmu}
 \mu + 2 + b( W - D )_+ \le pW, \qquad
 \mu \ge \binom p2 + p\kappa -
 \begin{cases}
 \kappa & u = 1, \\
 u( \lfloor c/2\rfloor - p ) - \binom u2 + ( c \bmod 2 ) & u \ge 2.
 \end{cases}
\end{equation}
Indeed, in the latter case the degree sum of the exceptional successors is at most \( u\lfloor c/2\rfloor + ( c \bmod 2 ) \), by the pairwise bound in Lemma~\ref{lem:chord}.

\point{One odd path.}
First suppose \( p = b \), so there is a single even path. Write the orders as \( 2a + 1, 2e \). Here \( \kappa = 3 \), and the slack in the first inequality of \eqref{eq:smallmu} at the real crossing is at most three by the second inequality. There is a second row with \( b \) contacts. Indeed at \( W \ge 5 \) fewer than \( W - 1 \) incidences are missing, and at \( W \le 4 \) use \( W - 1 > 3 - b( D - W ) \), since \( D > 4 \). At the opening prescribed by their host edge both rows attain the interval and junction capacities of Lemma~\ref{lem:exact}. Taking the odd block first and then last forces the first row to see positions \( 2, c - 1 \). The second must occupy one of \( 2a, 2a + 1 \) when the odd block is first. The two respective distances \( 2a - 2, 2e - 3 \) are forbidden.

If \( p < b \) and \( b \ge 5 \), then \( c = 2b + 3 \) and \( D - ( c - 2 )/2 = ( 4 - b )/2 + ( 3 - \eta )/b \le 1/( 2b ) \). Thus \( pD < p( c/2 - 1 ) + 1/2 \). This excludes \( p \le c/4 \) by \eqref{eq:chord2}, including \( b = 5,\ \eta = 0 \). Above \( c/4 \) put \( t = b - p \). With \( m = q + 2 \) the necessary inequality from \eqref{eq:chord1} is
\begin{equation}\label{eq:smallexcess}
 0 \le U_0( t ) = \binom m2 - 2 - \eta + ( m - 1/2 - b - D )t + 3t^2/2 + \phi( m + 2t ).
\end{equation}
This is convex on \( [ 1, b - c/4 ] \). At one it is at most \( -3/5 \) by taking \( b = 5, \eta = 0 \). At the other end \( p = c/4 \) and \( \phi( c/2 ) = ( c/2 + 1 )^2/8 \). The lower bound in \eqref{eq:chord1} is then \( c( c - 2 )/8 - 1/8 \), whereas \( pD < c( c - 2 )/8 + 1/2 \). The two extra colors give strict inequality.

Only \( b = 3, 4 \) remain when \( p < b \). At \( b = 3 \) we have \( \eta = 1 \). For \( u = 1 \), \eqref{eq:smallmu} leaves at most one extra missing pair, by substituting \( p = 2 \) at \( b = 3 \) and \( p = 2, 3 \) at \( b = 4 \), using the two integers next to \( D \). The \( p - 1 \) regular middles already account for the required minimum, since each misses at least \( c - 1 - p \) pairs and they form an independent set. Thus on the long gap including its ends at most one edge is missing. Fix a second row \( y \). The cycle edge of color \( xy \) cannot touch a marked position, or the two outsiders could be appended at that end. It must therefore lie inside the long gap. On its \( \kappa + 3 \ge 8 \) vertices a spanning path between the gap ends survives deletion of that edge by the Hamilton-connected degree-sum criterion \cite{BC}. Replacing the gap gives a cycle avoiding the color, a contradiction.

For \( u \ge 2 \), \eqref{eq:smallmu} excludes \( b = 4 \) and gives equality at \( b = 3, W = 5, p = 2, u = 2 \). All rows then have two contacts. The orders are \( 5, 6 \) or \( 7, 4 \). The four distance tests of Section~\ref{sec:exactgate} exclude every nonzero distance modulo nine in the first case and all but \( \pm 2 \) in the second. Two translates of \( \{0, 2,-2\} \) can meet in two positions only when their distinct origins are at distance two. This would give a regular middle, contrary to \( u = 2 \).

\point{The two least matching budgets for \( q \ge 2 \).}
If \( b \le 2q + 1 \) the orders are \( q \) fives and a four or six, or \( q - 1 \) fives, a seven and a four. The distances \( 5i - 3, 5i - 1, 5i + 1 \) are forbidden for \( 1 \le i \le q - 1 \), using \( i \) fives, and distance one is forbidden. With \( q \) fives we also have \( 5q - 3, 5q - 1 \). For \( c = 5q + 2 \), reversing \( 5i - 1, 5i - 3 \) gives the remaining residues three and zero modulo five. For \( c = 5q + 4 \), reversing \( 5i - 1, 5i + 1 \) gives residues zero and three. Distance three also follows from the even order. In the case with a seven, distance five follows from \( 4 + 1 \). This covers all distances up to \( \lfloor c/2\rfloor \), except distance seven with orders \( 5, 7, 4 \).

In that exception both contacts of \( x \) are antipodal, and every other contact is one of these two positions. Indeed, any contact of another row restricts \( x \) to that antipodal pair. Now \( c = 14,\ D = 7,\ u = p = 2 \), and \eqref{eq:smallmu} forces \( W = 7,\ \mu = 12 \) and all rows full. Every missing pair is incident with \( I \) or lies inside \( J \). For anchors \( a, a' \), replace the edges from positions \( a + 2, a' + 2 \) to their successors by the chords joining \( a + 2 \) to \( a' + 2 \) and \( a + 3 \) to \( a' + 3 \). This is still a cycle on the same vertex set. The anchors now have distance five, impossible.

\point{The remaining budgets.}
Suppose \( q \ge 2,\ b \ge 2q + 2 \). We have \( D \le ( c - 1 )/2 \), and even \( D \le ( c - 2 )/2 \) except when \( ( q, b ) = ( 2, 6 ), ( 3, 8 ) \). These follow by substitution at \( b = 2q + 2 \) and monotonicity. Thus \eqref{eq:chord2} excludes \( p \le c/4 \) outside those two endpoints. At either endpoint \eqref{eq:smallmu} with \( u \ge 2 \) is weakest at \( u = p \) and gives \( \mu \ge 7p \) for \( c = 16 \) and \( \mu \ge 10p - 1 \) for \( c = 21 \). With \( u = 1 \) use \( \binom p2 + ( p - 1 )( c - 2p ) \), concave in \( p \). At \( c = 16,\ D \le 7.5 \), test \( W = 7, 8 \), paying at least three at eight. At \( c = 21 \) use \( D \le 9.75 \) directly. These bounds contradict \eqref{eq:smallmu}.

For \( p > c/4 \), \( \kappa \ge 4 \) and \( c - 2\kappa \ge 1 \). In \eqref{eq:chord1} replacing \( \phi( \kappa ) \) by \( ( \kappa + 1 )^2/8 \) costs less than one. Since \( \kappa( c - 2\kappa ) \ge ( c - 1 )/2 \), we have
\[
 \mu + 2 > c( c - 1 )/8 \ge cD/4 .
\]
In particular \( W \ge 4 \). Any four positions with all mutual differences forbidden give the translate bound \( e( C, X ) \le cW/4 \) of Appendix~\ref{sec:finiteinputs}, a contradiction. Use \( 0, 2, 4, 6 \) if there is a five. Otherwise \( b \ge 3q \). If \( b < 4q \) and \( q \le 4 \), there is a seven and the even groups together have order at most \( 2q + 2 \le 10 \). The four positions for a seven and an even group of order at most ten in Appendix~\ref{sec:finiteinputs} apply here.

Finally take \( b \ge 4q \) for \( q \le 4 \) and \( b \ge 3q \) for \( q = 5, 6 \). Use \eqref{eq:smallexcess}. At \( t = b - c/4 \) we just proved strict negativity. At \( t = 1 \) for \( q \le 4 \), the largest value for each \( q \) occurs at \( b = 4q, \eta = 0 \). These three bounds are \( -9/8,-4/3,-5/16 \). At \( t = 2 \) for \( q = 5, 6 \) the corresponding values at \( b = 3q, \eta = 0 \) are at most \( -3 \). Convexity leaves only \( t = 0 \) and, for \( q = 5, 6 \), \( t = 1 \). The junction count at the end of Appendix~\ref{sec:finiteinputs} reduces \( U_0( t ) \) by \( ( D - 1 )( q - 1 - 3t ) \). At zero necessarily \( \eta = 1 \). Substitution at the lower endpoints for \( b \) gives at most \( -1/8 \) at zero and at most \( -5 \) at one. These expressions decrease with \( b \), and at one the worst flag is \( \eta = 0 \). This finishes the proof.
\end{proof}

%% file: small-later.tex
\subsection{Larger hosts at the smaller matching budgets}\label{sec:smalllater}
\begin{lemma}\label{lem:smalllater}
For the forests in Lemma~\ref{lem:smalltop}, validity on \( N \le n \le \lceil n_*\rceil \) implies validity for all larger orders.
\end{lemma}
\begin{proof}
On the first failing host put \( d = b + 1 \ge 3 \), so \( N = 2d + q + 2 \). At the preceding order the forcing count lies on the linear branch, including a possible tie. Each vertex must therefore have at least \( d \) exclusive colors. Use any full representative \( R \), of minimum degree at least \( d \).

\point{Separating the components of the forest.}
There is a subcollection of total order \( S \) between \( q + 1 \) and \( d \), except that \( S = d + 1 \) may be needed for \( q = 1 \). In the latter case take a shortest component, of order at most \( \lfloor N/2\rfloor = d + 1 \). For \( 2 \le q \le 4 \) take a shortest odd path. Its order is at most \( ( 2b + q )/q \le d \). At \( q = 5, 6 \) take the shortest odd path if it has order at least seven, and two fives if available. If there is just one five, the next order is at most \( ( 2b + q - 5 )/( q - 1 ) \le d \). This proves the assertion. We need only \( N - S \le 2d + 1 \) further vertices.

\point{Disconnected representative.}
Every component of order at least \( 2d + 1 \) supplies the longer path by the connected path bound, while any other component supplies the reserved subcollection. Here and below we cut each path into the desired orders. Otherwise join two components at any endpoints by a host edge, banning its color. When there are just two components and \( d \ge 4 \), they are still Hamiltonian. Indeed both have order at most \( 2d \), minimum degree at least \( d - 1 \), and at most two vertices of degree below \( d \), so Chv\'atal's theorem applies. At \( d = 3 \), we have \( q = 1,\ n \ge 13 > 4d \). When there are three or more components, paths from the chosen endpoints have together at least \( 2d + 1 \) vertices, since only one component can lose an edge. A third supplies at least \( d + 1 \) vertices of a path even if it took the ban. Indeed a component of order at most \( 2d \) cannot split upon this deletion, since the two sides of a bridge would each have at least \( d + 1 \) vertices.

\point{A cut vertex.}
Let \( v \) be a cut vertex, and let the components off \( v \) be the sides. Each has at least \( d \) vertices and minimum degree at least \( d - 1 \). Suppose first \( S \le d \). If a side has order at least \( 2d \), it and \( v \) supply a path on \( 2d + 1 \) vertices. To see this, if \( v \) has at least two neighbors there, both ends of a longest path can be made different from \( v \) by reversing a suffix. The two ends have degree sum at least \( 2d \), so a path of order at most \( 2d \) closes and extends. If \( v \) has just one neighbor there, use the same argument in the side alone with this neighbor the sole possible exception of degree \( d - 1 \ge 2 \). At order \( 2d \) this gives a Hamilton cycle, which opens at the neighbor. A second side supplies the reserved paths.

In either range of \( S \), for sides of order at most \( 2d - 1 \), each side together with \( v \) has a spanning path beginning at \( v \). If \( v \) has degree at least two there, close all pairs off \( v \) by the degree-sum criterion, giving a Hamilton cycle. Otherwise take the side alone, whose ordinary degrees are at least \( d \) with one possible exception of degree \( d - 1 \). Ore's theorem gives a Hamilton cycle. Join the paths of two sides through \( v \). With exactly two sides this spans the graph. With more sides it supplies at least \( 2d + 1 \) vertices, and another side suffices when \( S \le d \).

For \( S = d + 1 \), the forest consists of orders \( d + 1, d + 2 \). On any two sides one can take paths of at least \( d \) vertices starting at neighbors of \( v \), without using \( v \). If one side has order at least \( d + 2 \), it alone supplies \( d + 2 \) vertices by the path bound, and another side with \( v \) gives \( d + 1 \). Otherwise if there are just two sides the preceding joining argument applies. With three or more sides, one of order \( d + 1 \) supplies that path, and two others joined via \( v \) supply the other. If all sides have order \( d \), each together with \( v \) induces a clique. Keep one such clique and join two other sides directly by a host edge. After banning its color, the first clique is still traceable, and the two joined paths have at least \( 2d - 1 \ge d + 2 \) vertices.

\point{A 2-connected representative.}
For \( d \ge q + 3 \) the argument in Section~\ref{sec:later} applies with \( Q \) there replaced by \( q \). The exclusive colors still give the required row degrees when the only odd component is a triple. In fact \( 3d - 1 \ge N \), the contact ceiling \( q + 1 \) is below \( d \), and \( n - 2d - 2q \ge q + 2 \) by \eqref{eq:cross}, since \( b \ge 2q \). These are the only inequalities needed for the independent exterior, the first host edge and the alternating continuations.

The remaining case has \( d = 3,\ q = 1,\ N = 9 \). Dirac gives a cycle of order at least six. If its exterior is independent, the same argument works since \( c - 2d + 1 \le 2 < d \) and \( n - 2d - 2q \ge 5 \). Otherwise a longest exterior path starting at an attached vertex has order two and the cycle has order six, since a longer path or cycle gives \( P_9 \). Both ends have at least two contacts. Equality in the gap count gives the same antipodal contacts \( a, a' \) at both ends. A contact of another component at any different position would extend the open cycle at the end opposite a two-vertex tail. Thus all contacts are in \( \{a, a'\} \). There is no isolated exterior vertex, since it would need three contacts. A component of order at least three with no three-vertex path starting at a contact must be a star attached at its center. Its leaves would also need contacts by the minimum degree, giving such a path. Thus every component is an edge and both its ends see both anchors. There are at least four edges, since \( n \ge 13 \).

For orders \( 5, 4 \) join two such edges at \( a \) and use four vertices of the cycle off \( a \). For orders \( 3, 6 \) take one vertex from each of two different exterior edges and join them in the host. Extend from one of these two vertices through its mate to \( a' \). The two choices have disjoint representative colors, so one avoids the joining color. Continue from \( a' \) along two cycle vertices on one side. Use \( a \) with two vertices of a fresh exterior edge for the triple. There are two disjoint choices of colors for the two cycle edges and likewise for the triple, so the same ban can be respected throughout.
\end{proof}

%% file: small-rotations.tex
\section{Shorter cycles in the smaller bases}\label{app:shortsmall}
The host interval is the one in Lemma~\ref{lem:smalltop}. By Lemma~\ref{lem:outer} we need only the hosts after the initial path comparison. We take a longest cycle with a maximum contact row \( x \). Subject to these two requirements, choose the cycle with as few edges as possible on its vertex set. This last choice will let a contact loss on one exterior row pay for losses at several gap middles. We use the notation \( d, W, \Delta, h, p \) of Appendix~\ref{app:extract}, with the full representative fixed throughout.

\subsection{The lower end of the cycle interval}\label{sec:smallbottom}
We first show that \( c \ge 2b + 2 \). Every cycle of the full representative is internal, since the crossing representatives form a forest on the parts. Hence \( c \ge 2S/( n - 1 ) > 3b/2 \) by Erd\H{o}s--Gallai and the linear palette. Suppose \( c \le 2b + 1 \). Then
\[
 q + 1 \le d \le b/2 + q + 3/2 .
\]
For \( b \ge 3 \), \( ( d + 2 )/2 \le b \). The block comparison of Section~\ref{sec:extractcontact} applies. Its second bound gives at most \( B_b( n ) + 1 \), and its first gives at most \( \binom c2 + ( d + 2 )W/2 \). The latter is impossible if
\[
 d( 2K - 3 - D ) - 2d^2 - 2D + 4 > 0.
\]
Indeed we compare at \( W = D + d \), paying the actual linear increment above this value. Substitute \( D \le b/2 + 5q/4 + 9/4 \), and use concavity at \( q + 1 \) and \( b/2 + q + 3/2 \). Expansion in \( b - 2q, q - 2 \) gives nonnegative coefficients and constants \( 61/4, 67/8 \), respectively. At \( q = 1 \), expansion in \( b - 3 \) gives constants six and two.

For \( b = 2 \) we have \( q = \eta = 1,\ n \le 12 \), and \( c \ge 5 \) from \( S \ge 23 \). Equality in the first block comparison at \( c = 5 \) requires \( S = 2n,\ n = 12 \), a complete block on five vertices and exactly two edges per additional vertex. Indeed the first Kopylov bound is strict for a larger block. A nonmain part has no path of order four, so cannot pay two edges per vertex including one crossing. Every attached branch has circumference at most four, and a block there of order \( v \ge 2 \) contributes strictly fewer than \( 2( v - 1 ) \) edges unless it is a four-clique. For order at least five use Kopylov's bound with forbidden circumference five. Thus the seven additional vertices would come in groups of three, which is impossible.

In what follows \( c = 2b + s,\ d = q + 2 - s,\ 2 \le s \le q + 1 \). Put \( u = c - 2p \) and \( w = |I \setminus J| \). A regular middle is the single vertex inside a two-gap, and a deep vertex is an interior vertex of a longer gap other than the first and last interior vertices. With \( \mu_0 \) the lower bound in \eqref{eq:smallmu} when \( w \ge 1 \), take \( \mu_0 = \binom p2 \) when \( w = 0 \). Put
\begin{equation}\label{eq:smallprice}
 V = \binom c2 - \mu_0 + pW - S .
\end{equation}
When \( p \ge 2 \) we have
\begin{equation}\label{eq:regprice}
 V \ge pW - e_{\rm out} +\sum_{z\ {\rm regular}}\big( p - d_C( z )\big ).
\end{equation}
Here \( d_C \) counts neighbors on \( C \) in the internal representative. In fact the lower bound for missing pairs used \( p \) for each regular middle's degree, which can be reduced to the actual value. The summands in the sum are nonnegative by exchange with \( x \). We will bound \( pW - e_{\rm out} \) separately.

\subsection{Rotating short blocks with at least two spare marks}\label{sec:smallrotate}
We show that this range gives the forest. No edge outside the cycle is used as a prefix. Instead we restore exactly \( j = N - c = d + 2 \) distinct odd blocks by one exterior vertex each. We have \( 3 \le j \le q,\ 0 \le u \le 3 \). In particular \( q \ge 3 \), so no triple occurs. Here \( \Psi = pW - e_{\rm out} \ge 0 \). Indeed \( p \ge 2q + 2,\ h \le ( q - 1 )/2 \) and \( c = 2p + u \le 2p + 3 \) give \( p > c/4 + h \) and \( 2p > \lfloor2c/3\rfloor \). Thus the price at each light row and the price at a pair of heavy roots in Section~\ref{sec:extractcontact} are nonnegative. Shorten the \( j \) shortest odd blocks. They use at most
\[
 L = 2\left\lfloor ( b - 2( 1 - \eta ) )j/q \right\rfloor
\]
cycle positions after shortening, by averaging. Put all the blocks in a fixed order on the cycle.

\point{The rotation inequality.}
Let \( A' \) be any set of nonconsecutive marks, with \( k = c - 2|A'| \), and let \( y \) exterior rows be available. Every mark should have a neighbor in these rows. For each of the \( c \) rotations test both ends of each shortened block. An even interval of length \( 2l \) with both ends unmarked contains an unmarked pair in its partition into \( l \) consecutive pairs. Indeed, if every pair contains one mark, its position changes from the right in the first pair to the left in the last. The first change gives adjacent marks. There are \( k \) unmarked edges in the whole cycle, so at most \( kL/2 \) rotations have an interval with neither end marked. In every other rotation choose one marked end per shortened block. With \( i \) deficient lists, at least \( i( y - i + 1 ) \) incidences are missing. Here \( i \ge 2 \), or \( i \ge 3 \) if two rows see all marks. A mark can be tested at most \( 2j \) times altogether. Thus with \( l_0 = 2 \) or \( 3 \), respectively, failure in all rotations requires at least
\begin{equation}\label{eq:rotloss}
 T( k, y, l_0 ) =
 \left\lceil\frac{( c - kL/2 )_+}{2j}
 \max\{0, \min( l_0( y - l_0 + 1 ), j( y - j + 1 ) )\}\right\rceil
\end{equation}
missing incidences from \( A' \) to the rows. Indeed we have taken the smaller endpoint of a concave quadratic in \( i \).

If \( b = 2q \) all odd paths have order five, and the even path has order four. There are \( j + 1 \) blocks of length four in this test, and any one can be the even component. With every block marked, failure of a matching of size \( j \) requires a subfamily of at least three blocks whose lists lose at least two representatives in Hall's inequality. Thus the cost is at least \( a = \max\{0, \min( 3( y - 2 ), ( j + 1 )( y - j ) )\} \). With one block unmarked the cost is at least \( a' = \max\{0, \min( 2( y - 1 ), j( y - j + 1 ) )\} \). With more unmarked blocks use zero. The loss per unmarked block relative to \( a \) is at most \( \max\{a/2, a - a'\} \). There are at most \( 2k( j + 1 ) \) occurrences of an unmarked block. Thus, for \( A' = A \), we may raise \eqref{eq:rotloss} to at least
\[
 \left\lceil\frac{ca - 2k( j + 1 )\max\{a/2, a - a'\}}{2( j + 1 )}\right\rceil .
\]
We write \( T_A( y ) \) for \eqref{eq:rotloss} with \( k = u, l_0 = 2 \), incorporating this improvement when applicable.

\point{Choosing the available rows.}
Write \( g = \min\{u - w, \lfloor u/2\rfloor\} \le 1 \). First keep all main exterior rows with a contact and with no contact in \( I \cup J \). Let their number be \( z \). The remaining main rows have at most \( 1 + u \) contacts, by Section~\ref{sec:extractprices}. The nonmain parts cost at most \( h \) per vertex in total, including their crossings. Indeed a part of order \( v \ge 2 \) costs at most \( dv/2 + 1 \le hv \), and a singleton costs at most one. Each retained row except \( x \) sees at most \( g \) deep vertices, by nonconsecutiveness. Thus
\begin{equation}\label{eq:rotall}
 V \ge ( p - 1 - u - h )( W - z ) + \max\{0, T_A( z ) - g( z - 1 )\} - J_z,
\end{equation}
where \( J_z = h( z - 1 ) \) for \( d \ge 2 \). For \( d = 1 \) take \( J_1 = 0 \) and \( J_z = z/2 \) for \( z \ge 2 \). In this last case the edges incident to discarded rows cost at most one per discarded row and the remaining active edges form a matching. For \( d \ge 2 \) the bound is just \( h( W - 1 ) \) on all edges in the main exterior and nonmain parts, including crossings. We save one vertex in this bound because the exterior component containing \( x \) is charged only for its vertices other than its root.

Now keep only the \( y \) rows having more than \( \lfloor c/4\rfloor \) contacts. These are among the preceding \( z \) rows, since \( 1 + u \le \lfloor c/4\rfloor \). The bridge charge of Section~\ref{sec:extractcontact} costs at most \( B = \lfloor y/2\rfloor \) in addition to \( h \) per discarded row. If \( b < 3q,\ d \le 2 \), use \( B = \min\{1, \lfloor y/2\rfloor\} \) by the two disjoint tails there.

Let \( G \) indicate whether any of the retained rows sees a deep vertex, so \( 0 \le G \le g \). Write \( t \) for the smallest \( p - d_C \) among the \( y - 1 \) rows other than \( x \), or zero if there is none. Their summed losses are at least
\[
 D_1 = \max\{( y - 1 )t,\ T_A( y ) - G( y - 1 )\}.
\]
When \( t = G = 0 \) and \( y \ge 2 \), include \( T( u, y, 3 ) \) in this maximum, since two rows see all anchors. When \( G = 1 \), add a contacted deep vertex to the marks. It is nonconsecutive to every old mark. Include in the maximum
\[
 T( u - 2, y, 2 ) - y - ( y - 1 )\ind_{\{u = 3,\ w = 1\}} .
\]
The new mark need have only one neighbor. The deduction of \( y \) changes the number of marks back to \( p \). Only in a single gap with two deep vertices can another deep contact be lost.

Finally the row attaining \( t \) misses at most \( t + G \) anchors. It can replace each of at least \( ( p - w - 2( t + G ) )_+ \) regular middles. In any such replacement \( x \) cannot be adjacent to the inserted row, since this would increase its number of contacts. Thus \( x \) still has \( p \) contacts, and minimality of the induced edge count on \( C \) gives \( d_C( z' ) \le p - t \) for each replaceable middle \( z' \). The choice \( y = 1 \) needs no replacement. By \eqref{eq:regprice} this proves the second test
\begin{equation}\label{eq:rotheavy}
 V \ge ( p - \lfloor c/4\rfloor - h )( W - y ) + t( p - w - 2( t + G ) )_+ + ( D_1 - B )_+ .
\end{equation}
To take the last positive part, note that each bridge joins two rows whose combined contacts are at most \( \lfloor2c/3\rfloor < 2p \). Thus the combined losses pay at least the bridge.

The two tests are incompatible. The routine \texttt{check\_high} in \path{certificates/check_small.py} checks \eqref{eq:rotall} for \( 1 \le z \le W \) and then \eqref{eq:rotheavy} for \( 1 \le y \le z \) using the largest possible \( z \). It tries \( 0 \le G \le g,\ 0 \le t < p - \lfloor c/4\rfloor \), imposing \( t = G = 0 \) at \( y = 1 \). It uses \eqref{eq:smallprice} at the actual integer order, not the real crossing. The finite domain is \( 1 \le q \le 6,\ 2q + 2( 1 - \eta ) \le b < 20( q + 2 ) \), with the early path range excluded. No path partition is an input to the test.

%% file: small-low.tex
\subsection{Four boundaries below the matching budget}\label{sec:lowfour}
We next prove that \( p < b \) is impossible. When the count alone is insufficient, three separate blocks need one exterior vertex each. We will keep the exterior witnesses and change only the order of gaps on the cycle.

\point{The exterior charge.}
Write \( P = \lfloor c/4\rfloor \). When \( d \ge 2 \), an upper bound \( U \) for \( e_{\rm out} \) is the integer part of
\[
 \begin{cases}
 h W & p = 0, \\
 pW + h( W - 1 ) & 1 \le p \le P, \\
 W\max\{P + h, p + \frac12\ind_{\{2p \le \lfloor 2c/3\rfloor\}}\} & p > P .
 \end{cases}
\]
Use Section~\ref{sec:extractcontact}, with the nonmain bound \( h \) per vertex of Section~\ref{sec:smallrotate}. A root loses no edge charge unless it belongs to the heavy pair on a bridge. That pair pays the bridge when \( 2p > \lfloor2c/3\rfloor \).

For \( d = 1 \) use \( U = \max\{W, pW + e\} \), with \( e = \lfloor W/2\rfloor \) if \( 2p \le \lfloor2c/3\rfloor \) and zero otherwise. Nonmain components now contribute at most their total order including crossings, since their internal graphs are matchings. Only an edge with both endpoints full can exceed price \( p \) per vertex when \( p \ge 1 \). If \( q \ge 2,\ b < 3q,\ p > c/4 \), reduce \( e \) to at most one by the disjoint tails in Section~\ref{sec:extractcontact}.

Consequently we need \( U + \binom c2 - \mu_0 \ge S \), where \( \mu_0 = 0 \) for \( p \le 1 \). The routine \texttt{check\_low} in \path{certificates/check_small.py} tests this integer inequality. It may first discard parameters excluded by Lemma~\ref{lem:chord}. The only possibilities have \( d = 1,\ p = b - 1 \). We give the endpoints and the additional conditions used in the argument.

\point{Equality with very small contact sets.}
For \( q = 1 \) equality requires \( W = 6 \) and three edges whose six endpoints all have \( p \) contacts. Indeed an excess of three over \( pW \) is needed. At \( b = 3, \eta = 0, n = 14 \) there are two contacts on an eight-cycle with a two-gap. Another endpoint can meet at most one position, since the only position at distance at least three from both contacts is the one opposite the middle. At either contact itself the other one is too close.

At \( b = 2, \eta = 1, n = 12 \) the cycle spans a clique of order six. The two contacts from an edge must coincide, since otherwise a spanning path of the clique closes through that edge. If two edges attach at different vertices, a spanning path between those vertices extends at both ends. Otherwise there is a common vertex \( a \). For orders \( 5, 4 \) join two exterior edges through \( a \) and use four other clique vertices. For orders \( 3, 6 \), take a host spoke from an endpoint of the third edge into the clique off \( a \). After its color is banned the remaining five clique vertices have a Hamilton cycle opening at this endpoint of the spoke. The other endpoint of the spoke completes the six-vertex path. The two unused exterior edges give two choices for a triple through \( a \), with disjoint representative colors. One survives the ban.

For \( q = 4 \) we have \( b = 8,\ V = -1,\ w \le 4 \). There must be a two-active edge with both contact counts \( p = 7 \) on \( c = 21 \) vertices. Equality in the three-position count forces identical contact sets with every gap of length three. Indeed for two sets of size \( p \) with intersection \( z \), the gap sum of their union is at least \( 2( 2p - z ) + z \). For an endpoint of this edge considered as the maximizing row we obtain \( w = 7 \), impossible.

\point{Three simultaneous contacts.}
All remaining parameters have \( q = 5, 6,\ b \le 3q,\ p \ge P + 2 \). Call a vertex full if it has \( p \) contacts. The number \( H \) of full vertices satisfies
\[
 H \ge W - V - 1 \ge \lfloor u/2\rfloor + 3 .
\]
For the first inequality, each vertex that is not full costs at least one in \( pW - e_{\rm out} \), after setting aside at most one edge. In a star each inactive leaf pays for its edge and one loss. For \( b < 3q \), only one nontrivial exterior component can have a heavy vertex. Set aside the edge of this component if it has two active vertices. In any other such pair the two light ends suffice. At \( b = 3q \) use \( 2p - \lfloor2c/3\rfloor - 1 \ge 2 \). The second inequality and \( 1 + \lfloor( u + w )/2\rfloor < p \) are included in the scalar test, for every possible choice of a full vertex.

The union of the full contact sets is nonconsecutive. Otherwise the successor bound of Section~\ref{sec:extractprices} applied to one full vertex would make the other smaller. Suppose the union has size \( p + r \), where \( r \le \lfloor u/2\rfloor \). In the incidence matrix of full vertices and union positions there are \( Hr \) missing pairs. At most \( r + 1 \) columns have at most two contacts, since \( ( r + 2 )( H - 2 ) > Hr \). They contain at most \( 2( r + 1 ) < 2H \) contacts. Choose a full vertex meeting at most one such column. Its \( p \) marks have the property that any three support distinct exterior vertices, by Hall's theorem. Take these as the marks \( A \), recomputing \( w, \mu_0, V \) accordingly.

\point{Changing the order of gaps.}
Keep the four shortest odd paths separate and concatenate all other components into one interval. This step prescribes lengths only. On any cyclic ordering of the five intervals shorten three of them by one. If each shortened interval has a marked end, append the three distinct vertices just found and undo the concatenation. Call a cyclic sequence of gap lengths blocked when no such placement is possible.

A marked cycle that is blocked can be changed by reversing a consecutive string of \( l \) gaps, \( 2 \le l < p \). Let its end anchors be \( a, a' \). Remove \( aa^+, ( a' )^-a' \) and use \( a( a' )^-, a^+a' \). If both chords are present this gives a cycle on the same vertices. It reverses exactly this string of gaps and keeps all outside contacts. The number of ordered reversals unavailable from missing edges is at most
\[
 2\big( U + \tbinom c2 - \mu_0 - S + ( p - w )\min( u - w, \lfloor u/2\rfloor )\big ).
\]
To see this, count missing pairs from \( A \) to \( I \) using the reverse missing-pair bound. Each regular middle \( v \) misses at most \( p - d_C( v ) + \min( u - w, \lfloor u/2\rfloor ) \) anchors, since it sees no gap ends and an exchange with \( x \) restricts its deep neighbors. Here \( x \) denotes the newly chosen full vertex. The first term is paid in \eqref{eq:regprice}. Every missing pair from \( A \) to \( I \setminus J \) is outside the reverse charge, which uses only pairs incident with \( J \) and pairs inside \( I \setminus J \). Thus all these terms together, apart from the deep allowance, cost at most \( \mu - \mu_0 \le U + \binom c2 - \mu_0 - S \). Use the forward bound for \( A \) to \( J \). Within each of the two directions a missing chord fixes the start and end of the reversal.

We include the finite verification of the last strict inequality in \texttt{check\_low}. For reproducibility, the four shortest orders are taken in nondecreasing order. After choosing \( i < 4 \) orders with sum \( t \), the next is odd and at most \( ( c - 1 - t )/( q - i ) \), since the even part costs at least four vertices. The fifth interval takes the remaining order. There are 30 interval tests after the scalar comparison. For each the routine \texttt{blocked\_words} fixes one mark at zero and generates all blocked sets in increasing cyclic coordinates. Given two already chosen positions it excludes their neighbors and all positions completing a permissible triple. The latter are found by putting a shortened interval first, testing all orders of the five intervals, the other two shortened indices and both ends of each shortened interval. Translating the first tested position to zero loses no placements. A branch also stops if too few positions remain. The surviving gap sequences are identified up to rotation and reversal. For each feasible \( w \) the largest allowed value of \( U + \binom c2 - \mu_0 - S \) is used. In all 26 remaining tests the number of reversals leaving the blocked set is strictly greater than the displayed price. Hence a change of the cycle always succeeds.

%% file: small-middle.tex
\section{Choosing the starts in the two middle contact cases}\label{sec:middle}
We finish the finite interval for the smaller bases of Lemma~\ref{lem:smalltop}. We have \( p = b \) or \( p = b + 1 \), by Sections~\ref{sec:smallrotate} and \ref{sec:lowfour}. We first use the same cut as in Appendix~\ref{app:extract}, checking the costs at the actual integer host. In the remaining configurations we keep the marked vertices themselves. This lets us use the two cycle edges at a mark when few common neighbors are guaranteed by degrees alone.

\subsection{An integer version of the cut test}\label{sec:middlecut}
Assume first that \( q \ge 2 \). In this subsection only let
\[
 a = p - b, \qquad L = u + a, \qquad J_0 = S - B_b( n ), \qquad
 M_0 = n - b, \qquad M = M_0 - 4, \qquad \lambda = b + q .
\]
In particular \( J_0 \ge 2 + \eta \). For \( l \) hubs put
\[
 C_j( l ) = \max\{\lceil j/2\rceil, j - ( l - q )\}.
\]
There are at most \( l - q \) pair demands in such a layout, since each odd path has order at least five. No two singleton demands have the same label. Thus any row excluded from \( j \) demands misses at least \( C_j( l ) \) labels, by Lemma~\ref{lem:hall} or by counting singletons. For later use take \( C_j( l ) = \lceil j/2\rceil \) when \( q = 1 \), to allow the two singleton demands of a triple.

Minimize \( E \) over the \( b \)-sets in \( C \setminus I \) as in \eqref{eq:gate4}. We need numbers \( E^+, R \) with
\begin{equation}\label{eq:middlecut}
 E \le E^+, \qquad E \le LF + R, \qquad D_0 \le E - J_0 .
\end{equation}
Here \( F \) is the minimum crossing degree of a hub and \( D_0 \) counts missing crossings. For \( E^+ \) take \eqref{eq:gate5} with \( a_0 = a,\ v = u,\ z_0 = u - w \). For \( R \) use an upper bound on \( \Gamma - e( P_0 ) \) as in \eqref{eq:gate4}. Both \( \Gamma \) and \( \Omega \) cost at most \( ( h + 2 )( W - 1 ) \), since \( x \) is available as a root without a flag. Improve these bounds by the price table of Section~\ref{sec:extractprices} whenever all the \( \Psi \) prices are positive. Explicitly, if \( \gamma, \omega \) are the largest ratios of the first and second columns to the third, put \( C_0 = \binom L2 - \binom w2 \). Use
\[
\begin{aligned}
 \Omega& \le \epsilon + \omega( V + \epsilon ), \\
 R&= \min\big\{\lfloor( h + 2 )( W - 1 )\rfloor,\ 
 \lfloor\epsilon + \gamma( V + \epsilon )\rfloor - ( C_0 - V - \epsilon )_+, \\
 &\hspace{29mm} \lfloor V - C_0 + 2\epsilon + ( \gamma - 1 )_+ ( V + \epsilon )\rfloor\big\}.
\end{aligned}
\]
In this comparison \( V \) uses the integral floor in \eqref{eq:smallmu}. This stronger floor is supported on exactly the same types of pairs as the bound in Section~\ref{sec:allow}, so its use leaves the deduction on \( P_0 \) unchanged. The last entry uses \( \Gamma - \Psi \le \epsilon + ( \gamma - 1 )_+ ( V + \epsilon ) + \epsilon \). The optional deduction of one edge is available only for \( d \le 2,\ b < 3q \). Take the better of the available upper bounds in each comparison. These arguments use the local path bounds and \( p > \lfloor c/4\rfloor \). They do not use the estimates of \eqref{eq:gate1} for larger \( q \).

\point{The protected rows.}
For small \( E \) we use an unrestricted minimum as in Appendix~\ref{app:pack}. We give the precise sufficient upper bound \( E_0 \) next. Let \( r = 0 \) if \( b = 2q \), and \( r = 2 - \eta \) otherwise. This bounds the number of prescribed entrances. Put \( g_0 = 0 \) if \( r = 0 \), and \( g_0 = r + 1 \) otherwise. Start \( E_0 \) at
\[
 J_0 + \min\big\{2( M_0 - 6 ) - 1,\ 
 2M - 5,\ M + 2( b - r - 2 ) - 2,\ 
 \min_{3 \le j \le \lambda} C_j( b )( M - j + 1 ) - 2\big\}.
\]
Consider a globally minimizing cut with exterior count \( E' \le E_0 \), minimum degree \( f \), and \( \beta \) exterior vertices of crossing degree less than \( g_0 \). Each exterior degree is at most \( f \), and at most \( f - 1 \) at a neighbor of a minimum hub, by interchange. Thus \( f \ge 3 \). In fact \( E' \ge M_0 - f + J_0 \) and \( 2E' \le M_0 f \), and equality at two would require every exterior degree to be two. There is at most one hub of degree at most six by the first entry in \( E_0 \).

When \( 3 \le f \le 6 \), protect three neighbors of the minimum hub. Count the misses there and at the other hubs separately to get \( E' \ge e_0 \), where
\[
 e_0 = J_0 + \max\{( b - g_0 + 1 )\beta,\ M_0 - f + ( b - g_0 )\beta\}.
\]
Skip a test when \( 2e_0 > M_0 f \). At least the following number of exterior representative edges can be retained off the protected set:
\[
 L_0 = \max\big\{ e_0 - 3( f - 1 ), \
 \lceil( f - 3 )( e_0/f - 3/2 )\rceil \big\}.
\]
Indeed choose the three neighbors uniformly. An edge with one of its ends in the \( f \)-set is lost with probability \( 3/f \) if exactly one end lies there. For an internal edge the probability increases by \( 3( f - 3 )/( f( f - 1 ) ) \), on at most \( \binom f2 \) edges. For \( f \ge 7 \) use \( e_0 = L_0 = J_0 + ( b - g_0 + 1 )\beta \), with no protected vertex. Write \( a' \) for the number protected. We impose
\begin{equation}\label{eq:middleseed}
 M_0 - a' - \beta \ge 5, \qquad
 L_0 > \max\{1 + \eta,\,1 + \tbinom\beta2 + \eta\beta\}.
\end{equation}
For any failed test reduce \( E_0 \) to at most \( e_0 - 1 \). It suffices to test \( ( b - g_0 + 1 )\beta \le E_0 - J_0 \), and \( \beta = 0 \) if \( g_0 = 0 \).

To see why \eqref{eq:middleseed} suffices, merge all colors represented at the hubs into one color, on the complete host outside the hubs and protected set. Call the vertices of crossing degree at least \( g_0 \) good. When \( \eta = 0 \) there are at least two different representative edges incident with good vertices. If they meet, an edge on two other good vertices avoids one of their colors. When \( \eta = 1 \) we need a four-vertex path with a good end. Three colors on the good set suffice by the four-vertex test of Appendix~\ref{app:pack}. With exactly two, an edge of a third color from a bad vertex to a good vertex suffices, since any prescribed start in a nonmonochromatic clique begins a two-color path on three vertices. If the good clique is monochromatic, two distinct other colors from one bad vertex to it also suffice. Otherwise there are at most \( 1 + \beta + \binom\beta2 \) colors. This proves the claim in both cases.

The prescribed entrances can be chosen distinctly after at most one crossing ban. Every free degree remains at least two. The deficit on free rows is at most \( E_0 - J_0 + 1 \). The star argument of Appendix~\ref{app:pack} now applies verbatim for one and two demands, since this deficit is strictly below \( 2M - 3 \) and \( M + 2( b - r - 2 ) \). Larger families are paid by \( C_j( b )( M - j + 1 ) \). This proves sufficiency whenever \( E \le E_0 \).

\point{The other exterior counts.}
Let \( E_- = \max\{J_0, E_0 + 1\} \), \( B = b - 1 + \eta \), and \( \ell = \min( 2q, b - q ) \). There is nothing more to test if \( E_- > E^+ \). Otherwise require \( M - \ell \ge 2q,\ E^+ - J_0 < q( M - \ell + 1 ) \). At \( y = E_-, E^+ \) require
\begin{equation}\label{eq:middlehi}
 2( y - M_0 )B^2 > ( y - J_0 )^2, \qquad y - R > 5L, \qquad
 ( y - J_0 - M )L < ( 2q - 2 )( y - R - 4L ).
\end{equation}
These tests extend throughout the interval by concavity and affinity. The first gives the representative starts at the hubs of smallest deficit as in Appendix~\ref{app:pack}. Indeed each of these hubs misses at most \( ( E - J_0 )/B \) rows. Failure would leave at most \( M_0 \) edges incident with the prescribed neighborhood and at most \( ( E - J_0 )^2/( 2B^2 ) \) other edges. The chosen deficits are strictly below \( ( M - \ell + 1 )/2 \), since \( B \ge 2q \) and \( E^+ - J_0 < q( M - \ell + 1 ) \). The other two give \( F \ge 6 \) and \( D_0 < M + ( 2q - 2 )( F - 4 ) \). Together with \( M - \ell + 1 \ge 2q + 1 \), these are the hypotheses used in Section~\ref{sec:centralrows}. In particular capping \( F - 4 \) at \( \lfloor( M - \ell + 1 )/2\rfloor \) is valid there, and no lower bound of seven on \( q \) enters that proof.

Keep the terminal pairs assigned there and release their provisional rows. For \( j \le \ell \) a deficient family would imply \( F \le j + 3 \), since every noncentral pair has at least \( \ell \) choices and singletons have at least \( F - 4 \). For \( j > b - q \) a singleton is compulsory. Put
\[
 T_j = \begin{cases}
 \min\{E^+, L( j + 3 ) + R\}& j \le \ell\text{ or } j > b - q, \\
 E^+&\text{otherwise}.
 \end{cases}
\]
For \( 1 \le j \le \lambda \) require \( T_j < E_- \) or \( T_j - J_0 < C_j( b )( M - j + 1 ) \). By \eqref{eq:middlecut} this excludes Hall failure.

We allow equality in this last price when \( j = 4,\ b = 2q,\ M \ge 6 \). The odd paths are all fives. Failure uses at least one singleton, since the middle demands already admit a matching. Every excluded row misses exactly two hubs and no other misses occur. Each excluded row misses two hubs covering all four demands. Each must cover its singleton and middle demand on a different five, so they are the same two hubs on every excluded row. They see precisely the same three rows and all other hubs see every row. Put the two together on one five, using their three neighbors. All remaining demands can be filled directly.

\subsection{Counting the rows missed by a family}\label{sec:smallrowprice}
For the remaining cuts we use the \( p \) actual marks. We will specify a start on two vertices of one even path when \( p = b + 1 \), and starts on four vertices in total when \( p = b \). If \( 2h' \) vertices are used at the start of an even path \( P_{2e} \), the rest is an alternating path with \( e - h' \) hubs, starting with a prescribed hub if nonempty. Each unstarted even path starts at a freely chosen hub. Each \( P_{2a' + 1} \) alternates with \( a' \) hubs and two row ends. Thus these layouts use exactly \( p \) hubs and \( p + q \) new rows. An even path can stop at its initial four vertices.

Here and below \( P = \lfloor c/4\rfloor,\ P_1 = 1 + \lfloor( u + w )/2\rfloor \). Call a row excluded at level \( k \) if it misses at least \( k \) of the \( p \) hubs. For each \( 3 \le j \le p + q \) we shall show that fewer than \( m - j + 1 \) of the \( m \) free rows are excluded at level \( k = C_j( p ) \). This settles every family of at least three demands, irrespective of the ordering of the hubs. In particular \( j = 4 \) gives fewer than \( m - 3 \) rows missing two hubs. Hence pairs with at most one common free neighbor form a star. If two such pairs are disjoint, at least \( m - 2 \) rows see neither pair in full. For the three pairs of a triangle, at least \( m - 3 \) rows see no pair in full. Each such row would miss at least two hubs.

The star test finishes the assignment provided each hub has at least two neighbors and the center, if it needs a partner, has a nonprescribed one with a common row. Place the center at an odd end unless already prescribed. Even a triple is allowed here, since then its two demands are singletons. There is then at most one pair demand with just one choice, and every other list has at least two choices. We check the two provisions of the test at each construction below.

\point{A common price for both constructions.}
We use \eqref{eq:regprice}. Suppose each excluded exterior row in the main part loses at least \( A_0 \) of its \( p \) possible contacts on \( C \), and the two ends of an active edge together lose at least \( H_0 \ge 1 \). Write
\begin{equation}\label{eq:exprice}
 \pi = \min\left\{ k, A_0, p - h,\ \max( A_0, H_0 ) - 1, \
 \frac{\max( 2A_0, H_0 ) - 1}2\right\}.
\end{equation}
When \( d \ge 2 \), include \( \max( p - P, A_0 ) - h \) in the minimum. Then \( \Psi \) pays \( \pi \) per excluded exterior row. The last two entries concern a bridge with one or two excluded ends respectively, using Section~\ref{sec:extractcontact}. For \( d = 1 \) use them for a two-active edge and charge one to each inactive leaf. Nonmain parts cost at most \( h \) per vertex including crossings. In the uses below all prices are nonnegative. The bound still holds after the removal of a start if we charge the retained rows alone. For a bridge with just one retained excluded row use the one-end price, which does not require the other end to be free. One ban affecting a crossing is paid by adding one to the available budget, since the affected row can be short of the stated loss by at most one. Equivalently apply the charges after deleting this edge, leaving the component decomposition fixed.

When \( d = 1 \) and \( b < 3q + 2( 1 - \eta ) \) with \( q \ge 2 \), a five is present, since the even components consume at least \( 2 + 2( 1 - \eta ) \) matching edges. After paying one edge in total, we can instead take
\begin{equation}\label{eq:discprice}
 \min\{ A_0,\,\max( p - P, A_0 ) - 1/2,\,p - 1\}.
\end{equation}
Only one two-active edge can have a heavy end, by the disjoint tails of Section~\ref{sec:extractcontact}. Other two-active edges cost half per end. We can therefore use the larger price after adding one to the budget. The term \( p - 1 \) is redundant if \( A_0 \le p - 1 \).

\subsection{One more mark than the original budget}\label{sec:onespare}
The remaining parameters here have \( u = 0, 1 \), or \( q = 3,\ d = 1,\ u = 2 \). They include the one-odd case. When \( u = 2,\ w = 1 \), no main exterior vertex sees the unique deep position. To see this, add that position to the marks if it is contacted. The new marks alternate, so \eqref{eq:rotloss} with \( j = 3,\ y = W,\ l_0 = 2 \) requires at least \( \lceil c( W - 1 )/3\rceil \) misses from these marks. We count only internal spokes of the main part. The number of misses is at most \( V + W + 2( W - 1 ) \). Indeed, after changing \( p \) to \( p + 1 \), we lose the edges outside \( C \) and spokes to nonmarks. Single active rows have at most two such spokes. If both ends of a two-active edge had two, each would have to see both rims of the four-gap, at distance two, forbidden across such an edge. A contact with a regular middle already uses both the successor and predecessor allowances. Thus at most four units are needed for the edge and both its ends. A neighbor of \( x \) cannot see an original rim or regular middle, since each is next to an anchor. Inactive leaves and nonmain parts cost at most one each. This proves the asserted bound, which is strictly too small in the test below.

For \( u > 0 \), take the first two interior vertices in an exceptional gap as a representative start, attaching at its first mark. Every hub still has its neighbor \( x \) and a cycle neighbor, and every pair has a common neighbor. In \eqref{eq:exprice} use
\[
 A_0 = \min( k, p - P_1 ), \qquad H_0 = \max\{2p - \lfloor2c/3\rfloor, p - u\}.
\]
Indeed any contact off the marks is with a successor or predecessor. For the second choice in \( H_0 \), two rows meeting only marks have at most \( p + w \) contacts together. A contact of the first row prevents a contact of the second at the next mark across a two-gap. If one row has a nonmark contact, it has at most \( 1 + u \) contacts and the other must miss a mark adjacent to that position. This proves the same upper bound \( p + u \).

Put \( m = n - p - 2 \). At most \( u + w - 2 \) free rows are neither exterior vertices nor regular middles. Each excluded regular middle costs \( k \) in \eqref{eq:regprice}, except that in a four-gap configuration it may see the deep position, losing one unit. Thus it suffices to check
\begin{equation}\label{eq:onespare}
 ( m - j + 1 - u - w + 2 )\pi
 -\ind_{\{u = 2,\, w = 1\}}( p - 1 )( \pi - k + 1 )_+ > V .
\end{equation}

For \( u = 0 \) all nonmarks on \( C \) are regular middles. The same \( A_0, H_0 \) apply, now with \( P_1 = 1,\ H_0 = p \). Use a representative edge of the main exterior incident with a neighbor of a mark if one exists. Choose the bridge of two heavy roots first if available. This saves, in addition to the charge on the free rows, at least
\[
 \xi = \begin{cases}
 p - 1&d = 1, \\
 \min\{p - 1, p - P - h\}&d \ge 2 .
 \end{cases}
\]
For \( d = 1 \) use the joint loss on the two-active edge or the loss on an inactive leaf. For \( d \ge 2 \), after the bridge case a removed light end pays at least \( p - P - h \). The first entrance is available by construction. We check \( ( m - j + 1 )\pi + \xi > V \).

Otherwise take a host edge between two exterior rows different from \( x \). Some such row has at least two neighbors among the marks. Indeed, with \( h' = 1/2 \) at \( d = 1 \) and \( h' = h \) otherwise, the alternative would give \( V \ge ( W - 1 )( p - 1 - h' ) \). Each contacted row other than \( x \) then has at most one contact, since a row seeing a regular middle has no second contact. For \( d = 1 \) charge half an edge at each end of a two-active edge, and one per inactive leaf. The row \( x \) cannot be incident with an exterior edge in this case. For larger \( d \) use \( h( W - 1 ) \) in aggregate. The strict reverse inequality and \( W \ge 3 \) are part of the test. Use the row just found for the entrance. At least one of its two spokes survives the color ban.

Now each excluded row costs at least \( \pi' = \min( k, p - 1 - h' ) \), since no active edge has an end meeting a mark. We require \( ( m - j + 1 )\pi' > V + 1 \). At \( d = 1 \) there is a further option. If there is no two-active edge we can take \( \min( k, p - 1 ) \). If there is one, take an endpoint as the second vertex of the host edge just chosen. It meets no mark and pays \( p - 3/2 \) in addition. Accordingly it suffices that both
\[
 ( m - j + 1 )\min( k, p - 1 ) > V + 1, \qquad
 ( m - j + 1 )\pi' + p - 3/2 > V + 1 .
\]
In either construction at \( u = 0 \), every mark retains both cycle neighbors unless a host color has removed a crossing. In the latter case it also has \( x \) before the ban. If \( x \) is unavailable to some hub after the choice, all cycle incidences survive. Then each mark has two different partners through its cycle neighbors, of which at most one is prescribed. This verifies the small-family conditions.

\subsection{Keeping the original marks in longer gaps}\label{sec:nospare}
We now have \( p = b,\ u \ge 3 \). After Section~\ref{sec:middlecut} the remaining parameters have \( 2 \le q \le 3,\ 3 \le u \le 4,\ d \le 2 \). We will use four interior vertices of the exceptional gaps and no exterior rows as a start. The point is to leave sufficiently many neighbors of each mark even when a spoke is lost. Whenever we select a different full row on the same cycle we may repeat the cut test. We can therefore assume that the test fails for every such choice.

\point{Full rows and deep contacts.}
Call a main exterior row full if it has \( p \) contacts. Let \( e = 1 \) when \( b < 3q + 2( 1 - \eta ) \), and zero otherwise. Put \( H_0 = 2p - \lfloor2c/3\rfloor \). A lower bound \( f_0 \) for the number of full rows is
\[
 f_0 = \begin{cases}
 W - V - e&e = 1\ \text{or}\ H_0 \ge 3, \\
 W - 2V&\text{otherwise}.
 \end{cases}
\]
For \( e = 1 \) discard one edge charge as in Section~\ref{sec:smallrowprice}. The scalar test gives \( p - P \ge 1 + h \) at \( d = 2 \) and \( p - P \ge 3/2 \) at \( d = 1 \). Hence each other nonfull row costs at least one. Without the deduction a pair of roots costs at least \( H_0 - 1 \), which pays for two nonfull rows when \( H_0 \ge 3 \) and at least one otherwise, since \( H_0 \ge 2 \) when \( e = 0 \). This proves the bounds. We have \( f_0 \ge 2 \), and \( f_0 \ge 3 \) for \( w \ge 2 \).

Set \( g = \min( u - w, \lfloor u/2\rfloor ) \). Each regular middle has at most \( g \) deep neighbors, by the exchange in Section~\ref{sec:compcut}. We claim that exterior rows can use at most one deep position each. It suffices to consider \( g = 2 \), hence \( u = 4,\ q = 3,\ d = 1 \). If two nonconsecutive deep positions are contacted, even by different rows, add them both to the marks. The new marks alternate. This is possible only for a single six-gap or two four-gaps. Formula~\eqref{eq:rotloss} requires at least \( \lceil c( W - 1 )/3\rceil \) missing incidences to the enlarged mark set.

Here is an upper bound for these missing incidences. Let \( \Omega' \) count internal main exterior edges, the main exterior spokes to positions outside the enlarged marks, and all nonmain contributions including crossings. Then
\[
 \Omega' \le \Psi + W - 1 + \lfloor( W - 1 )/2\rfloor .
\]
In fact a row with no old successor or predecessor contact has at most one spoke to the remaining nonmarks. A row meeting an old successor or predecessor has at most three contacts in the six-gap case and at most four in the two-gap case. Its nonmark spokes number at most three or two respectively, which is at most its loss since \( p \ge 6 \). On an isolated two-active edge the edge counts once in \( \Omega' \) and reduces the price by one. Its two ends, excluding the edge, have combined nonmark count minus combined contact loss at most one. This follows at once if one meets a successor or predecessor. Otherwise use the joint loss \( H_0 \ge 2 \) here. Thus the two ends together cost at most three beyond their price. If a pair contains \( x \), its other end cannot meet a successor or predecessor, since each is adjacent to an anchor and the two-vertex tail forbids this distance. There is at most one remaining nonmark incidence against a combined loss of at least \( H_0 \ge 2 \), so the pair costs at most one beyond its price. Inactive leaves and nonmain parts easily pay their own contribution. This gives the asserted bound.

It follows that the missing count is at most
\[
 \Psi + 2W + \Omega' \le 2V + 2W + W - 1 + \lfloor( W - 1 )/2\rfloor
 < \lceil c( W - 1 )/3\rceil .
\]
This proves the claim. It also shows that at most two regular middles can see two deep vertices. Indeed a second full row \( y \) has no successor or predecessor contact, since \( P_1 < p \) here. It misses at most one anchor. Except for at most two regular middles, \( y \) sees both flanking anchors. Replace such a middle by \( y \), keeping \( x \) as a full row. The old anchors and gap lengths are unchanged. If the released middle saw two deep vertices, the same calculation on the new cycle would give the contradiction just proved.

\point{Choosing marks for the entrance.}
For \( w = 1 \) the gap supplies a four-vertex path or two disjoint end edges. The incident cycle edges prescribe the entrances when needed. Each hub keeps a regular middle and \( x \). Suppose henceforth that every full row gives \( w \ge 2 \).

The union of all full contact sets has order at most \( p + 1 \). Indeed, except at \( p = 4,\ u = w = 3 \), we have \( P_1 < p \) for each such set. No full row can then meet a successor or predecessor of a full contact set. The union is nonconsecutive, and the preceding argument admits at most one additional deep position. In the exception the gaps are \( 2, 3, 3, 3 \). A row reaching a successor must meet all three anchors following a three-gap. These are exactly the positions outside \( I \cup I^+ \). Thus its fourth contact shifts the omitted anchor forward by one, since all other successors are adjacent to a retained anchor. The reverse shift is the only alternative on the other side. Both shifts cannot occur, since their contact sets differ in two positions on each side, while the same argument with either as the initial full row permits only one change. In particular a mark between two three-gaps cannot be missing from a full row.

Take the contact set of a full row in which each mark occurs on at least two full rows. If the union has order \( p + 1 \), choose a row omitting a most frequently omitted position. Every other position is used at least \( \lceil f_0/2\rceil \) times. Among eligible rows choose one minimizing \( w \).

For two even groups use the first two interior vertices of each of two gaps, prescribing distinct entrances by taking the same orientation in both. There is no ban. For a sole even path, first use a representative four-vertex path among the interiors with a rim end, if available. In particular a gap of length at least five settles this choice. If a host color is needed, we claim that there are at least four full rows and that any mark between two exceptional gaps has at least three full neighbors. The test gives \( f_0 \ge 4 \) unless \( u > w \). In that case a deep vertex exists. If the missing pairs on the cycle attain \( \mu_0 \), then the deep vertex sees every end of every other gap. Indeed use the orientation in which that end lies outside the charged successor set. A deep vertex adjacent to a rim in its own gap can therefore join an edge of another gap to form the required path. So if a host color is needed there is an extra missing pair and the full-row bound improves by at least one.

If a mark between exceptional gaps had only two full neighbors, choose a full row omitting it. Its replacement position has at least two full neighbors, since at least four rows are full. Apart from the shift exception already settled, this position is deep in a four-gap. Inserting it splits that gap into two two-gaps. Removing the old mark now merges two gaps, at least one of which is still exceptional. Thus \( w \) decreases, contrary to the choice.

\point{Joining the interior edges.}
We give the host construction explicitly for a sole even path. All its ends used for attachment will be rims, so at least one of the two distinct attachment colors survives a single ban. When all exceptional gaps have length three, the interiors contain at least three disjoint representative edges. On these exceptional interiors merge all colors represented outside their induced graph. The three representative edges there retain distinct colors. The four-vertex test gives a rainbow path, whose ends are rims. For two four-gaps, join the two deep vertices by a host edge, choosing an edge to a rim at each end that avoids the joining color.

For a four-gap and a three-gap write their interiors as \( lzr \) and \( uv \), with respective edge colors \( \alpha, \beta \) and \( \gamma \). If \( zu \) or \( zv \) has a color other than \( \gamma \), prepend a rim edge at \( z \) of different color and use \( uv \). Otherwise both colors equal \( \gamma \). A link from \( l \) or \( r \) to \( u \) or \( v \) of a color outside \( \{\alpha, \beta\} \) extends the whole three-vertex interval. A link of color \( \beta \) from \( l \), or of color \( \alpha \) from \( r \), joins its incident rim edge to \( uv \), with the far end of \( uv \) available for attachment since only an interior color was used. In the only remaining case \( l u z r \) works. These constructions use at most one color represented outside the chosen interiors.

With a ban, a mark between two exceptional gaps had at least three full neighbors before the ban. Every other mark has a regular middle and two full neighbors. Thus two neighbors always remain. If a ban hits a spoke of the chosen \( x \), the affected hub still has another full neighbor seeing all but at most one mark. Since \( p \ge 4 \), a nonprescribed partner exists for it, and any other center can use a different partner through \( x \). Without a ban all pairs have \( x \).

\point{The remaining row inequalities.}
For an excluded exterior row take
\[
 A_0 = \max\big\{\min( k - \min( g, 1 ), p - P_1 ), \
 k - \min( g, 1 ) - 2 + \ind_{\{u = w\}}\big\}.
\]
Indeed a row can reach at most one deep position and at most one successor and one predecessor. When \( u = w \) it can have only one nonmark contact, since the positions outside \( I \cup I^+ \) are all anchors. Use \eqref{eq:exprice}, improving it by \eqref{eq:discprice} when \( d = e = 1 \) and paying one extra edge in that case. Write \( \pi \) for the resulting price. A regular middle contributes at least \( k - g \) if excluded. When \( g = 2 \), at most two such rows can contribute less than \( k - 1 \) and \( \pi \le k - 1 \). Define \( z = \min( 2, p - w ) \) in this case and \( z = p - w \) otherwise.

Even if we disregard every unused exceptional interior, there are \( W + p - w \) rows to test. The inequalities checked below are
\begin{equation}\label{eq:midlower}
 ( W + p - w - j + 1 )\pi - z( \pi - k + g )_+ >
 V + \eta\ind_{\{w \ge 2\}} + e\ind_{\{d = 1\}}
 \qquad ( 3 \le j \le p + q ).
\end{equation}
Thus no family fails. The first extra unit pays the possible host color, and the second pays the disjoint-tail deduction.

\subsection{Two units of excess at the original budget}\label{sec:twounits}
For \( p = b,\ u = 2 \), the remaining cases have \( q = 1 \), or \( q = 2,\ \eta = 1,\ b = 4, 5 \). Here \( d = q \) and
\[
 V \le 2 - w - \eta .
\]
When \( p \ge 3 \) we have \( n - p - 1 \ge 10 \) and \( W \ge 6 \). We first treat this range.

\point{The possible active edges.}
Each nonfull vertex and each edge charge is accounted for as in Section~\ref{sec:smallrowprice}. In particular \( \Psi \ge 0 \). At \( d = 2 \) we have \( V \le 0 \), and the positive light and bridge prices force all exterior vertices to be full isolated rows. At \( d = 1,\ p \ge 4 \) a pair of active ends costs at least \( 2p - \lfloor( 4p + 4 )/3\rfloor - 1 \ge 1 \). At \( p = 3 \) an active neighbor of a full row has at most one contact. For gaps \( 2, 2, 4 \) no contact is possible, since it would have to be at distance at least three from each distinct contact of the full row. For gaps \( 2, 3, 3 \) only the common end of the two three-gaps is possible. Thus a pair costs at least one in this case also. The loss on any inactive leaf or nonmain vertex is at least \( p - 1 \).

If \( w = 2 \), necessarily \( q = 1, \eta = 0 \). All exterior vertices are full and the regular middles see all \( p \) marks by \eqref{eq:regprice}. Use the two genuine gap edges as the two starts and prescribe their first marks in the same orientation. For \( p \ge 4 \) every full row sees all marks, since \( P_1 = 3 \). For \( p = 3 \) each sees at least two marks, since \( w = u \) allows only one nonmark contact. Here the one triple and the two continuations of the fours have only singleton demands. The regular middle and \( x \) see every mark, and any two marks together reach all free rows. Hall's theorem applies.

\point{One four-gap.}
Write \( l, z, r \) for its three interior vertices. Put \( T = A \cup \{z\} \) and \( m' = n - p - 1 \). The regular middles form an independent set of order \( p - 1 \), with degrees at most \( p \) on the cycle. Their missing pairs alone cost at least
\[
 ( p - 1 )( p + 1 ) - \tbinom{p - 1}2 = \mu_0 .
\]
Consequently the graph on \( T \cup \{l, r\} \) is a clique with at most \( V - \Psi \) missing pairs, less any losses on the regular middles.

At \( p \ge 4 \) no two-active edge occurs. Indeed if one end sees a successor or predecessor it has at most two contacts. A full row sees \( p \) of \( T \) and cannot be adjacent off the cycle to a row with a nonmark contact outside \( T \). Such a contact is adjacent to two elements of \( T \). Otherwise both contact sets lie in \( T \), and shifting by one in the cyclic order of \( T \) bounds their degree sum by \( p + 1 \). In all cases the edge costs more than one. At \( p = 3 \) the only remaining possibility for a two-active edge has total price one and the displayed clique is complete. Each active end of this edge sees a vertex of \( T \). Indeed it has at least one contact if the other is full and at least two otherwise. A full neighbor permits no contact outside \( T \). Also a row cannot see both \( l, r \), since permuting the three interior vertices of the gap would make these contacts adjacent. Nor can it see both a regular middle and one of \( l, r \), since that would give two successors or two predecessors. Thus a row with two contacts meets \( T \).

In this last edge case take the two ends as a genuine start on an even path, with its entrance chosen in \( T \). The rows \( l, r \) see all of \( T \). Every other available row misses at most one element of \( T \). Indeed the one unit is exhausted, and a full row has no contact off \( T \), by \( P_1 = 2 \). Every list then has both \( l, r \) available and no row misses two hubs. This completes the assignment on the \( p + 1 \) labels.

Assume now that no such edge occurs. Let \( D_T \) count missing pairs across the cut with hub set \( T \), together with missing internal pairs of \( T \). Then
\[
 D_T \le m' - 2 + 2 = m', \qquad
 D_T \le m' - 2\quad\text{if }\eta = 1.
\]
Here \( m' - 2 \) allows one miss for each exterior vertex and regular middle. The excess paid from \( V - \Psi \) includes the internal misses. A single nonfull exterior vertex costs one from \( \Psi \), and can lose at most one further incidence to \( T \), since at most one contact can lie off \( T \) when the clique is complete, as just proved. Such a vertex consumes the entire allowance. In particular at most two rows miss two or more elements of \( T \).

If a label \( h \) has at most two neighbors off \( T \), remove it from the hub set. The new \( p \)-cut has at most two missing incidences, and none if \( \eta = 1 \), since at least \( m' - 2 \) misses were incident with \( h \) outside \( T \). Its exterior has at least \( 2 + \eta \) representative edges. On merging colors represented at the hubs, take a path of order four if \( \eta = 1 \), or two disjoint differently colored edges otherwise. In the latter case at most one exterior row has fewer than two neighbors in the hubs. Use a better end on each edge. Even after the ban the entrances can be distinct. The at most three free misses cannot obstruct Hall, since the surplus \( n - N \ge 3 \).

Otherwise every label in \( T \) has at least three neighbors off it, and at most one has at most four, since \( 2( m' - 4 ) > m' \). Take a host edge on two of the rows other than \( l, r \), both avoiding the neighbors of this last label if present. There are at least four candidates and all but at most two miss at most one hub. Choose the edge with such an attaching end. Use it to start one even path, and ban its color. All labels retain at least two neighbors. At most three of the remaining rows miss two hubs, even after the ban. Since \( n - N \ge 3 \), any family of at least three demands has a matching by the row count. For one or two demands use the star test of Section~\ref{sec:smallrowprice}. If \( l, r \) were both complete to \( T \), one remains complete. Otherwise the missing pair at a rim exhausted the allowance, so no row missed two labels before the ban. Each possible center still has at least one neighbor missing at most one label. Among its at least two potential partners, one therefore shares this row.

\point{The least budget.}
Let \( p = 2 \). We have \( q = \eta = 1,\ c = 6,\ W \ge 5 \). The orders are \( 5, 4 \) or \( 3, 6 \). A two-active edge makes a negative contribution to \( \Psi \) only when both ends have two contacts. In this case the contact sets are the same antipodal pair \( a, b' \) on the six-cycle, since distinct contacts of the two ends must be at distance at least three. Use one end as the full row, so \( w = 2,\ V \le -1 \). There is a further contacted vertex, since otherwise \( e_{\rm out} \le 5 + W - 2 < 2W + 1 \).

For orders \( 5, 4 \) use the exterior edge at one end of an interval of three cycle vertices. The other interval of three must be extended at one end by the further vertex. Its contact can be anywhere, since starting the first interval at \( a \) or \( b' \) in either direction permits all six positions at an end of the other interval. For orders \( 3, 6 \) any contact off \( \{a, b'\} \) suffices. Use the two-active edge and one of \( a, b' \) for the triple and append the further vertex to the remaining five cycle vertices.

If there is no such contact, let \( \gamma \) be the representative color of the exterior edge. If the exterior host is not monochromatic, it contains a two-color triple using \( \gamma \), since two adjacent edges of different colors can be found at the boundary of the \( \gamma \)-edges. The six-cycle survives one ban as a path. Otherwise this is the sole exterior representative edge. To have \( \Psi \le -1 \), every exterior vertex must see both \( a, b' \). Thus \( V = -1,\ W = 6 \) and there are exactly four missing pairs on the cycle. The interiors of the two arcs between \( a, b' \) are two edges. If a chord joins them, there is a path through the four interiors starting at a neighbor of \( b' \), after interchanging the two anchors if needed. Use the exterior edge and \( a \) as a triple, and a new exterior vertex followed by \( b' \) and this path for the six.

Without such a chord these four absences exhaust the budget. Write \( uv, zt \) for the two interiors. If a host spoke from an exterior vertex to \( u \) differs from \( uv \), take it with \( uv \) for the triple. The remaining path has the form \( y a z t b' y' \) with fresh exterior ends, reversing \( z, t \) or changing the ends to avoid the one spoke color. If that color equals \( zt \), take \( y y' a z b' y'' \) using \( \gamma \) instead. If the chosen spoke has color \( uv \), join it to another exterior vertex by an edge of color \( \gamma \) for the triple, leaving \( y a z t b' y' \) available.

Finally, if no edge has two full ends, \( \Psi \ge 0 \). Then \( w = 1,\ V = 0 \), and the five vertices other than the regular middle form a clique on the cycle. Every full row has a two-gap, since an antipodal full row would give \( w = 2 \). An active neighbor of a full row would have no possible contact. It follows that all exterior rows are full isolated rows. Permuting the three interior vertices of the four-gap shows that they see precisely the two anchors. In fact, a regular-middle contact and a contact inside the gap can be made antipodal, and two clique contacts other than the two anchors can be made consecutive. The anchors therefore see every other vertex. Use a four-vertex start in the coalesced exterior, which contains the three representative colors of the gap triangle, and complete directly after at most one ban.

\subsection{Domain of the integer checks}\label{sec:smallchecks}
For clarity, we describe how the preceding sufficient tests fit together. The routine \texttt{check\_middle} in \path{certificates/check_small.py} uses the integer bounds on \( n \) from Lemmas~\ref{lem:outer} and \ref{lem:smalltop}. It starts at \( b = \max\{2, 2q + 2( 1 - \eta )\} \) for \( 2 \le q \le 6 \), and \( b = \max\{2, 1 + 2( 1 - \eta )\} \) for \( q = 1 \). It stops before \( b = 20( q + 2 ) \). For each \( 1 \le d \le q,\ p = b, b + 1 \) and \( 0 \le w \le \min( u, p ) \), with \( w = 0 \) exactly when \( u = 0 \), it first requires \( V + U - pW \ge 0 \) with the exterior bound \( U \) of Section~\ref{sec:lowfour}.

Of the \( 47\,421 \) surviving parameter tests, \( 46\,867 \) satisfy Section~\ref{sec:middlecut}. The routine \texttt{one\_spare} checks the \( 336 \) remaining tests with \( p = b + 1 \). At \( p = b \) there are \( 178 \) tests with \( u = 2 \), where we check the hypotheses of Section~\ref{sec:twounits}, and \( 40 \) with \( u > 2 \), covered by \texttt{no\_spare}. The last routine checks the lower bound for full rows, the rotation price when \( g = 2 \), and \eqref{eq:midlower}. All tests of the prices use twice their value to retain half units. Thus the procedure tests inequalities and their ranges, without any assumption about which graph realizes the parameters. This proves the finite-interval assertion in Section~\ref{sec:inputlist} for the smaller bases.

%% file: references.tex
\clearpage
\phantomsection